\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage{enumitem}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{companion}[theorem]{Companion result}
\newtheorem*{maintheorem}{Main theorem}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\expandafter\def\csname paperone@block-products\endcsname{Theorem~3.2}
\expandafter\def\csname paperone@boundary-matrices\endcsname{Proposition~4.16}
\expandafter\def\csname paperone@cactus-contraction-face\endcsname{Lemma~4.23}
\expandafter\def\csname paperone@compatible-fiber-ideals\endcsname{Theorem~7.14}
\expandafter\def\csname paperone@complex-closure-order\endcsname{Theorem~3.7}
\expandafter\def\csname paperone@component-count\endcsname{Theorem~3.4}
\expandafter\def\csname paperone@cor:deck-dim\endcsname{Corollary~4.33}
\expandafter\def\csname paperone@eq:deck-pfaffian\endcsname{equation~(5)}
\expandafter\def\csname paperone@half-spin-parity\endcsname{Proposition~3.1}
\expandafter\def\csname paperone@integral-branch-ideals\endcsname{Theorem~7.15}
\expandafter\def\csname paperone@ising-pfaffians\endcsname{Proposition~4.25}
\expandafter\def\csname paperone@lem:branch-r1\endcsname{Lemma~8.3}
\expandafter\def\csname paperone@lem:cactus-tree\endcsname{Lemma~4.5}
\expandafter\def\csname paperone@lem:compatible-splitting\endcsname{Lemma~6.2}
\expandafter\def\csname paperone@lem:cut-pairs\endcsname{Lemma~6.3}
\expandafter\def\csname paperone@lem:cyclic-rank\endcsname{Lemma~2.3}
\expandafter\def\csname paperone@lem:deck-structure\endcsname{Lemma~4.3}
\expandafter\def\csname paperone@lem:face-identity\endcsname{Lemma~4.22}
\expandafter\def\csname paperone@lem:facet-coatom\endcsname{Lemma~7.6}
\expandafter\def\csname paperone@lem:liftable-index\endcsname{Lemma~2.6}
\expandafter\def\csname paperone@lem:matching-support\endcsname{Lemma~2.4}
\expandafter\def\csname paperone@lem:medial-dictionary\endcsname{Lemma~4.28}
\expandafter\def\csname paperone@lem:nonbasis-persistence\endcsname{Lemma~2.24}
\expandafter\def\csname paperone@lem:pair-content\endcsname{Lemma~6.1}
\expandafter\def\csname paperone@lem:r4-resolution\endcsname{Lemma~2.7}
\expandafter\def\csname paperone@lem:r4-trichotomy\endcsname{Lemma~2.8}
\expandafter\def\csname paperone@matching-order\endcsname{Proposition~2.2}
\expandafter\def\csname paperone@normal-branches\endcsname{Theorem~8.10}
\expandafter\def\csname paperone@open-strata\endcsname{Theorem~3.3}
\expandafter\def\csname paperone@positive-closure\endcsname{Proposition~3.6}
\expandafter\def\csname paperone@positive-parametrization\endcsname{Proposition~4.24}
\expandafter\def\csname paperone@prop:quotient-model\endcsname{Proposition~4.34}
\expandafter\def\csname paperone@reduced-cactus-existence\endcsname{Proposition~3.5}
\expandafter\def\csname paperone@residue-uniqueness\endcsname{Corollary~8.17}
\expandafter\def\csname paperone@sign-chart-cover\endcsname{Theorem~7.3}
\expandafter\def\csname paperone@thm:chart-splitting-unconditional\endcsname{Theorem~6.11}
\expandafter\def\csname paperone@thm:deck-identity\endcsname{Theorem~4.32}
\expandafter\def\csname paperone@thm:face-coatom\endcsname{Theorem~5.2}
\expandafter\def\csname paperone@thm:forced-pivot\endcsname{Theorem~2.15}
\expandafter\def\csname paperone@thm:newton-vertex\endcsname{Theorem~6.10}
\expandafter\def\csname paperone@thm:no-escape\endcsname{Theorem~2.19}
\expandafter\def\csname paperone@thm:root-torsor\endcsname{Theorem~2.20}

\newcommand{\paperone}[1]{\ifcsname paperone@#1\endcsname
  [I,~\csname paperone@#1\endcsname]\else
  \errmessage{paperone: no number for #1 in paperone_refs.tex}\fi}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathbb F}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\dd}{\mathrm d}

\newcommand{\ResB}{\operatorname{Res}^{\rm b}}
\newcommand{\Pf}{\operatorname{Pf}}

\newcommand{\xing}{\operatorname{xing}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\OG}{\operatorname{OG}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Zz}{Z_\varnothing}
\newcommand{\Zi}{Z_{\mathrm{int}}}
\newcommand{\papertitle}{The Positive Orthogonal Grassmannian II: Positive Geometry and Canonical Forms of Planar Ising Models}
\title{\papertitle}
\hypersetup{pdftitle={\papertitle},pdfauthor={Adam Guetz}}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 15, 2026}
\begin{document}
\maketitle\phantomsection\label{title:paper}
\begin{abstract}
Lam conjectured that the space of planar Ising models, the totally
nonnegative orthogonal Grassmannian \(\OG_{\ge0}(n,2n)\), is a positive
geometry~\cite{Lam22}. We show that, inside the half-spin component of
\(\OG(n,2n)\) that contains it, it is a normal positive geometry. More
generally, the positive cells of \(\OG(n,2n)\) are indexed by perfect
matchings, and the closure of each, together with its complex Zariski
closure, a branch of the matching's orthogonal stratum, is a normal
positive geometry. On the closure of every cell the canonical form has
simple poles exactly along the branches of the positive coatoms, with
the child forms as residues up to explicit signs, and no other poles:
along the other compatible coatom branches it has order zero. The
construction uses the measurement map of planar Ising networks. A clean
reduced cactus network of the matching parametrizes the positive cell
one-to-one by an open cube, but its complexified measurement is
generically finite, possibly of degree greater than one, and the canonical form pulls back, up to the
orientation sign, to the trace of the cube form over the group generated
by sign changes on cuts of sets of interior vertices and inversions on cycles. The form does not
depend on the clean reduced network chosen. On the top cell it is a
power of two times the sum of all Pl\"ucker coordinates times the
coordinate volume, divided by the product of the cyclic interval minors.
Coordinate reflections carry these positive geometries to every
branch of the same matching. Finally, the quotient of a product of
projective lines by the same group has a projective model with simple
normal crossings, built from lattices of endpoint stabilizers; on it the
descended trace has explicit orders and iterated residues and is, up to
sign, the canonical form of the cube.
\end{abstract}
\tableofcontents
\section{Introduction}\label{sec:intro}

Which complex divisors carry the poles of a positive cell's canonical
form? In the orthogonal Grassmannian, several divisors can correspond to
the same boundary matching. The real cell picks out one of them. We show
that its canonical form makes exactly the same choice.

By Galashin and Pylyavskyy, the totally nonnegative orthogonal
Grassmannian \(\OG_{\ge0}(n,2n)\) is the image under the correlation lift
of the closure of the set of boundary correlation matrices of planar Ising
networks \cite[Theorems~2.3 and 5.17, arXiv:1807.03282v4]{GP20}. Lam
conjectured that this space of planar Ising models is a positive geometry
\cite[Remark~4, arXiv:2208.05407v1]{Lam22}. We show that, inside the
half-spin component of the complex orthogonal Grassmannian that contains
it, it is a normal positive geometry in the sense of Arkani-Hamed, Bai and
Lam \cite{ABL17}, and that the same holds for the closure of every
positive cell. The same remark of Lam conjectures that the space of
electrical networks, the positive Lagrangian Grassmannian, is also a
positive geometry. That case is not treated here and, to our knowledge,
remains open.

For a perfect matching \(\tau\) of \(2n\) cyclically ordered points, let
\(C_\tau^{>0}\) be its positive cell in \(\OG_{\ge0}(n,2n)\) \cite{GP20}.
Write \(X_\tau\) for its complex Zariski closure, a branch of the complex
orthogonal stratum of \(\tau\), and \(B_\tau\) for its Euclidean closure. A
lower cover \(\rho\lessdot\tau\) in the uncrossing order indexes a
codimension-one cell. The notation is fixed in
Section~\ref{sec:intro-conventions}.

\begin{maintheorem}[Theorems~\ref{bp:canonical-form} and~\ref{bp:positive-pair}]
With a choice of orientation of \(C_\tau^{>0}\), the pair
\((X_\tau,B_\tau)\) is a normal positive geometry. Its canonical form
\(\omega_\tau\) has simple poles precisely along the divisors \(X_\rho\) for
\(\rho\lessdot\tau\). When \(C_\rho^{>0}\) carries the boundary orientation
induced from \(B_\tau\), the residue along \(X_\rho\), in the conventions of
Section~\ref{sec:intro-conventions}, is \(\omega_\rho\). The form is regular
at the generic point of every other prime divisor of \(X_\tau\), including
the other compatible branches of the covers \(\rho\) that are divisors of
\(X_\tau\).
\end{maintheorem}

For the top matching, which pairs antipodal points, \(B_\tau\) is all of
\(\OG_{\ge0}(n,2n)\) \cite[Theorem~5.17(ii)--(iii), arXiv:1807.03282v4]{GP20}
and \(X_\tau\) is the half-spin component containing it, which gives the
statement about planar Ising models above.

The paper is the second of two. The first,
\emph{The Positive Orthogonal Grassmannian I: Matching Strata, Frobenius
Splittings and Rational Singularities} \cite{OG1}, cited here as I,
supplies the geometry of the branches and the generically finite
measurement map from the edge parameters of a network to its branch.
Section~\ref{sec:guide} says which of its results are used and where,
Appendix~\ref{sec:companion} restates them, and references such as
\paperone{normal-branches} give their numbers in I.

\subsection{The four points on the line}\label{sec:intro-examples}

Already for \(n=2\), the two boundary matchings, the coatoms of the top
matching, give four points on the complex half-spin line \(X_\tau\). In the
one-edge coordinate \(t\), which is the paired-chart coordinate
\(a_{12}\), these are \(0\), \(\infty\), \(1\) and \(-1\). The positive
interval is \(0<t<1\). The two cyclic minors in the paired chart are
\(F_1=2t\) and \(F_2=1-t^2\), and \(A_{\rm TP}=1+t\), so the formula of
Theorem~\ref{bp:top-pole-bound} gives
\[
 \omega=\frac{2(1+t)\,\dd t}{2t(1-t^2)}=\frac{\dd t}{t(1-t)} ,
\]
which is also the trace of Theorem~\ref{bp:cube-trace}. The numerator
cancels the extra pole at \(-1\), and in the coordinate \(1/t\) the form is
regular at infinity. So \(\omega\) has simple poles at \(t=0\) and \(t=1\),
with residues \(+1\) and \(-1\), and is regular at the other two points.
The theorem asserts this selection of divisors for every matching.

The divisor on the complex variety is what distinguishes the canonical
form from other forms with the right behavior on the real cell. The Ising
edge scalars \(c=2t/(1+t^2)\) and \(s=(1-t^2)/(1+t^2)\) satisfy
\(c^2+s^2=1\), and the angular form
\[
 \dd\log\frac cs=\frac{(1+t^2)\,\dd t}{t(1-t^2)}
\]
has the same residues \(+1\) and \(-1\) at \(t=0\) and \(t=1\). It also has
simple poles at \(t=-1\) and \(t=\infty\), which lie on \(X_\tau\) but not on
the positive region, so only \(\omega\) is the canonical form of
\((X_\tau,[0,1])\). Up to a constant factor, the angular form is the form
\(\dd\log(s^2/c^2)\) in the angle variables that is used for the smallest
orthogonal Grassmannian in \cite[\S2.4, arXiv:1402.1479v2]{HWX14}.

\subsection{Construction and proof}\label{sec:intro-mechanism}

Fix a clean reduced cactus network \(G\) of \(\tau\) (the terms are
defined in Section~\ref{sec:intro-conventions}). Its measurement map
\(\Phi_G\) sends the open cube \((0,1)^E\) of edge parameters one-to-one
onto the positive cell \(C_\tau^{>0}\) \paperone{positive-parametrization}.
On the cube the candidate form is clear: the product of the interval
forms \(\dd t_e/[t_e(1-t_e)]\). The difficulty is that a canonical form
lives on the complex variety \(X_\tau\), and the complexified measurement
\((\PP^1)^E\dashrightarrow X_\tau\) is generically finite but can have
degree greater than one. The first paper identifies a general fiber as
one orbit of a finite group \(\Gamma_G\), generated by sign changes of the
edge parameters along cuts of sets of interior vertices and inversions
along cycles, and the degree of \(\Phi_G\) is the order of this group
\paperone{thm:deck-identity}. The cube form need not be invariant under
\(\Gamma_G\), so it need not descend. Its trace over \(\Gamma_G\) always
does, and the canonical form \(\omega_\tau\) is that descended trace.

In Section~\ref{sec:cube} we compute the trace and show that the
descended form does not depend on the network chosen, by following
star--triangle moves between presentations. For three terminals, the star
with legs \(t_1,t_2,t_3\) and the triangle related to it by a
star--triangle move have the same boundary correlations
\((u,v,w)=(x_{12},x_{23},x_{13})\). Their traces are the pullbacks of the
single form
\[
 \frac{(1+u+v+w)\,\dd u\wedge\dd v\wedge\dd w}{(u-vw)(v-uw)(w-uv)},
\]
and the three factors of the denominator are positive on the open
three-terminal cell parametrized by the star. This is the local
computation behind presentation independence
(Lemma~\ref{bp:lem:ydelta-descent} and
Theorem~\ref{bp:thm:ydelta-step}).

We first control the poles on the top branch by computing the form on a
staircase network (Section~\ref{sec:top}). We then descend in the
uncrossing order (Section~\ref{sec:divisorial-residues}). Computing the
residue on a positive face gives the child form. We must also control the
other branches over the same matching and exclude poles inside the open
child: faces of \((\PP^1)^E\) such as \(t_e=-1\) and \(t_e=\infty\) can map
onto compatible coatom branches other than the positive ones, and the
trace has order exactly zero along these
(Proposition~\ref{bp:other-coatom-orders}). Section~\ref{sec:pairs}
identifies the resulting residues with the orientations of the real
boundary. Section~\ref{sec:deck-model} studies the form separately on a
logarithmic model of the network quotient.

\subsection{Relation to earlier work}\label{sec:intro-earlier}

Volume forms on cells of the positive orthogonal Grassmannian arose in
the study of scattering amplitudes of ABJM theory. Huang, Wen and Xie
\cite[\S2.4, arXiv:1402.1479v2]{HWX14} give a volume form on a cell,
written as a Jacobian factor times a product of logarithmic forms in
the angles, which is invariant under the equivalence moves of medial
graphs, and Huang, Kojima, Wen and Zhang
\cite[\S4, arXiv:2111.03037v2]{HKWZ22} discuss canonical forms from the
orthogonal Grassmannian for the orthogonal momentum amplituhedron. The
contribution here is the statement for every cell on the complex branch
\(X_\tau\): the descended trace has simple poles exactly along the
divisors \(X_\rho\) of the positive coatoms and is regular along every
other divisor, which is what the definition of a positive geometry
requires. A form with the right residues on the real cell can still have
poles on other complex divisors, as the angular form of
Section~\ref{sec:intro-examples} shows.

El Maazouz and Mandelshtam \cite{EMM24} study the positive orthogonal
Grassmannian of \(k\)-planes for general \(k\); in rank one, where the
positive part lies on a quadric, they describe its face structure and
discuss it as a positive geometry. The present
paper concerns the maximal orthogonal Grassmannian \(\OG_{\ge0}(n,2n)\)
and, for each matching, the pair formed by the Zariski and the Euclidean
closure of its positive cell. Their identification of
\(\OG_{\ge0}(k,2k+1)\) with \(\OG_{\ge0}(k+1,2k+2)\) through a linear
isomorphism carries the result for the top cell to odd ambient
dimension (Corollary~\ref{bp:odd-ambient}).

\subsection{The results in detail}

\paragraph{The form.}
Let \(G\) be a clean reduced cactus presentation of \(\tau\) with ordered
edge set \(E\) and \(v(G)\) interior vertices. Tracing the cube form
\(\bigwedge_e\dd t_e/[t_e(1-t_e)]\) over the group \(\Gamma_G\) of
Section~\ref{sec:intro-mechanism} gives
\[
 W_G=2^{v(G)}\Zz\Zi\bigwedge_{e\in E}\frac{\dd t_e}{t_e(1-t_e^2)}
\]
(Theorem~\ref{bp:cube-trace}), where \(\Zz\) sums \(\prod_{e\in F}t_e\)
over the even subgraphs \(F\) and \(\Zi\) over the edge sets whose
odd-degree vertices all lie on the boundary. There is one rational top
form \(\omega_\tau\) on \(X_\tau\) with \(\Phi_G^*\omega_\tau=\eps_GW_G\)
for every clean reduced cactus presentation \(G\) of \(\tau\), where
\(\eps_G\) compares orientations
(Theorem~\ref{bp:thm:ydelta-chain}).

\paragraph{The top cell.}
For the top matching a staircase network computes the normalization. On
the top branch, in the paired chart with skew coordinates
\(a_{ij}\), \(N=\binom n2\), cyclic interval minors \(F_1,\ldots,F_n\) and
\(A_{\rm TP}=2^{-n}\sum_{|I|=n}\Delta_I\),
\[
 \Omega_{\rm top}=2^N\,\frac{A_{\rm TP}\,\dd A}{F_1\cdots F_n},
\]
and its only poles are simple poles along the closures of the positive
cells of the \(n\) coatoms (Theorem~\ref{bp:top-pole-bound}).

\paragraph{Poles and residues.}
For a cover \(\rho\lessdot\tau\), the face of the cube that uncrosses one
medial vertex realizes the divisor \(X_\rho\), and the residue of
\(\omega_\tau\) there is \(\pm\omega_\rho\) with an explicit sign
(Proposition~\ref{bp:physical-residues}). Along the other branches of
\(\rho\) compatible with \(X_\tau\) the form has order exactly zero
(Proposition~\ref{bp:other-coatom-orders}). The form \(\omega_\tau\) is
regular on the open branch and, in positive dimension, is the unique
rational top form with these poles and residues
(Theorem~\ref{bp:canonical-form}).

\paragraph{Positive geometries.}
The relative boundary of \(B_\tau\) is the union of the \(B_\rho\) for the
covers \(\rho\lessdot\tau\) (Theorem~\ref{bp:real-boundary}), and the
orientations for which the residue of \(\omega_\tau\) is \(\omega_\rho\)
are the boundary orientations (Theorem~\ref{bp:positive-pair}). A coordinate
reflection carries this pair to any other branch of \(\tau\), in either
half-spin component, again as a normal positive geometry
(Theorem~\ref{bp:transported-pairs}). Normality of the branches is
\paperone{normal-branches}.

\paragraph{A logarithmic model.}
The quotient \(Q_G=(\PP^1)^E/\Gamma_G\) is birational to \(X_\tau\). Away
from the points where a coordinate takes one of the values
\(0,\infty,\pm1,\pm\sqrt{-1}\) it is smooth
(Proposition~\ref{bp:prop:deck-smooth}). The stabilizers of these endpoint
values give lattices on the cones of the boundary, and a regular
projective subdivision gives a projective modification \(Y\to Q_G\),
defined over \(\R\) and the identity on that smooth open, with \(Y\) smooth
and simple-normal-crossings boundary. On \(Y\) the descended
trace has orders and iterated residues given by explicit lattice formulas,
and it is \((-1)^{d(d+1)/2}\) times the canonical form, in the sense of
Brown and Dupont \cite{BD25}, of the relative class of the oriented cube,
for \(d=|E|\) (Theorem~\ref{bp:deck-snc-model}). This model does not
replace \(X_\tau\): it is not shown that measurement extends to a
morphism from \(Y\) to \(X_\tau\), so the model does not describe the
boundary of \(X_\tau\) itself. Remark~\ref{bp:embedded-snc-comparison}
asks for a model on which it does.

\subsection{Conventions}\label{sec:intro-conventions}

\paragraph{Matchings.}
Use the quadratic form $\eta=\operatorname{diag}(1,-1,\ldots,1,-1)$
on $\C^{2n}$; other ground fields are specified where used. For
$n\ge2$, let $\tau$ be a perfect matching of the cyclically ordered
positions $[2n]$. The uncrossing order is generated by putting the
crossing matching above either planar resolution of two crossing chords.
By \paperone{matching-order} the rank of $\tau$ in this order is its
crossing number $d=\xing(\tau)$, the number of interlacing pairs of
chords; the rank of a plane or matroid always means its
linear-algebraic rank. Write $\rho\lessdot\tau$ for a lower cover of
$\tau$ and call $\rho$ a coatom of $\tau$. The crossing graph has the
chords as vertices and the interlacing pairs as edges; the endpoint sets
of its connected components are the coordinate blocks. The matching
positroid $M_\tau$ is the positroid with necklace $I_p(\tau)$, which takes
the earlier endpoint of each chord at cyclic start $p$. Write $\Pi_\tau$
for its variety in $\Gr(n,2n)$ and $\Pi_\tau^\circ$ for its open
necklace stratum. The positroid envelope of a matroid is the positroid
with the same necklace of lexicographically first bases in the cyclic
orders \cite[Section~3.6, arXiv:1111.3660v1]{KLS}. A local Pl\"ucker
trivialization divides all Pl\"ucker sections by a Pl\"ucker coordinate
nonzero on the chosen open.

\paragraph{Half-spin labels and branches.}
A block reference plane is a chosen maximal isotropic plane in a
coordinate block. The parity coordinate of a half-spin component of the
block, computed on a plane $L$ in that component, is the codimension in
$L$ of its intersection with the reference plane, taken modulo two
\paperone{half-spin-parity}. A block-spin label chooses one half-spin
component for each block. It is compatible with an ambient half-spin
component when the sum of its block parities equals the ambient parity
measured from the direct sum of the reference planes
\paperone{block-products}. For a refinement, compatible parity
coordinates use the direct sums of the finer reference planes as the
coarser reference planes.

An open branch $O_{\tau,\boldsymbol\delta}$ is the reduced component of
the isotropic open stratum with compatible block-spin label
$\boldsymbol\delta$. Its reduced closure $X_{\tau,\boldsymbol\delta}$
is called a principal branch, as in \paperone{normal-branches}. An
ambient family means an ambient half-spin component. The positive
half-spin family is the component through the row span of the matrix
with columns $(e_1,e_1,\ldots,e_n,e_n)$. Write $\OG_{\ge0}(n,2n)$ for the
isotropic locus admitting simultaneously nonnegative real Pl\"ucker
coordinates. The positive positroid cell $\Pi_\tau^{>0}$ consists of
points with positive real coordinates at all bases of $M_\tau$ in a
common Pl\"ucker lift and zero coordinates at the nonbases; its
intersection with $\OG_{\ge0}(n,2n)$ is $C_\tau^{>0}$. This cell is
nonempty and connected, and lies in a unique labelled branch in the
positive half-spin family \paperone{reduced-cactus-existence}. Write
$O_\tau$ for that open branch, $X_\tau$ for its reduced closure, and
$B_\tau=\overline{C_\tau^{>0}}^{\rm Eucl}$ for the Euclidean closure of
the cell. The coordinate reflection $r_J$ negates the positions in
$J\subseteq[2n]$; the even coordinate sign group consists of these sign
changes with $|J|$ even.

\paragraph{The paired chart.}
For a skew matrix $A=(a_{ij})$, the paired chart (the standard chart of
I) uses the lift with columns $c_{2j-1}=e_j+A_j$ and $c_{2j}=e_j-A_j$,
where $A_j$ is the $j$th column of $A$. Its pair sums are $2e_j$, and the
chart is the locus transverse to the isotropic summand spanned by the
paired differences. The minors $\Delta_I(A)$ use increasing column order.
For a set of indices $T$, $A_T$ is the principal submatrix with rows and
columns in $T$, both in increasing order. Put $N=\binom n2$ and
$\dd A=\bigwedge_{i<j}\dd a_{ij}$ in lexicographic order. Let
$I_j=[j,j+n-1]$ be the cyclic interval of length $n$ for any cyclic index
$j$; with a matching argument, $I_j(\tau)$ is the necklace entry. For
$1\le j\le n$ put $F_j=\Delta_{I_j}$ and $S_n=\prod_{j=1}^n F_j$. For each
interval denote the complete pairs, absent pairs and cut pairs by
$P_j,Z_j,T_j$, respectively, and put $p_j=|P_j|$ and
$\widehat G_j=(-2)^{-p_j}F_j$.

\paragraph{Cacti and networks.}
Identify marked points on a circle according to a noncrossing boundary
partition, called the shape of the resulting cactus; its disks meet at
the identified vertices. A cactus presentation $G$ is a network embedded
in this space, with edges in the disks apart from their endpoints and
with the marked vertices as its boundary. Several boundary labels can
denote the same vertex. A one-disk presentation with distinct boundary
labels is circular planar, and a presentation is clean if every graph
component meets the boundary. In each disk the medial diagram puts a
four-valent vertex at each edge midpoint and joins the midpoints of
consecutive edge darts around each corner of a graph vertex. At a marked
point the ends of the fan join the two adjacent medial boundary
positions, directly when the fan is empty. Strands follow opposite
half-edges through each medial vertex. A presentation is reduced when its
diagram is lensless: all strands are simple boundary-to-boundary arcs and
no two cross more than once. The medial matching pairs the endpoints of
those strands.

Use $V_\partial,V_{\rm int}$ for the boundary and interior vertices and
$v(G)=|V_{\rm int}|$. For $F\subseteq E$, $\partial F$ denotes the set of
odd-degree vertices and $t^F=\prod_{e\in F}t_e$. Write
$Z_S=\sum_{\partial F=S}t^F$ and $\Zi=\sum_{S\subseteq V_\partial}Z_S$.
The correlation of boundary labels $i,j$ is
$x_{ij}=Z_{\{b_i,b_j\}}/\Zz$ for distinct vertices and $1$ for coincident
vertices, with chart coordinate $a_{ij}=(-1)^{i+j+1}x_{ij}$ for $i<j$.
The normalized correlation lift is the paired column matrix for this
$A$; its row span is the measurement $\Phi_G$. The Ising coupling on
edge $e$ is $J_e$, with edge parameter $t_e=\tanh J_e$. The physical
values $J_e=0$ (deletion) and $J_e=+\infty$ (contraction) correspond to
$t_e=0$ and $t_e=1$. A physical face is a parameter face $t_e=0$ or
$t_e=1$ with one edge specialized; its child presentation is the
resulting deletion or contraction, and the face is reduced when its
child presentation is reduced.

In the disk, a boundary addition either joins two consecutive boundary
vertices by an edge or attaches a spike at a boundary vertex, making
that vertex interior and transferring its label to the other end of the
spike, with the conventions of
\cite[Definition~3.18, arXiv:1807.03282v4]{GP20}.

\paragraph{Orientations and residues.}
Choose an orientation on each positive cell, using the lexicographic
chart on the top cell, and a total order of edges on each graph. On
positive parameters let $\eps_G$ compare the ordered cube orientation
with that cell orientation. Boundaries are oriented with the inward
normal last. For a $d$-form, the normal-last residue is
$\ResB(\beta\wedge \dd q/q)=\beta|_{q=0}$; it equals $(-1)^{d-1}$ times
the normal-first residue, and multiplying $q$ by a local unit changes
neither.

\section{A guide to the first paper}\label{sec:guide}

The first paper I supplies the geometry of the branches and of the
measurement map. This section says which of its results are used, and
where. Appendix~\ref{sec:companion} groups the restated results by use and gives their numbers in I. It cites the sign-chart cover directly.

\paragraph{The measurement map.}
Every matching has a clean reduced cactus presentation, and its open
cube of positive edge parameters maps homeomorphically onto the positive
cell \paperone{reduced-cactus-existence},
\paperone{positive-parametrization}. Over \(\C\) the measurement
\(\Phi_G\) is dominant onto \(X_\tau\) and generically finite. It
identifies the function field of \(X_\tau\) with the fixed field of the
cut--cycle group \(\Gamma_G\), whose order \(2^{\dim Z_1(G;\F_2)+v(G)}\)
is the degree of \(\Phi_G\), and a general fiber is one
\(\Gamma_G\)-orbit \paperone{lem:deck-structure},
\paperone{thm:deck-identity}. Its differential has generic rank
\(|E|=\dim X_\tau\) \paperone{cor:deck-dim}. In Section~\ref{sec:cube}
these facts let the trace of the cube form over \(\Gamma_G\) descend to
\(X_\tau\) and let different presentations be compared
(Appendix~\ref{sec:app-deck}).

\paragraph{The top cell.}
The computation of Section~\ref{sec:top} follows the measured plane as edges are added,
using the boundary operations and the Pfaffian formula for correlations
\paperone{boundary-matrices}, \paperone{ising-pfaffians}, and locates
vanishing minors through the interval ranks of matching positroids
\paperone{lem:cyclic-rank}. The pole bound of
Theorem~\ref{bp:top-pole-bound} uses the cyclic minors \(F_j\): their
pair content and Newton vertex \paperone{lem:pair-content},
\paperone{thm:newton-vertex}, the identification of the zero set of
\(F_j\) with a top coatom \paperone{lem:facet-coatom}, and the Frobenius
splitting of the paired chart with multiplier \(S_n^{p-1}\)
\paperone{thm:chart-splitting-unconditional}, which makes each \((F_j)\)
radical (Appendix~\ref{sec:app-top}).

\paragraph{Poles, residues and the real boundary.}
In Sections~\ref{sec:divisorial-residues} and~\ref{sec:pairs}, branch labels and the complex closure order list the compatible coatom
primes of \(X_\tau\), along which the form must be controlled
\paperone{block-products}, \paperone{complex-closure-order}
(Appendix~\ref{sec:app-strata}). The root charts move a point of an open
branch to the branch one adjacent exchange higher
\paperone{thm:root-torsor}, \paperone{thm:no-escape}; they give the
étale chart along the open branch in
Proposition~\ref{bp:adjacent-open-stratum}
(Appendix~\ref{sec:app-root}). The physical faces of a clean reduced
cactus correspond to the coatoms \paperone{thm:face-coatom} and restrict
measurement to the child presentation \paperone{lem:face-identity},
which gives the residues of Proposition~\ref{bp:physical-residues}
(Appendix~\ref{sec:app-faces}). Regularity of each branch along its
compatible coatoms \paperone{lem:branch-r1} makes the local rings at
these divisors discrete valuation rings. Normality of the branches
\paperone{normal-branches}, and the uniqueness of a form with given
residues \paperone{residue-uniqueness}, which rests on their rational
singularities, enter only through the normality of the pairs in
Theorems~\ref{bp:positive-pair} and~\ref{bp:transported-pairs} and the
uniqueness of the canonical form in Theorem~\ref{bp:canonical-form},
which the definition of a positive geometry requires
(Appendix~\ref{sec:app-normal}). Existence of the canonical form, its
poles and its residues do not depend on them.

\section{Cube trace and changes of presentation}\label{sec:cube}

This section computes the trace of the cube form over the cut--cycle
group (Theorem~\ref{bp:cube-trace}) and shows, by following
star--triangle moves, that it descends to one form \(\omega_\tau\) on
\(X_\tau\) for all clean reduced presentations of \(\tau\)
(Theorem~\ref{bp:thm:ydelta-chain}).

Write $\mu(t)=\dd t/[t(1-t^2)]$ and let the wedges follow the
chosen edge order. The positive cube has product form
$\mathcal C_G=\bigwedge_e (1+t_e)\mu(t_e)$. Its deck trace will
be denoted by $W_G$.

\begin{theorem}[Cube trace]\label{bp:cube-trace}
On a clean cactus presentation,
\[
 W_G=\sum_{\gamma\in\Gamma_G}\gamma^*\mathcal C_G
     =2^{v(G)}\Zz\Zi\bigwedge_e\mu(t_e).
\]
\end{theorem}
\begin{proof}
Use the cut--cycle indexing in \paperone{lem:deck-structure}.
The pullback of the factor $(1+t_e)\mu(t_e)$ under
$t_e\mapsto s_et_e^{1-2[e\in C]}$ has coefficient
$t_e^{[e\in C]}s_e^{[e\in C]}(1+s_et_e)$ in the frame $\mu(t_e)$.
Here $s_e=-1$ on $\delta(S)$ and $+1$ elsewhere. The product of
$s_e$ over $C$ is $1$, since $|C\cap\delta(S)|=|\partial C\cap S|$
modulo two. The coefficient of $t^F$ in the sum over cuts is
\[
 \sum_{S\subset V_{\rm int}}(-1)^{|\partial F\cap S|}
 =2^{v(G)}[\partial F\cap V_{\rm int}=\varnothing].
\]
Every component meets the boundary, so that the cuts in this sum
are distinct. The sum over cycles contributes
$\sum_{\partial C=\varnothing}t^C=\Zz$. Multiplying gives the result.
\end{proof}

\begin{theorem}[Connectivity of reduced presentations]\label{bp:presentation-connectivity}
Two clean reduced cactus presentations with the same medial matching
are related by star--triangle moves. In the electrical formulation,
the cells described by the matching are parametrized by any
critical cactus presentation, equal grove measurements give
electrical equivalence, and electrically equivalent critical
presentations are related by these moves
\cite[Propositions 4.2(2) and 4.10 and Theorem 4.9, arXiv:1402.6261v4]{Lam18}.
For an ordinary disk the equivalent connectivity criterion is
equality of boundary connection sets \cite[Theorem 1, 1998 journal version]{CIM98}.
\end{theorem}

Cleanness cannot be dropped from the first sentence. Adding an
isolated interior vertex to a reduced presentation changes neither
its medial diagram nor its reducedness, since such a vertex has no
edge midpoint and no boundary fan (see the proof of
\paperone{reduced-cactus-existence}), and no star--triangle move
creates or removes an isolated vertex. In a reduced presentation the
isolated interior vertices are the only components that miss the
boundary, by the same proof, so cleanness says exactly that there are
none; equivalently, the statement holds for all reduced presentations
after deleting isolated interior vertices.

Consider a star with three distinct terminals $p_1,p_2,p_3$ and
interior center $c$. Its ordered edge weights are $(t_1,t_2,t_3)$.
The replacement triangle has weights $(x,y,z)$ on edges $12,23,13$
in that order. Let $H$ be the graph after removing the three legs
and their center. The adapted edge orders place the edges of $H$
first in the same order on both sides, followed by the local edges
in the orders displayed here. Use $G$ for the star presentation and $G'$ for the triangle
presentation. For any $U\subseteq V(H)$ define
$Z_U^H=\sum_{\partial F=U,\,F\subseteq E(H)}t^F$.

\begin{lemma}[Local partition functions]\label{bp:lem:ydelta-glue}
For a prescribed boundary parity set $T$, each partition function
is a sum of $Z^H_{T\triangle A}$ over $A=\varnothing,12,23,13$,
with coefficient rows
\[
 \begin{array}{c|cccc}
  &\varnothing&12&23&13\\\hline
 G&1&t_1t_2&t_2t_3&t_1t_3\\
 G'&1+xyz&x+yz&y+xz&z+xy .
 \end{array}
\]
The pair abbreviations refer to subsets of the three terminals.
\end{lemma}
\begin{proof}
Choose the edges of a subgraph inside the local star or triangle
first. Their parities at the terminals add by symmetric difference
to the parity supplied by $H$. At the star center the number chosen
must be even, so the first row records the empty set and three
two-edge subsets. At the triangle the empty set and full cycle
give the first entry. Each other parity is realized by an edge
and by the complementary pair of edges. This gives the second row.
\end{proof}

Set $D=1+xyz$ and consider the common effective parameters
\[
 (u,v,w)=(t_1t_2,t_2t_3,t_1t_3)
        =D^{-1}(x+yz,y+xz,z+xy).
 \tag{ST}\label{eq:st}
\]
\phantomsection\label{par:positive-triangle}
For legs $0<t_i<1$ there is a triangle with $x,y,z\in(0,1)$
realizing \eqref{eq:st}. The star weight
\[
 L(s)=\tfrac12\sum_{s_c=\pm1}\prod_{i=1}^3(1+t_i s_i s_c)
     =1+u s_1s_2+v s_2s_3+w s_1s_3
\]
is positive in each terminal spin sector. The four characters
$1,s_1s_2,s_2s_3,s_1s_3$ form a basis for functions of the spins
invariant under simultaneous sign reversal. Write $\log L$ in this
basis with constant term $b$ and coefficients $J_{12},J_{23},J_{13}$.
The coefficient of $s_1s_2$ gives
\[
 4J_{12}=\log\frac{(1+u)^2-(v+w)^2}{(1-u)^2-(v-w)^2}.
\]
The numerator exceeds the positive denominator by
$4(u-vw)=4t_1t_2(1-t_3^2)>0$. The analogous differences
$4(v-uw)$ and $4(w-uv)$ show positivity of the other couplings.
Now use $e^{Js_i s_j}=\cosh J(1+\tanh J\,s_i s_j)$
in the exponential of $\log L$. With $(x,y,z)$ the three
hyperbolic tangents, comparing constant coefficients gives
$e^b\cosh J_{12}\cosh J_{23}\cosh J_{13}=1/(1+xyz)$.
Comparing the other three coefficients gives \eqref{eq:st}.

\begin{proposition}[Locality of the move]\label{bp:prop:ydelta-local}
On \eqref{eq:st}, $Z_T(G')=D Z_T(G)$ for all boundary parities.
Both measurement maps agree at the related parameter values.
\end{proposition}
\begin{proof}
In the preceding coefficient table the lower row equals $D$ times
the upper row on \eqref{eq:st}. Division by the empty-parity
partition function removes this factor from every correlation,
hence from the chart. The move is a triangle move on the medial
and fixes its endpoint matching.
\end{proof}

\begin{lemma}[Eliminating two triangle weights]\label{bp:lem:ydelta-elim}
On the open where $D(1-ux)\ne0$, the generic reconstruction from
$(u,v,w)$ is
\[
 D=\frac{1-x^2}{1-ux},\qquad
 (y,z)=\frac{(v-xw,w-xv)}{1-ux},\qquad
 (vw-u)(x^2+1)+(1+u^2-v^2-w^2)x=0.
\]
The quadratic's discriminant is
$(1+u+v+w)(1+u-v-w)(1-u+v-w)(1-u-v+w)$.
\end{lemma}
\begin{proof}
Substitute $yz=uD-x$ into the definition of $D$. The two remaining
equations are linear in $(y,z)$ once $D$ and $x$ are fixed. Their
determinant is $1-x^2$, nonzero by the open condition. Inserting
their solutions into $yz=uD-x$ gives the quadratic after clearing
$(1-ux)^2$. Conversely, a root with $(1-ux)(1-x^2)\ne0$
defines $D,y,z$ by the displayed formulas. The quadratic gives
$yz=uD-x$, hence $D=1+xyz$, and the linear solution gives the
other two relations in \eqref{eq:st}. Thus the systems agree
on this open. The product of the quadratic roots is one when
$vw-u\ne0$, so the generic roots are $x,x^{-1}$.
The discriminant factors first as
$\big((1+u)^2-(v+w)^2\big)\big((1-u)^2-(v-w)^2\big)$.
\end{proof}

Let $\mathcal V$ be the torus with coordinates $(t_H,u,v,w)$.
Define the rational map $\pi_Y$ from the star and $\pi_\Delta$
from the triangle by retaining the parameters $t_H$ and using
their respective expressions for $(u,v,w)$ in \eqref{eq:st}.

\begin{proposition}[The common field]\label{bp:prop:ydelta-branchfree}
The maps $\pi_Y,\pi_\Delta$ have degree two. Their fixed fields for
the center flip and triangle inversion, respectively, both identify
with $\C(\mathcal V)$. For clean reduced presentations of matching
$\tau$, measurement is induced by one rational map
$\varphi:\mathcal V\dashrightarrow X_\tau$, and the two full deck
quotients identify via the common field $\C(X_\tau)$.
\end{proposition}
\begin{proof}
On the star, adjoining $t_1$ with $t_1^2=uw/v$ recovers the legs.
This is a quadratic extension of the independent effective
coordinates. On the triangle the product of the four distinct
discriminant hyperplanes is a nonsquare in $\C(u,v,w)$, and the
reconstruction is generically defined in its quadratic extension.
The two solutions are exchanged by simultaneous inversion
$(x,y,z)\mapsto(x^{-1},y^{-1},z^{-1})$, which preserves the effective
parameters. The star automorphism is simultaneous sign reversal.
Thus the correspondence is defined by the two maps to $\mathcal V$.
The coefficient table gives the common rational measurement.
For clean reduced presentations of matching $\tau$,
\paperone{thm:deck-identity} makes both measurements dominant
onto $X_\tau$. Since the maps to $\mathcal V$ are dominant,
the common rational measurement has image closure $X_\tau$.
In each abelian deck group the indicated order-two subgroup is
normal. The two quotient groups are both the full Galois group
of $\C(\mathcal V)/\C(X_\tau)$, by the fixed-field correspondence.
\end{proof}

Put $\mu_H=\bigwedge_{h\in E(H)}\mu(t_h)$ and
\[
 \Theta=\mu_H\wedge
       \frac{\dd u\wedge\dd v\wedge\dd w}{(u-vw)(v-uw)(w-uv)}.
\]

\begin{lemma}[Local Jacobians]\label{bp:lem:ydelta-descent}
The pullbacks of $\Theta$ are
$\mu_H\wedge 2\mu(t_1)\wedge\mu(t_2)\wedge\mu(t_3)$ on the star
and $\mu_H\wedge D^2\mu(x)\wedge\mu(y)\wedge\mu(z)$ on the triangle,
where the scalar multiplies the local wedge.
\end{lemma}
\begin{proof}
The star determinant is $2t_1t_2t_3$. Its first polar factor
is $u-vw=t_1t_2(1-t_3^2)$, and the other two follow by permuting
the legs. For the triangle the first factor is
$x(1-y^2)(1-z^2)/D^2$ and the other two are obtained by permutation.
Write $a=1-x^2$, $b=1-y^2$, $c'=1-z^2$. The Jacobian multiplied
entrywise by $D^2$ has diagonal
$(b+c'-bc',a+c'-ac',a+b-ab)$ and off-diagonal
rows $(za,ya)$, $(zb,xb)$, $(yc',xc')$ in column order.
The diagonal product minus the three transposition terms is
$abc'(1+x^2y^2z^2)$ by expansion; the two cycle terms add
$2abc'xyz$. Its determinant is $abc'D^2$, so the actual determinant
is $abc'/D^4$. Dividing the two Jacobians by their respective
products of polar factors gives the stated wedges.
\end{proof}

\begin{theorem}[One move]\label{bp:thm:ydelta-step}
For a move from a clean star presentation $G$ and with the adapted
edge orders, $W_G$ and $W_{G'}$ are the pullbacks of the same form
on $\mathcal V$.
\end{theorem}
\begin{proof}
Use $2^{v(G)-1}Z_\varnothing(G)Z_{\rm int}(G)\Theta$ on $\mathcal V$.
The partition factors depend only on its effective parameters.
The replacement preserves connectivity among the terminals
and retains the boundary, hence $G'$ is clean as well.
Theorem~\ref{bp:cube-trace} gives the closed form on both sides.
The star Jacobian supplies a factor of two. On the triangle the
factor $D^2$ multiplies the partition product to the triangle
partition product by Proposition~\ref{bp:prop:ydelta-local}, and
$v(G')=v(G)-1$.
\end{proof}

For one move, the identification of measurement fields is the
one obtained by pulling both into $\C(\mathcal V)$ via their common
map $\varphi$ in Proposition~\ref{bp:prop:ydelta-branchfree}.
For a chain the identification is the composition of these maps.

\begin{theorem}[Presentation independence]\label{bp:thm:ydelta-chain}
One rational top form $\omega_\tau$ satisfies the equality
\[
 \Phi_G^*\omega_\tau=\eps_G W_G
\]
on every clean reduced cactus presentation of $\tau$. The identifications along any chain of moves act as
the identity on $\C(X_\tau)$.
\end{theorem}
\begin{proof}
Choose a clean reduced cactus presentation $G$ of $\tau$ by
\paperone{reduced-cactus-existence}. If $\xing(\tau)=0$, every such
presentation has no edges by \paperone{cor:deck-dim}. The cube trace
is then $1$, so the orientation scalar supplies the required form.
There are no moves and the field is $\C$.

In positive dimension choose a nonzero
rational top form $\eta$ on $X_\tau$. Its pullback is nonzero
by the dimension and differential rank in \paperone{cor:deck-dim}.
Moreover $\Phi_G$ is deck-invariant by \paperone{thm:deck-identity},
so this pullback is deck-invariant. The trace $W_G$ is invariant
by the sum in Theorem~\ref{bp:cube-trace} and is nonzero by its
product formula. Thus $\eps_G W_G/\Phi_G^*\eta$ belongs to the
deck fixed field, identified with $\C(X_\tau)$ by
\paperone{thm:deck-identity}. Multiplying $\eta$ by the corresponding
function gives a unique descent for each $G$.

Each star--triangle move is supported in a disk. It preserves the
connections of the three terminals to one another and leaves
the graph outside the disk neighborhood fixed, so it preserves
the connected components as seen from the boundary, and cleanness.
The marked boundary and its identifications remain fixed.
On the medial diagram the move slides one strand past the
crossing of the other two in the local triangle. The endpoints
of the three local arcs are paired in the same way, and each
pair still crosses once there. The local arcs belong to distinct
strands in a reduced presentation, and the rest of their routes
and crossings are unchanged. This preserves the matching and
lenslessness in either direction. Thus all intermediate graphs
provided by Theorem~\ref{bp:presentation-connectivity} are clean
reduced cactus presentations of $\tau$.

Reordering edges changes $W_G$ and $\eps_G$ by the same sign.
Use the adapted orders for one move. The two Jacobians to
$\mathcal V$ computed in Lemma~\ref{bp:lem:ydelta-descent} are
positive at related positive parameters, whose existence on
the positive star cube follows from the triangle construction
above. Both positive cubes parametrize $C_\tau^{>0}$ by
\paperone{positive-parametrization}, so both signs compare
with the same cell orientation. Choose a positive star point
where measurement has full rank, using \paperone{cor:deck-dim}
and the Zariski density of the cube. The positive Jacobians and
the common factorization then give the same orientation sign
on the two sides. Theorem~\ref{bp:thm:ydelta-step} gives the same
form on $\mathcal V$ after pullback by $\varphi$.
Dominant separable pullback is injective, so the descents
coincide. Each identification of measurement fields fixes
$\C(X_\tau)$ by the common factorization, and the composition
along the chain does so as well.
\end{proof}

\section{The top form and staircase normalization}\label{sec:top}

This section computes \(\omega_\tau\) for the top matching, which pairs
each position with the antipodal one, and finds its poles. Write
\(A_{\rm TP}=2^{-n}\sum_{|I|=n}\Delta_I\) for the normalized sum of all
Pl\"ucker coordinates of the paired lift.

\begin{theorem}[Ambient normalization and polar divisor]\label{bp:top-pole-bound}
On the top half-spin variety in the positive family, the rational form
of Theorem~\ref{bp:thm:ydelta-chain} is
\[
 \Omega_{\rm top}=2^N\,\frac{A_{\rm TP}\dd A}{\prod_jF_j}
       =(-1)^N\,\frac{A_{\rm TP}\dd A}{\prod_j\widehat G_j}.
\]
Its only poles are simple poles along the positive cyclic coatom
closures.
\end{theorem}

Theorem~\ref{bp:top-pole-bound} is the base of the descending induction
in Section~\ref{sec:divisorial-residues}. There the form of a matching is
compared with the form of an adjacent parent: by
Proposition~\ref{bp:physical-residues} the child form is, up to sign, the
residue of the parent form along the child's branch, and
Proposition~\ref{bp:adjacent-open-stratum} shows that this residue is
regular on the open child branch once the parent form is known to have no
other poles near it. Every matching other than the top one has a
liftable index, and hence an adjacent parent \paperone{lem:liftable-index};
the top matching has none, so its poles are found directly.

The form is determined by its pullback along one dominant presentation.
We use a staircase network, whose calculation separates the
cyclic-minor factors, the divisor of the Jacobian and the scalar of
that Jacobian. Section~\ref{sec:tp-transport} relates the sum
\(A_{\rm TP}\) and the coordinate volume to a network,
Section~\ref{sec:staircase} carries out the staircase normalization, and
Section~\ref{sec:top-proof} proves Theorem~\ref{bp:top-pole-bound}.

\subsection{The total Pl\"ucker section and transport of volume}\label{sec:tp-transport}

\begin{theorem}[Algebraic total Pl\"ucker identity]\label{bp:thm:tp-algebraic}
For an alternating matrix $A$ with zero diagonal over a commutative ring,
\[
 A_{\rm TP}(A):=2^{-n}\sum_{|I|=n}\Delta_I(A)
   =\sum_{\substack{T\subseteq[n]\\ |T|\ {\rm even}}}
      (-1)^{\sum_{j\in T}j+|T|/2}\Pf(A_T).
\]
Over a ring where $2$ is not invertible, interpret the identity after
multiplying by $2^n$.
\end{theorem}
\begin{proof}
Work first in the exterior algebra on $e_1,\ldots,e_n$ over the
universal polynomial ring over $\Q$. The top coefficient of
$\prod_{\ell=1}^{2n}(1+c_\ell)$ is the sum of minors. The factors
for a single pair multiply to
$(1+2A_j\wedge e_j)(1+2e_j)$. Each even factor is central, and
$\sum_j A_j\wedge e_j=2\alpha$ with
$\alpha=\sum_{i<j}a_{ij}e_i\wedge e_j$. The product therefore equals
$\exp(4\alpha)\prod_j(1+2e_j)$. For a set of size $2m$, the
coefficient in the exponential is $4^m\Pf(A_T)$. The complementary
coefficient in the second product is $2^{n-2m}$. The sign for
ordering $T,T^c$ into $[n]$ is $(-1)^{\sum T-m(2m+1)}$.
Their product gives the claimed identity as an integral polynomial
identity, which specializes over any base ring.
\end{proof}

\begin{theorem}[Disk total Pl\"ucker identity]\label{bp:thm:total-plucker}
On a clean reduced disk presentation with distinct boundary labels
in cyclic order, $\Phi_G^* A_{\rm TP}=\Zi/\Zz$.
\end{theorem}
\begin{proof}
Let $\widetilde A$ be the skew matrix with upper entries
$x_{ij}$. In a
Pfaffian summand on $T$, every position contributes once to the
twist from $\widetilde A$ to $A$. Thus the product of twists is
$(-1)^{\sum T+|T|/2}$, independent of the matching in that summand.
For a finite Ising graph with zero field, expand the edge factors as
\[
 \exp(J_e\sigma_u\sigma_v)=\cosh J_e\,(1+t_e\sigma_u\sigma_v),
 \qquad e=uv,\quad t_e=\tanh J_e .
\]
The correlation on a vertex set $S$ is the expectation of
$\prod_{v\in S}\sigma_v$. In the numerator, summing over all
spin assignments selects exactly the edge subsets $F$ with
$\partial F=S$. Dividing by the sum for $S=\varnothing$
cancels the common factor and gives $Z_S/\Zz$.

The boundary Pfaffian identity \paperone{ising-pfaffians} therefore
evaluates $\Pf(\widetilde A_T)$ as $Z_T/\Zz$ for positive finite
couplings on the disk. The denominator $\Zz$ is positive on the
parameter cube $(0,1)^E$. Clearing denominators there gives a
polynomial identity on a Zariski dense set, so the equality holds
as an identity of rational functions in the edge parameters.
Sum over $T$ in Theorem~\ref{bp:thm:tp-algebraic}. Odd $T$ have
zero partition function.
\end{proof}

Write $Q=\Zz$ and $Z_{kl}=Z_{\{b_k,b_l\}}$ in the disk. The
Jacobian matrix in the raw skew coordinates is
\[
 \frac{\partial\widetilde A}{\partial t}=Q^{-2}\mathcal B,\qquad
 \mathcal B_{kl,e}=Q\partial_e Z_{kl}-Z_{kl}\partial_e Q,
\]
with rows in lexicographic order and columns in the edge order.

\begin{lemma}[Jacobian columns]\label{bp:lem:rank-two-column}
For a nonloop edge $e=uw$ put $G'=G\setminus e$. For any $k<l$
the entry $\mathcal B_{kl,e}$ is independent of $t_e$ and equals
\[
 Z'_{\{k,l\}\triangle\{u,w\}}Z'_\varnothing
    -Z'_{\{k,l\}}Z'_{\{u,w\}} .
\]
If the four vertices are distinct and occur on the outer face
of $G'$ in order $k,l,u,w$ up to rotation, the value is
$-(Z'_\varnothing)^2(x_k y_l-x_l y_k)$, with
$x_k=\langle \sigma_k\sigma_u\rangle_{G'}$ and
$y_k=\langle \sigma_k\sigma_w\rangle_{G'}$. In order $k,u,w,l$
up to rotation the sign is positive.
\end{lemma}
\begin{proof}
Expand both partition functions in $t_e$. The constant
coefficient is the deletion polynomial. The linear coefficient
toggles parity at $u,w$. The Wronskian of the two affine-linear
polynomials gives the first identity. For the stated orders, mark the four outer-face vertices
$k,l,u,w$ and apply the four-spin Pfaffian \paperone{ising-pfaffians}
to $G'$. The expansion and density argument in the proof of
Theorem~\ref{bp:thm:total-plucker} give the Pfaffian identity for the
ratios $Z'_S/Z'_\varnothing$ as rational functions.
Subtract the term $x_{kl}x_{uw}$ from it. In order $k,l,u,w$
the surviving terms are $-x_{ku}x_{lw}+x_{kw}x_{lu}$. Moving $l$
to the end gives $x_{ku}x_{wl}-x_{kw}x_{ul}$ in order $k,u,w,l$.
\end{proof}

A build starts at the empty disk and performs one boundary addition
at a time. For a step of parameter $t$, write $Q_{\rm new}=\lambda Q_{\rm old}$,
and set $\nu=1-t^2$ for an edge and $\nu=t$ for a spike.
The edge adds $tZ_{T\triangle\{i,j\}}$ to $Z_T$ so that
$\lambda=1+t\widetilde a_{ij}$, where the raw two-point correlation
uses the two adjacent boundary vertices. A spike multiplies
$Z_T$ by $t^{[i\in T]}$ and has $\lambda=1$.

\begin{lemma}[Transport of volume]\label{bp:lem:transport}
For the map $\Psi$ of skew charts induced by a boundary addition
at fixed $t$, the Jacobian determinant with respect to the incoming
skew entries is $\nu^{n-1}\lambda^{2-2n}$.
\end{lemma}
\begin{proof}
The two-column action in \paperone{boundary-matrices} has block
$B=d_0^{-1}\bigl(\begin{smallmatrix}1&u_0\\u_0&1\end{smallmatrix}\bigr)$,
with $(d_0,u_0)=(c_e,s_e)$ for a spike and $(s_e,c_e)$ for an
edge, up to the sign of $u_0$ at the wrap. The entries satisfy
$c_e^2+s_e^2=1$. For $D=\operatorname{diag}(1,-1)$, direct multiplication gives
\[
 B^{\mathsf T}DB=\frac{1-u_0^2}{d_0^2}D=D,\qquad
 \det B=\frac{1-u_0^2}{d_0^2}=1.
\]
The same equality holds for $-D$, covering the other order of
the two signs of $\eta$. The other columns are fixed.
In hyperbolic coordinates the row span is represented by $[I,A]$.
Write this isometry in blocks
$\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ and put
$L=a+Ac$. Then $A'=L^{-1}(b+Ad)$ and the derivative in direction
$U$ is $L^{-1}U(d-cA')$. Orthogonality and skew symmetry give
\[
 L(d-cA')^{\mathsf T}
   =(a+Ac)d^{\mathsf T}+(b+Ad)c^{\mathsf T}=I .
\]
Consequently the derivative is skew congruence by $L^{-1}$, of
determinant $(\det L)^{-(n-1)}$. The same determinant holds in
raw entries, since the coordinate twist is constant.

Here $L$ has columns given by half the new pair sums before
renormalizing. For a spike these are unchanged except for the
multiplier $t^{-1}$ at the spiked pair. For an edge between labels
$i$ and $j=i+1$, the changed columns are
\[
 e_i+\tfrac12(\alpha-1)(e_i-A_i)+\tfrac12\beta(e_j+A_j),
 \qquad
 e_j+\tfrac12\beta(e_i-A_i)+\tfrac12(\alpha-1)(e_j+A_j),
\]
where $\alpha=(1+t^2)/(1-t^2)$ and $\beta=2t/(1-t^2)$.
On rows $i,j$ the block is
$\lambda(1-t^2)^{-1}\bigl(\begin{smallmatrix}1&t\\t&1\end{smallmatrix}\bigr)$.
At the wrap the off-diagonal entries gain the wrap sign, and the
same sign in $a_{n1}$ gives the same value of $\lambda$.
All other columns are unchanged. The edge gives $\det L=\lambda^2/\nu$
and the spike gives $\det L=\nu^{-1}$, as needed.
\end{proof}

For an infinitesimal generator $\Xi$, use $\Xi^\#$ for its
induced vector field on the skew chart.

\begin{proposition}[Factorization along the build]\label{bp:prop:bott-samelson}
Let $\Psi_1,\ldots,\Psi_N$ be a build, with $\widetilde A^{(0)}=0$.
Write $J_k$ for the differential of the $k$th fixed-parameter
map at the preceding point, and $u_k=\partial_{t_k}\Psi_k$ there.
Then, with $\nu_G=\prod_k\nu_k$,
\[
 \det\left(\frac{\partial\widetilde A}{\partial t}\right)
 =\nu_G^{n-1}Q^{2-2n}\det[v_1,\ldots,v_N],\qquad
 v_k=(J_k\cdots J_1)^{-1}u_k .
\]
If $\Xi_k$ generates the move with reparametrization
$f_k'=\nu_k^{-1}$, then
$J_k^{-1}u_k=f_k'(t_k)\Xi_k^\#(\widetilde A^{(k-1)})$.
\end{proposition}
\begin{proof}
The $k$th parameter column is $J_N\cdots J_{k+1}u_k$.
Factor out the full differential $J_N\cdots J_1$ and use the
preceding lemma and $\prod_k\lambda_k=Q$. A spike is the
exponential with parameter $\log t_k$ of the negative block
swap generator. An edge uses $\operatorname{arctanh}(t_k)$
and twice the signed swap generator. In each case the field
of the generator is carried to itself by the flow. Differentiating
in the original parameter yields the asserted factor $f_k'$.
\end{proof}

\begin{lemma}[Number of cut pairs]\label{bpx:cut-pair-count}
The cut pairs of $I_j$ are exactly those at its ends listed in
\paperone{lem:cut-pairs}. In particular,
\[
 |T_j|=[j\ \mathrm{even}]+[j+n\ \mathrm{even}],\qquad
 p_j=\frac{n-[j\ \mathrm{even}]-[j+n\ \mathrm{even}]}2,
\]
where the brackets are indicators.
\end{lemma}
\begin{proof}
A pair consists of two cyclically adjacent columns, so it is
cut only if its internal gap is a boundary gap of $I_j$.
These gaps lie immediately before $j$ and $j+n$ and are
distinct. The gap before a position lies within a pair exactly
when that position is even. The endpoint descriptions in
\paperone{lem:cut-pairs} give the corresponding pairs and the
columns kept. Substituting their count into $2p_j+|T_j|=n$
from the same result gives the formula for $p_j$.
\end{proof}

\begin{theorem}[Regular sequence of cyclic minors]\label{bp:thm:regular-sequence}
For $n\ge3$ and any $J\subseteq[n]$, the common zero scheme of
$F_j$ for $j\in J$ is nonempty of pure codimension $|J|$ in the
skew chart. In particular $F_1,\ldots,F_n$ is a regular sequence
in any order.
\end{theorem}
\begin{proof}
Work over $\F_p$ for odd $p$. At a prime of height $h$ containing
$r$ factors of $S_n$, the local regular ring has maximal ideal
$\mathfrak m=(z_1,\ldots,z_h)$. If $r>h$, then
$S_n^{p-1}\in\mathfrak m^{r(p-1)}\subseteq(z_1^p,\ldots,z_h^p)$.
The containment follows by counting exponents of the $h$ parameters.
Localize the polynomial Frobenius trace from
\paperone{lem:compatible-splitting}. Here Frobenius pushforward
commutes with localization by
$F_*(a/s)=s^{-1}F_*(as^{p-1})$. Its linearity carries
$F_*(z_i^p b)$ to $z_i\Tr(F_*b)$, so the local trace sends
the indicated Frobenius power into $\mathfrak m$. This contradicts
$\Tr(F_*S_n^{p-1})=1$ from
\paperone{thm:chart-splitting-unconditional}. Taking $r=|J|$ gives a
height lower bound, and the height theorem gives equality at
minimal primes. Lemma~\ref{bpx:cut-pair-count} gives
$2p_j\ge n-2>0$, so each $I_j$ has a complete pair. The minors
thus vanish at the origin,
also seen from the lowest terms in \paperone{thm:newton-vertex}.

A Gr\"obner basis of $(F_j:j\in J)$ over $\Q$, together with
its ideal membership expressions in both directions and
its reductions of the $S$-polynomials, specializes with the
same initial monomials for all but finitely many primes.
This transports the dimension $N-|J|$ to characteristic zero.
The height theorem bounds each component by codimension at most
$|J|$, giving purity. Inducting on prefixes in any order, the
previous prefix is a complete intersection and hence unmixed.
The next factor is in none of its minimal primes by the height
increase. This gives regularity of the sequence.
\end{proof}

\begin{proposition}[Divisibility by the empty-parity factor]\label{bp:prop:zorder}
Along a build the polynomial $\det\mathcal B$ is divisible by
$Q^{(n-1)(n-2)}$.
\end{proposition}
\begin{proof}
Let $h_{k-1}$ be the product of the first $k-1$ group elements,
in the order in which they act on the right, and write
$\operatorname{Ad}(h)\Xi=h\Xi h^{-1}$.
The infinitesimal equivariance of the action gives
\[
 v_k=f_k'(t_k)\big(\operatorname{Ad}(h_{k-1})\Xi_k\big)^\#(0).
\]
Indeed, for a row-span matrix $x$ at the origin,
$x\,h_{k-1}\exp(s\Xi_k)=x\exp\!\big(s\,h_{k-1}\Xi_kh_{k-1}^{-1}\big)h_{k-1}$,
so the differential of the composite moves the vector
field of the conjugated generator to the vector field of the
original generator. Evaluation at the fixed chart origin is
linear in the generator. The conjugating factors $h_{k-1}$ and
$h_{k-1}^{-1}$ are products of the blocks and their inverses,
which have the same denominators. The adjoint matrices for a spike are
Laurent polynomials in $t_k$. For an edge their denominators
are powers of $1-t_k^2$, by the entries of the two-column block
and its inverse. Thus the determinant of the $v_k$ can have
poles only on the parameter divisors $t_k=0,\pm1$. None of these
divides $Q$: the specialization to that divisor has constant
term $1$ in the other parameters because the build has no loops.
Multiply the preceding factorization by $Q^{2N}$. The displayed
power of $Q$ is $2N+2-2n$, and the remaining rational factor
has no poles on any component of $V(Q)$, giving divisibility.
\end{proof}

\subsection{The staircase normalization}\label{sec:staircase}

\subsubsection*{The staircase and its cyclic minors}

\begin{theorem}[Restrictions from dominance]\label{bp:thm:zgen-dominance}
A clean $N$-edge disk presentation dominant in the skew chart is
connected, has no loops or parallel edges, and its internal
vertices have degree at least three. At a cut vertex at most one
of the attached components carries at least two boundary labels.
Every attached component with at most one boundary label consists
of a single boundary vertex joined by one edge. In particular,
there is at most one cyclic block, where blocks are generated by
the relation of lying on a common circuit.
\end{theorem}
\begin{proof}
A disconnected graph has zero correlations between the boundary
sets of two components, both of which are nonempty by cleanness.
A loop contributes the common factor $1+t_e$ to the partition
functions. Two parallel weights enter the ratios only through
$(t_1+t_2)/(1+t_1t_2)$ by separating even and odd edge choices.
At degree one an internal incident edge is unused by the
parity rule. At degree two only the product of the two incident
weights enters. Each phenomenon bounds the image dimension by
less than $N$.

For a cut vertex $u$, divide the attached components into
two groups with $p,q>0$ boundary labels, excluding $u$ if it is
boundary. With $u$ fixed the groups separate. The cross correlations
factor as $\langle\sigma_k\sigma_u\rangle\langle\sigma_u\sigma_l\rangle$,
since the conditional expectations are odd as functions of
$\sigma_u$. The $p\times q$ cross block of the correlation matrix has rank
at most one. Its rank-one locus has dimension $p+q-1$, since a
nonzero outer product is parametrized by two vectors up to one
scaling. The two within-group blocks have at most
$\binom p2+\binom q2$ coordinates. If $u$ is boundary, there are
another $p+q$ coordinates for correlations with $u$. Writing
$s=1$ in that case and $s=0$ otherwise, dominance gives
\[
 \binom{p+q+s}{2}
 \le \binom p2+\binom q2+(p+q-1)+s(p+q).
\]
This is $pq\le p+q-1$ in either case, so
$(p-1)(q-1)\le0$. Thus two components each carrying two or more
labels are impossible.

Let $D$ consist of an attached component with at most one boundary
label together with $u$ and its attachment edges, and let $G'$
be the remaining graph, with $u$ marked there. The two graphs
meet only at $u$. If the attached component has no boundary
label, the odd set of its contribution lies in $\{u\}$ and is
therefore empty. Its factor $Z^D_\varnothing$ cancels from every
correlation, losing at least one edge variable. With one label $b$,
the parity argument gives the same cancellation for pairs not
involving $b$. For a pair $b,v$ the odd set in $D$ is $\{b,u\}$,
so the correlation equals $\theta x'_{uv}$ with
$\theta=Z^D_{\{b,u\}}/Z^D_\varnothing$ and $x'_{uv}$ measured in
$G'$, using $x'_{uu}=1$ if $v=u$. Thus the correlations depend
on at most $|E(G')|+1$ parameters. Dominance forces
\[
 N\le |E(G')|+1=N-|E(D)|+1 .
\]
Since $D$ contains an attachment edge, it has exactly one edge,
which joins $b$ to $u$. Two
different cyclic blocks in a connected graph are separated by
a cut vertex at which each of their sides contains at least
two edges, because loops and parallel edges are excluded.
The restriction just proved excludes this configuration.
\end{proof}

\begin{lemma}[Bridges]\label{bp:lem:bridge-pendant}
In a clean dominant $N$-edge disk presentation every bridge
is pendant at a boundary vertex.
\end{lemma}
\begin{proof}
The two sides, with $p$ and $q$ boundary vertices, contribute
cross correlations of the form $x_k t_e y_l$, by parity on
either side of the bridge. Both sides have boundary, since with
a boundary-free side the ratios are independent of $t_e$.
Dominance forces $pq\le p+q-1$, so one side has a single label.
Its effect together with the bridge is one scalar multiplying
the correlations with that label. If the side had even one edge
of its own, this would lower the image dimension. The side is
therefore the boundary leaf.
\end{proof}

\begin{lemma}[Consecutive boundary ends]\label{bp:lem:zgen-consecutive}
An edge of a build that joins two final boundary vertices joins
cyclically consecutive labels.
\end{lemma}
\begin{proof}
A label stays at its current vertex until a spike replaces it;
the old vertex then remains interior. A spike edge thus has
an interior endpoint thereafter. A boundary-edge move joins
two consecutive current labels, which are still consecutive
if both vertices remain on the boundary.
\end{proof}

A gap $g$ is the adjacent pair of positions $g,g+1$. An odd gap
$2p-1$ carries a spike at $p$, and an even gap $2p$ carries an
edge at labels $p,p+1$. The empty matching pairs the two
positions at every label.

\begin{lemma}[Exchange at a gap]\label{bp:lem:zgen-exchange}
The new local medial crossing at a boundary addition exchanges the
partners at the gap. If these two positions are on distinct chords,
the exchange increases the crossing count by one when the chords
are disjoint in the crossing graph and decreases it by one when they
cross.
\end{lemma}
\begin{proof}
In the local medial picture a new edge inserts a crossing between
the two strands bordering the relevant arc, and a spike does so
between the two strands bordering the label. The two strands enter
at exchanged boundary positions and all older endpoints are
retained. The local block in \paperone{boundary-matrices} uses exactly
these two positions. For any third chord the two adjacent positions
lie on the same side, so the sum of its crossing indicators with
the affected chords is unchanged. The mutual crossing is toggled,
as in \paperone{lem:r4-trichotomy}.
\end{proof}

\begin{theorem}[The staircase]\label{bp:thm:zgen-staircase}
The gap sequence
\[
 B_n=(2)(4,3)\cdots(2n-2,2n-3,\ldots,n)
\]
builds a clean reduced disk presentation $G_n^{\rm st}$ of the top
matching, and its measurement is dominant in the skew chart.
\end{theorem}
\begin{proof}
The block of $h$ moves uses the gaps $2h,2h-1,\ldots,h+1$.
Before it, the first $2h$ positions are paired antipodally
within those positions, and the remaining labels are paired at their
own gaps. Right after move $(h,t)$ at gap $k=2h-t$, $0\le t<h$,
the chords on the first $2h+2$ positions are
\begin{equation}\label{eq:stair-matching}
 \{i,i+h\}\ (1\le i<h-t),\quad
 \{i,i+h+1\}\ (h-t\le i\le h),\quad \{k,2h+2\}.
\end{equation}
To see the update, before that move the partners of $k,k+1$
are $h-t,2h+2$. Both endpoints of the second chord are beyond
the first, so the gap is liftable. Exchanging these partners
gives \eqref{eq:stair-matching} and at $t=h-1$ gives the antipodal
matching on $2h+2$ positions. This proves the claim by induction,
starting with one paired label. Each move contributes one medial
vertex and increases the matching rank by one. Thus the resulting
medial graph is reduced: each interlacing pair requires a crossing,
and the final crossing count equals the number of vertices.
The disk construction preserves cleanness and the cyclic boundary
order. There are $N$ edges and the terminal matching is antipodal,
whose positroid is uniform by the interval rank formula
\paperone{lem:cyclic-rank}.

Apply the clean reduced cactus clause of \paperone{positive-parametrization}
to this disk presentation. Measurement contains the
entire positive top cell, of real dimension $N$, in its image.
Within the skew chart this cell is open in the real chart:
its defining condition is strict positivity of the Pl\"ucker
coordinates with a common projective sign. A polynomial in the
$N$ skew entries vanishing on that open vanishes identically.
This gives dominance and hence a nonzero Jacobian in
characteristic zero before the Jacobian divisor argument.
\end{proof}

For a partial build put $\widehat\Delta_I=Q^2\Delta_I(A)$.

\begin{lemma}[Transport of minors]\label{bp:lem:plucker-transport}
At a move of gap $g$ and edge parameter $t$, set
$\chi=2t/(1+t^2)$ and $\varsigma=(1-t^2)/(1+t^2)$.
Use $(\alpha,\beta,\kappa)=(\chi^{-1},\varsigma/\chi,t)$
for a spike and $(\varsigma^{-1},\chi/\varsigma,1-t^2)$ for
an edge. If $I$ splits the gap, its new unnormalized minor is
$\kappa(\alpha\widehat\Delta_I+\beta\widehat\Delta_{s_g I})$,
using old minors on the right. If it contains both or neither,
the new minor is $\kappa\widehat\Delta_I$.
\end{lemma}
\begin{proof}
Expand in the two columns of the isometry in
\paperone{boundary-matrices}, as checked in Lemma~\ref{bp:lem:transport}.
The displayed entries give $\alpha^2-\beta^2=1$ in both cases
since $\chi^2+\varsigma^2=1$. This determinant is unchanged
when $\beta$ changes sign at the wrap. Both columns therefore
contribute a factor of one, whereas a single column gives the two terms.
In the wrap case the sign $(-1)^{n-1}$ in the block cancels
the sign of moving that column to the other end of the minor.
The normalization by pair sums divides every minor by $\det L$,
with $L$ as in Lemma~\ref{bp:lem:transport}. The multiplier on
$Q$ is $\lambda$, so the common prefactor is $\lambda^2/\det L$.
This is $\kappa$ in both cases.
\end{proof}

Write $\tau_m$ for the matching after move $m$ of a build of the
top matching. For $I_j$ take the backward trajectory
$W_N=I_j$, $W_{m-1}=s_{g_m}W_m$. Call the gap split when $W_m$
contains exactly one of its two positions. Let $\mathcal E_j$
consist of the spike moves with unsplit gap and the edge moves
with split gap in this trajectory.

The empty flag is the presentation before the first move, with
all boundary labels and no edges.

\begin{lemma}[The final set of the backward trajectory]\label{bp:lem:trajectory-lands}
Each $W_m$ is a transversal of $\tau_m$, and the unnormalized
minor at the empty flag is $1$.
\end{lemma}
\begin{proof}
The length-$n$ cyclic interval takes exactly one member of
each antipodal chord. Each backward move applies the same
permutation to the set and the matching, preserving this
property. At the empty graph the columns of each pair both
equal $e_i$. Selecting one from every pair gives determinant
$1$ in column order and $Q=1$.
\end{proof}

\begin{lemma}[One trajectory factor]\label{bp:lem:step-factors}
The unsplit factors are $t$ at a spike and $1-t^2$ at an edge.
The coefficients of the swapped minor at a split are
$(1-t^2)/2$ at a spike and $2t$ at an edge.
\end{lemma}
\begin{proof}
The first two are $\kappa$ in Lemma~\ref{bp:lem:plucker-transport}.
For the swapped term the product is $\kappa\beta$.
Inserting $\chi$ and $\varsigma$ gives the last two factors.
\end{proof}

At a split, call the $\alpha\widehat\Delta_I$ summand in
Lemma~\ref{bp:lem:plucker-transport} the keep term and its
unswapped $\widehat\Delta_I$ the keep minor.
The vanishing condition for this trajectory is
\begin{equation}\label{eq:keep}
 \widehat\Delta_{W_m}(G_{m-1})=0
 \qquad\text{at every split}.
 \tag{V}
\end{equation}
Here $G_{m-1}$ is the presentation before that move.

\begin{theorem}[Cyclic-minor factorization under \eqref{eq:keep}]\label{bp:thm:facet-half-under-V}
If \eqref{eq:keep} holds along the build, the cyclic minors satisfy
\begin{equation}\label{eq:facet-factors}
 \Phi_G^*F_j
 =2^{c_j}Q^{-2}\prod_{e\in\mathcal E_j}t_e
                 \prod_{e\notin\mathcal E_j}(1-t_e^2),
 \qquad c_j=|\mathcal E_j|-v(G).
 \tag{F}
\end{equation}
\end{theorem}
\begin{proof}
At a split the keep term drops out by \eqref{eq:keep}, so
iterating the two-column formula follows just the swapped
trajectory. The terminal value at the empty graph is $1$.
The factors of $2$ have total exponent
$\#\{\text{split edges}\}-\#\{\text{split spikes}\}$.
There is one interior vertex gained per spike. Hence this
exponent is $|\mathcal E_j|-v(G)$, and the remaining factors
are exactly those displayed.
\end{proof}

A legal raise at gap $k$ is the cover obtained by exchanging
the endpoints at a liftable index of the lower matching.
When the matching is written as an involution,
$\sigma=s_k\rho s_k$ is the matching denoted $s_k\rho$ in
Appendix~\ref{sec:app-root}.

\begin{lemma}[Necklace transport]\label{bp:lem:necklace-gap-transport}
For a legal raise $\rho\lessdot\sigma=s_k\rho s_k$,
$I_i(\rho)=s_k I_i(\sigma)$ for $i\ne k+1$.
For $i=k+1$ the two necklace elements differ.
\end{lemma}
\begin{proof}
At a cyclic start other than $k+1$, the two positions at
the gap occur consecutively in the linear order. Exchanging
them does not change which endpoint of a chord is earlier,
apart from the corresponding exchange of names; no chord has
both endpoints at the gap. For start $k+1$, the position $k$
is last. With $\rho(k)=a,\rho(k+1)=b$, the two affected earlier
endpoints are $k+1,a$ before the exchange and $k+1,b$ after it.
\end{proof}

We use the complement symmetry of the basis criterion. For
a cyclic interval $U$, its complement is cyclic and has rank
$n-\operatorname{inn}_\rho(U)$, the number of chords not
contained in $U$. Thus the rank inequality for $W^c$ on $U$
is exactly the inequality for $W$ on $U^c$.
A basis is therefore equivalent to a complementary basis.

\begin{lemma}[Vanishing at a necklace split]\label{bp:lem:keep-vanishing-necklace}
If $W=I_i(\sigma)$ or $W=I_i(\sigma)^c$ splits a legal raising
gap, it is a nonbasis of the lower matching $\rho$.
\end{lemma}
\begin{proof}
The necklace maximizes the number of chosen positions in
every prefix of the cyclic order by \paperone{lem:cyclic-rank}.
It is therefore the first basis in the lexicographic order. The
lower cell is nonempty by \paperone{reduced-cactus-existence}.
Each lower basis minor is nonzero there, so it cannot vanish on
the upper cell, whose closure contains the lower one by
\paperone{positive-closure}. Thus all lower bases are upper bases. If the upper necklace basis belonged to the
lower matroid, it would be first there too. The transport
formula gives distinct bases at all split starts, including
the exceptional start $k+1$. Complement symmetry gives the
other case.
\end{proof}

\begin{lemma}[Interval test for a split]\label{bp:lem:V-criterion}
In cyclic order $p,q,b,a$ with $q=p+1$, a legal raise changes
$\{p,a\},\{q,b\}$ into $\{p,b\},\{q,a\}$. A transversal $W$ of the
raised matching is a nonbasis of the lower matching precisely
when it is tight for the raised interval rank on some
$[x,p]$ with $b<x\le a$ or $[q,y]$ with $b\le y<a$, in that
cyclic order.
\end{lemma}
\begin{proof}
A raised transversal satisfies all upper interval inequalities.
The count of enclosed chords can increase in descending only
when the intersection with the four indicated positions is
one of the two lower chords. Intersections of size zero, one,
three or four give equal counts. The two raised chords cannot
occur alone as interval intersections, since their endpoints
alternate. The two possible lower chords give exactly the two
families of intervals in the statement. On them the rank
drops by one and elsewhere it is unchanged. This proves the
test using \paperone{lem:cyclic-rank}. For a transversal,
tightness on $U$ is equivalent to taking the endpoint in $U$
of every chord straddling $U$.
\end{proof}

\begin{lemma}[Vanishing at a forced-pivot split]\label{bp:lem:V-pivot}
Let $\rho\lessdot\sigma$ be a legal raise at $k$, and let $i$ be
liftable for $\sigma$. If $P_i(\sigma)$ or its complement splits
the gap $k,k+1$, it is a nonbasis of $\rho$.
\end{lemma}
\begin{proof}
Write the raised chords as $\{k,b\},\{k+1,a\}$ in cyclic order
$k,k+1,b,a$. For the liftable gap at $i$ write its two partners
as $c=\sigma(i),d=\sigma(i+1)$, in cyclic order $i,i+1,d,c$.
By the definition of $P_i$ in Appendix~\ref{sec:app-root},
$P=P_i(\sigma)$ selects the earlier endpoint from each chord
in the order starting at $i$, except
that it selects $d$ from $\{i+1,d\}$. This selection is a
transversal. A tight interval in Lemma~\ref{bp:lem:V-criterion}
can be located as follows. In the list, inequalities between
positions use the indicated cyclic arcs.

\begin{itemize}[leftmargin=1.5em]
\item If $i=k+1$, then $c=a$ and $d$ is strictly between $i+1$
and $a$ in that order. The interval $[k+1,a-1]$ is an initial
segment and contains the entire exceptional chord. All chords
straddling the interval have the earlier endpoint inside.
\item If $i=k-1$, then $d=b$. Take $[k+1,b]$. The selected
endpoint of $\{k,b\}$ is $b$. The chord at $i$ has both ends
outside this interval since $c$ follows $b$ in the order from
$i$. Every other straddling chord starts inside the interval
in that order.
\item If $i\in[k+2,b]$, neither $k$ nor $k+1$ is earlier than
its partner. The exceptional endpoint cannot be $k+1$: that
would require $i+1=a$, possible in this range only at
$i=b,a=b+1$, where the two chords cross. The split thus
forces $d=k$ and $i=b-1$. Take $[b+1,k]$. The chosen endpoint
of $\{b,k\}$ is inside. The chord at $i$ has both ends outside,
since $c$ follows $k$ in the order from $i$. All other
straddling chords have their earlier endpoints inside.
\item If $i\in(b,a]$, then $k$ is earlier than $b$. The split
selects $k,a$; here $k$ cannot be $i+1$, as that would require
$i=a=k-1$ and the gap at $i$ would cross. If $d\in[i,k]$,
use that initial segment, which contains the exceptional chord.
Otherwise $d$ and $c$ are after $k$ in the order from $i$.
Use $[i+2,k]$, which excludes both chords at $i,i+1$ and is
initial for all others. Its start is at most $a$: if $i+1=a$,
then $d=k+1$ against the split selection, and if $i=a$, then
$c=k+1$ forces $d\in[i,k]$.
\item If $i\in(a,k-1)$, both gap positions are earlier than
their partners and neither is the exceptional excluded
position $i+1$. There is no split.
\end{itemize}
In each split case the stated interval has one of the two
shapes in the interval test and takes the selected endpoints
of every straddling chord. Thus $P$ fails the lower basis
criterion. Apply the complement symmetry of that criterion
when $P^c$ splits.
\end{proof}

\begin{proposition}[Vanishing along $B_n$]\label{bp:prop:V-staircase}
Condition \eqref{eq:keep} holds for every length-$n$ cyclic
interval along $B_n$.
\end{proposition}
\begin{proof}
It suffices by complement symmetry to use $1\le j\le n$.
For an interval of integers write $\mathrm{Ev}$ and $\mathrm{Od}$
for its even and odd positions, with an empty interval interpreted
as the empty set. After move $(h,t)$ with gap $k=2h-t$, the
backward trajectory from $I_j$ is
\[
\begin{cases}
 ([h+1,2h+2]\setminus\{k\}) \cup \mathrm{Ev}[2h+4,2j-2]
 \cup\{2j-1\}\cup\mathrm{Od}[2j+1,2n-1], & h\le j-2,\\
 [j,2j-1]\cup\mathrm{Od}[2j+1,2n-1], &h=j-1,\\
 [j,h+j-1]\cup\{k\}\cup\mathrm{Od}[2h+3,2n-1],
   &h\ge j,\ t\le h-j,\\
 [j,h+j]\cup\mathrm{Od}[2h+3,2n-1], &h\ge j,\ t>h-j.
\end{cases}
\]
Indeed, at the end of the top block the set is $I_j$. Undoing a
block uses adjacent swaps in increasing gap order $h+1,\ldots,2h$.
For $h\ge j$ the element $h+j$ moves up to $2h+1$, one place at
each gap from $h+j$ onward; the earlier gaps exchange equal
memberships. For $h=j-1$ every gap is inside the set. For
$h\le j-2$ the missing element $h+1$ of $[h+1,2h+2]$
moves upward to $2h+1$, so each chosen element from $h+2$ through
$2h+1$ steps down once. The part above $2h+2$ is unchanged through
that block. At its start the first part is then $[h+1,2h]$ with the
even endpoint $2h+2$ selected at the next label. These updates
also give the incoming sets for the next blocks and prove the
display.

The splits are exactly the first and third cases. In the first
case take $U=[k+1,2j-2]$. In \eqref{eq:stair-matching},
the chords straddling it are $\{i,i+h+1\}$ with
$h-t\le i\le h$, and $\{k,2h+2\}$. The displayed trajectory
takes their endpoints $i+h+1$ and $2h+2$ inside $U$.
This is the second interval shape, since the raised partner
of $k$ is $2h+2\le 2j-2$ and the other partner $h-t$
is beyond $2j-2$ in the cyclic order starting at $k$.
In the third case take $U=[j,k]$. Of the chords
$\{i,i+h\}$ the straddling ones are those with $i<j$,
whose selected endpoints $i+h$ lie inside. The other straddling
chords are $\{i,i+h+1\}$ with $h-t\le i\le h$, selected at $i$,
and $\{k,2h+2\}$, selected at $k$. This is the first interval
shape because $j\le h-t$ and, read forward from $2h+2$ past the
wrap, $j$ lies on the arc to $h-t$.
The interval test gives a lower nonbasis at both types of
split. Each partial staircase is clean by its boundary additions
and reduced by the same crossing count as in
Theorem~\ref{bp:thm:zgen-staircase}. The lower presentation
therefore measures into the closure of its positive cell,
by \paperone{positive-parametrization} and density of its
positive cube. Its keep minor is identically zero there.
\end{proof}

\begin{corollary}[Staircase cyclic minors]\label{bp:cor:F-staircase}
The factorization \eqref{eq:facet-factors} holds on $G_n^{\rm st}$
along $B_n$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{bp:prop:V-staircase} to
Theorem~\ref{bp:thm:facet-half-under-V}.
\end{proof}

\subsubsection*{The Jacobian divisor}

Let $r_e$ count the sets $\mathcal E_j$ containing $e$ and put
$s_e=n-r_e$. Here $s_e$ is an endpoint count. In the boundary
matrices of Appendix~\ref{sec:app-top}, the same symbol denotes
a function of the edge parameter.

\begin{proposition}[Endpoint coranks]\label{bp:prop:endpoint-corank}
Let $n\ge3$ and suppose \eqref{eq:facet-factors} holds for a dominant $N$-edge build.
At $t_e=0$ and $t_e=\pm1$ the numbers of vanishing cyclic minors
are $r_e$ and $s_e$, respectively. If $e$ is on a cycle, the chart
also has a generic limit at $t_e=\infty$, where $r_e$ minors vanish.
At a chart-valued endpoint with $r$ vanishing minors the
determinant in local source coordinates has order at least
$\max(0,r-1)$. In particular, for an edge on a cycle,
\[
 \deg_{t_e}\det\mathcal B\le 2N-1-r_e .
\]
\end{proposition}
\begin{proof}
At a finite endpoint the generic value of $Q$ is nonzero, as is
seen by setting the other variables to zero. The assertions there
follow from the factors in \eqref{eq:facet-factors}. For an edge
on a cycle $Q$ has degree one in $t_e$, because a cycle gives
a monomial containing it. Ratios of the affine-linear partition
functions extend to the generic point at infinity. With $z=1/t_e$,
$z^2Q^2$ is a unit there. The numerator factors become multiples of
$z$ or $z^2-1$ after multiplication by $z^2$, giving the count.

The endpoint image lies in an intersection of $r$ cyclic
minors, of codimension $r$ by Theorem~\ref{bp:thm:regular-sequence}.
Tangential differentiation has rank at most $N-r$ at the
generic point, by the dimension of the image. Adding the normal
column gives rank at most $N-r+1$. Over the source discrete
valuation ring, a matrix of residue corank $c$ has determinant
divisible by the $c$th power of the uniformizer, by diagonal
reduction. For infinity, $\partial_{t_e}=-z^2\partial_z$ and
$Q^{2N}$ has order $-2N$. Thus the order of $\det\mathcal B$
at infinity is at least $r_e+1-2N$.
\end{proof}

\begin{lemma}[The pendant column]\label{bp:lem:pendant-column}
Under the same hypotheses, a pendant edge at boundary label
$i$ has $r_e=n-1$ and $s_e=1$. Its raw chart Jacobian determinant
is exactly $t_e^{n-2}$ times a nonzero function independent of
$t_e$.
\end{lemma}
\begin{proof}
Removing the pendant and marking its other endpoint for label
$i$ gives a matrix $\widetilde A'$ independent of $t_e$ and
$\widetilde A=L_i(t_e)\widetilde A'L_i(t_e)$, where $L_i(t)$
scales the $i$th position by $t$. The empty-parity factor is
unchanged. Pulling back every column by the inverse congruence
extracts $t_e^{n-1}$ from the determinant. The pendant
derivative in that frame is
$t_e^{-1}(E_i\widetilde A'+\widetilde A'E_i)$,
with $E_i$ the coordinate projector. All other transported
columns are independent of $t_e$. This proves the exact order
$n-2$ at zero and order zero at one, since the Jacobian is
nonzero by dominance. Proposition~\ref{bp:prop:endpoint-corank}
then gives $r_e-1\le n-2$ and $s_e-1\le0$.
Together with $r_e+s_e=n$ these force the stated values.
\end{proof}

\begin{theorem}[Factorization of the Jacobian]\label{bp:thm:jacobian-half}
On a dominant $N$-edge disk build for $n\ge3$ satisfying
\eqref{eq:facet-factors}, all $r_e$ lie in $[1,n-1]$ and
\begin{equation}\label{eq:jacobian-factors}
 \det\mathcal B
   =C_G Q^{(n-1)(n-2)}
    \prod_e t_e^{r_e-1}(1-t_e^2)^{s_e-1}
 \tag{J}
\end{equation}
for a nonzero constant $C_G$. In particular the formula applies
on $B_n$.
\end{theorem}
\begin{proof}
Fix $e$ and work over the field of rational functions in the
other parameters. If $Q$ depends on $t_e$, it has one root
different from $0,1,-1$. Its contribution is at least
$(n-1)(n-2)$ by Proposition~\ref{bp:prop:zorder}. The
$t_e$-column is constant in $t_e$ and the other columns
have degree at most two, so $\deg_{t_e}\det\mathcal B\le2N-2$.

If $r_e=0$, the two finite endpoint bounds at $\pm1$ and the
bound at the root of $Q$ sum to
$2(n-1)+(n-1)(n-2)=2N$, exceeding the degree bound.
If $s_e=0$, the bound at zero together with the root of $Q$
gives degree at least $(n-1)+(n-1)(n-2)=2N+1-n$,
whereas the infinity bound is $2N-1-n$. Both are impossible
since the polynomial is nonzero. Now the orders at $0,1,-1$
and at the root of $Q$ add to at least
\[
 (r_e-1)+2(s_e-1)+(n-1)(n-2)=2N-1-r_e.
\]
This equals the degree upper bound at infinity, so the four
minimum orders exhaust the degree.

If $Q$ is independent of $t_e$, the edge is a bridge, since
membership in a cycle would give an even-subgraph monomial
in $Q$. Lemma~\ref{bp:lem:bridge-pendant} makes it pendant,
and Lemma~\ref{bp:lem:pendant-column} gives exactly the factor
$t_e^{n-2}$ and the stated bound on $r_e$. Dividing by the
displayed factors gives a function independent of each
parameter separately, hence a constant. For $B_n$ dominance
comes from Theorem~\ref{bp:thm:zgen-staircase}, independently
of this factorization.
\end{proof}

\subsubsection*{The scalar}

\begin{proposition}[Conversion of scalar exponents]\label{bp:prop:scalar-cN}
If $c_j=p_j$ for each $j$, then $\sum_jc_j=N$ and
$\sum_er_e=N+nv(G)$. In this case $|C_G|=2^{v(G)}$ is
equivalent to $|C_G|=2^{v(G)-N+\sum_jc_j}$.
\end{proposition}
\begin{proof}
Sum $|\mathcal E_j|=c_j+v(G)$ over $j$, and count the same
incidences by edge. The equality $\sum_jp_j=N$ follows from
\paperone{lem:pair-content}.
\end{proof}

\begin{proposition}[The cyclic constants on $B_n$]\label{bp:prop:cj-staircase}
On the staircase $c_j=p_j$.
\end{proposition}
\begin{proof}
The proof of Proposition~\ref{bp:prop:V-staircase} gives the
split intervals of gaps $[h+1,2h]$ for $h\le j-2$ and
$[h+j,2h]$ for $j\le h\le n-1$. The contribution to $c_j$
is the count of even gaps minus the count of odd ones.
An interval ending at $2h$ contributes one if its length is
odd, and zero if even. Thus
\[
 c_j=\left\lfloor\frac{j-1}{2}\right\rfloor+
     \left\lfloor\frac{n-j+1}{2}\right\rfloor .
\]
Splitting by the parities of $j$ and $j+n$ gives
$(n-[j\ \mathrm{even}]-[j+n\ \mathrm{even}])/2$,
which is $p_j$ by Lemma~\ref{bpx:cut-pair-count}.
\end{proof}

\begin{lemma}[Partition monomials along a build]\label{bp:lem:Z-monomials}
For an even terminal label set $T$, the monomials of $Z_T$
are indexed by subsets $L$ of the boundary-edge moves whose
label pairs have symmetric difference $T$. Such a monomial
takes the variables of $L$ and also that of each spike for which
its label is in the symmetric difference of the earlier selected
pairs. Every monomial is squarefree with coefficient one.
\end{lemma}
\begin{proof}
An edge move adds the term which toggles its two endpoints.
A spike multiplies by its parameter exactly when the parity
at its label is odd at that step. Start from the sole
empty-matching monomial $1$ and apply these rules in order.
Different choices of $L$ produce different subsets of the
boundary-edge variables, hence distinct monomials.
\end{proof}

\begin{proposition}[The scalar from leading exponents]\label{bp:prop:degeneration}
Give the variables positive integer weights $w_e$. Suppose each
$Z_{kl}$ has a unique minimum-weight monomial $t^{m_{kl}}$ and
the exponent matrix $\mathcal L=(m_{kl,e})$ is nonsingular.
Then on a build satisfying \eqref{eq:jacobian-factors},
$\sum_{k<l}m_{kl}=(r_e)_e$ and $C_G=\det\mathcal L$.
\end{proposition}
\begin{proof}
Substitute $t_e=\xi_e z^{w_e}$ with independent $\xi_e$ and
write $\delta_{kl}=\langle w,m_{kl}\rangle$. Since $Q$ starts
with $1$, the leading term of the correlation is
$z^{\delta_{kl}}\xi^{m_{kl}}$. The monomial coefficient is
one by Lemma~\ref{bp:lem:Z-monomials}. Differentiating in
$\xi_e$ pulls out $z^{-w_e}$ to give the derivative in $t_e$.
After factoring the powers by rows and columns, the determinant
has leading term
\[
 z^{\sum_{k<l}\delta_{kl}-\sum_e w_e}
    (\det\mathcal L)\,\xi^{\sum m_{kl}-\boldsymbol1}.
\]
This term is nonzero. The factorization for the raw determinant
from \eqref{eq:jacobian-factors}, divided by $Q^{2N}$, has
leading coefficient $C_G\xi^{r-\boldsymbol1}$. Comparing the
Laurent monomials in independent variables proves both assertions.
\end{proof}

For the staircase denote the edge move at gap $2j$ in block
$j+c$ by $e(j,c)$ and the spike at gap $2p-1$ in block $p+c$
by $s(p,c)$. Here block $h$ is the one with $h$ moves.
Put $\mu_p=\min(p-1,n-p)$; this is the number of spikes at $p$.
The edge $e(j,c)$ exists for $0\le c\le\min(\mu_j,\mu_{j+1})$,
and the spike $s(p,c)$ for $0\le c<\mu_p$, by the range
$h+1\le g\le2h$ in block $h$. Call $c$ the level of the move.
The positions in the full build are
\begin{equation}\label{eq:move-positions}
 \operatorname{pos} e(j,c)=\binom{j+c}{2}+2c+1,\qquad
 \operatorname{pos} s(p,c)=\binom{p+c}{2}+2c+2.
\end{equation}
Thus relative to a spike of level $c$ at $p$, an edge incident
to label $p$ precedes it exactly when its level is at most $c$.
Set $\mathcal P_c=[c+1,n-c]$ and $\mathcal Q_c=[c+2,n-1-c]$, the labels with
$\mu_p\ge c$ and $\mu_p>c$, respectively.

\begin{lemma}[Degree by levels]\label{bp:lem:layered-cost}
For the monomial of a selected edge set $L$, let $L_c$ denote
its edges of level $c$ and $\mathcal T_c$ the symmetric difference of
the label pairs from levels at most $c$. The degree is
\[
 \Theta(L)=\sum_{c\ge0}(|L_c|+|\mathcal T_c\cap \mathcal Q_c|).
\]
\end{lemma}
\begin{proof}
The edges contribute $|L|$. At label $p$ the parity seen
by its spike at level $c$ equals membership in $\mathcal T_c$ because
all incident edges with level at most $c$ precede that spike.
The spikes at that level are exactly indexed by $\mathcal Q_c$.
\end{proof}

\begin{lemma}[Minimum degree]\label{bp:lem:min-degree}
The minimum degree of $Z_{kl}$ for $k<l$ is
$l-k+|\mu_k-\mu_l|$. Every minimum-degree edge set selects
one edge at each label pair $\{j,j+1\}$ for $k\le j<l$
and no other edges.
\end{lemma}
\begin{proof}
The label pairs form a path. To have odd set $\{k,l\}$,
multiplicities modulo two are fixed by the subpath from
$k$ to $l$. This gives the edge lower bound $l-k$, with
equality exactly for the stated edge sets.

For the spike bound, suppose $\mu_k\le\mu_l$ and let $a$
be the last level toggling label $k$. It exists and
$a\le\mu_k$. For $c\ge a$ the set $\mathcal T_c$ contains $k$ and
has even size. If a second member $p$ is no longer available
for any later toggle, it must be $l$, since it persists to the
final parity set. Thus for $a\le c<\mu_l$ there is another
member in $\mathcal Q_c$, because $l$ itself is still in $\mathcal Q_c$. Also
$k\in \mathcal Q_c$ for $a\le c<\mu_k$. At least
$(\mu_l-a)+(\mu_k-a)\ge\mu_l-\mu_k$ spikes are selected.
When $\mu_l<\mu_k$, exchange the roles of $k,l$ in this count.

Both bounds are attained by choosing all subpath edges at
level $c_*=\min(\mu_k,\mu_l)$. This is feasible since the
minimum of $\mu_p$ on $[k,l]$ is at an endpoint. Only $k$
and $l$ have odd parity after level $c_*$, which yields
exactly the required spike count.
\end{proof}

\begin{lemma}[The minimum-weight monomial]\label{bp:lem:leading-monomial}
For $w_e=K+\operatorname{pos}(e)$ with an integer $K>N^2$,
the unique lowest monomial is that of the subpath taken
at the single level $c_*=\min(\mu_k,\mu_l)$. Its edge support
is $e(j,c_*)$ for $k\le j<l$, and its spike support is
$s(p,c)$ for $p=k,l$ and $c_*\le c<\mu_p$.
\end{lemma}
\begin{proof}
The weights first minimize the degree, since every position
sum is between $0$ and $N^2$. By Lemma~\ref{bp:lem:min-degree},
only one edge is chosen at each subpath position. If $\ell_j$
is its level, the degree above $l-k$ is
\[
 (\mu_k-\ell_k)+\sum_{k<p<l}|\ell_p-\ell_{p-1}|+(\mu_l-\ell_{l-1}).
\]
Indeed an interior label contributes at exactly the levels
between its two incident chosen edge levels, including the
smaller and excluding the larger. The endpoint contributions
are the stated tails. If $\mu_k\le\mu_l$, equality in the lower
bound requires $\ell_k=c_*$ and nondecreasing levels through
$\ell_{l-1}=y$. To see this, subtract $\mu_l-\mu_k$ from
the display and bound total variation below by $y-\ell_k$.
Equality requires $\ell_k=\mu_k$ and no downward steps.
If $\mu_l<\mu_k$, the corresponding bound requires a
nonincreasing profile ending at $\ell_{l-1}=c_*$.

For a nonconstant nondecreasing profile, at each level
$c_*\le c<y$ let $p$ be the unique label with
$\ell_{p-1}\le c<\ell_p$. The edges raised past level $c$ are
the suffix $j=p,\ldots,l-1$. Its added position cost is
$\sum_{j=p}^{l-1}(j+c+2)$ by \eqref{eq:move-positions}.
The lost spike at $l$ is replaced by the spike at $p$,
reducing the sum by $\sum_{j=p}^{l-1}(j+c)$. The net cost
is $2(l-p)>0$. In the nonincreasing case the raised edges
form a prefix, and each displaced spike moves from $k$ to
an interior $p>k$. Both edge and spike positions increase.
A nonconstant profile therefore has strictly larger weight.
The constant profile gives the displayed support.
\end{proof}

\begin{proposition}[The leading exponent matrix]\label{bp:prop:leading-matrix}
For these monomials $|\det\mathcal L|=2^{v(G)}$.
\end{proposition}
\begin{proof}
In the free lattice on the moves, replace the spike vectors at
each $p$ by tail sums
$\psi_{p,c}=\sum_{r=c}^{\mu_p-1}\mathbf e_{s(p,r)}$.
This is a unimodular change. The row for $(k,l)$ becomes the
sum of the level-$c_*$ edge vectors of its path and of the
tail sums at its endpoints when present. Thus rows and
columns separate by level.

At level $c$ there are $q=n-1-2c$ edge vectors
$f_1,\ldots,f_q$ and $q-1$ tail vectors $g_1,\ldots,g_{q-1}$
in increasing label order. Since $c_*=\min(k-1,n-l)$,
the rows of level $c$ have one endpoint on the boundary
of $\mathcal P_c$. They are the prefixes $\mathsf P_i=f_1+\cdots+f_i+g_i$
for $1\le i\le q$, and the suffixes
$S_i=f_i+\cdots+f_q+g_{i-1}$ for $2\le i\le q$,
where $g_q=0$. The path across the full block appears just once.
Replace the prefixes and suffixes by successive differences,
retaining $\mathsf P_1,S_q$. This gives the prefix row
$U_i=f_i+g_i-g_{i-1}$ at each $i$, with $g_0=0$, and
the suffix row $V_i=f_i+g_{i-1}-g_i$ for $2\le i\le q$.
Adding $U_i$ to $V_i$ leaves $2f_i$. Expand along those
rows. The remaining rows, on columns $f_1,g_1,\ldots,g_{q-1}$,
have triangular determinant of absolute value one.
The level determinant therefore has absolute value $2^{q-1}$.
The case $q=1$ gives the single edge row. Summing $q-1$
counts the spike columns over all levels, namely $v(G)$.
\end{proof}

\begin{theorem}[Staircase scalar]\label{bp:thm:scalar-constant}
Along $B_n$, $|C_G|=2^{v(G)}=2^{v(G)-N+\sum_jc_j}$.
\end{theorem}
\begin{proof}
Lemma~\ref{bp:lem:leading-monomial} provides a unique leading
monomial in each numerator. Proposition~\ref{bp:prop:leading-matrix}
makes its exponent determinant nonzero with the indicated
absolute value. Apply Proposition~\ref{bp:prop:degeneration}
and use Propositions~\ref{bp:prop:cj-staircase}
and~\ref{bp:prop:scalar-cN}.
\end{proof}

Combining the facet and Jacobian factorizations now gives on
$G_n^{\rm st}$, with the signed skew chart,
\begin{equation}\label{bp:eq:PB}
 \Phi_G^*\!\left(\frac{\dd A}{S_n}\right)=
 \eps_G\,2^{v(G)-N}Q^2
            \bigwedge_e\frac{\dd t_e}{t_e(1-t_e^2)} .
 \tag{PB}
\end{equation}
In the quotient of the factorizations the exponent of $Q$ is
$2-2n+2n=2$. The powers of $t_e$ and $1-t_e^2$ are both $-1$,
and the magnitude of the scalar is $2^{v(G)-N}$.
Each $F_j$ is positive there by \eqref{eq:facet-factors}
and $Q>0$ on the positive cube. The scalar sign for the signed
chart is thus the orientation comparison $\eps_G$.

\subsection{Proof of Theorem~\ref{bp:top-pole-bound}}\label{sec:top-proof}

\begin{proof}[Proof of Theorem~\ref{bp:top-pole-bound}]
The positive branch of the top matching lies in the positive family
by \paperone{reduced-cactus-existence}.
For $n\ge3$ use \eqref{bp:eq:PB} and the disk identity
$\Phi_G^*A_{\rm TP}=\Zi/Q$. The pullback is exactly
$\eps_G W_G$ by Theorem~\ref{bp:cube-trace}, so the equality
holds by dominance.
For the orientation on the positive top cell, the normalized
lift has common projective sign $+1$ on all its minors.
Indeed, on the staircase disk with all parameters tending to
zero the skew matrix tends to zero, and the transversal minors
tend to $1$. On the entire connected positive cube, each such
minor stays nonzero since the top matroid is uniform. Its
sign therefore stays positive. Total positivity gives that
common sign to every minor, and their sum $2^nA_{\rm TP}$
is positive as well. The displayed form has the lexicographic
orientation. The second equality follows from
\paperone{lem:pair-content}.

For the pole calculation, use the hyperbolic summands $X,Y$
with the chart transverse to $Y$. Let $s$ be the Pl\"ucker
section measuring the determinant of projection onto $X$,
equal to one on the normalized lift. Its zero support is
$H_0=\{L:\dim(L\cap Y)\ge2\}$ by the even intersection
parity in this family \paperone{half-spin-parity}.
Choose a two-plane in $L\cap Y$. The incidence is a bundle
over $\Gr(2,Y)$ with fiber a specified half-spin component of
the split quotient by that two-plane. It is irreducible of
dimension $2(n-2)+\binom{n-2}{2}=N-1$. The locus of exact
intersection dimension two contains the plane obtained from
$X$ by exchanging the hyperbolic choice in two positions.
The incidence is generically one-to-one there. Thus $H_0$ is
an irreducible divisor. On a chart obtained by exchanging the
hyperbolic choice in pairs $i,k$, projection onto the original $X$
uses the identity columns except at $i,k$, where it uses the
skew columns. Its determinant $s$ is the corresponding principal
skew $2$ by $2$ determinant up to a unit. Its vanishing is the square of the
entry of that block. Therefore $\Div(s)=2H_0$.

The tangent bundle of the half-spin variety is
$\bigwedge^2\mathcal S^\vee$ for its tautological bundle
$\mathcal S$, since first-order isotropic deformations are
alternating pairings on the plane. Its canonical bundle is
$(\det\mathcal S^\vee)^{-(n-1)}$. The affine volume has
divisor supported on $H_0$, and the line bundle computation
forces $\Div(\dd A)=-2(n-1)H_0$. Indeed $2H_0$ is a Pl\"ucker
hyperplane class and is ample, hence nontorsion.

On the chart the support of $(F_j)$ equals the locus for
the matching coatom $\rho_j$ by \paperone{lem:facet-coatom}.
This coatom is crossing-connected: it resolves two cyclically
adjacent antipodal chords into nested chords, each of which
crosses every one of the $n-2$ untouched chords. The untouched
chords themselves cross each other. Thus there is one branch
in this family by \paperone{component-count}. The complex matching
locus is the union of the labelled closures by
\paperone{lem:matching-support} and \paperone{complex-closure-order},
as in Appendix~\ref{par:nonbasis-zero-set}. Thus its only closure in this
family is the positive branch $E_j$. Its cell meets the chart by
\paperone{reduced-cactus-existence} and \paperone{positive-parametrization},
so the cyclic divisor has support $E_j$ on the chart.

In odd characteristic $(F_j)$
is preserved by the trace splitting, so it is radical
by \paperone{thm:chart-splitting-unconditional} and
\paperone{lem:compatible-splitting}. A repeated factor in
characteristic zero would give a repeated factor over $\Q$,
as reduced varieties over a perfect field are geometrically
reduced. Clearing denominators in that factorization would
preserve a repeated positive-degree factor at almost all
primes. Hence the multiplicity on $E_j$ is one.

To check that the cyclic section does not vanish on $H_0$,
choose distinct pair indices $i,k$ such that $a_{ik}$ does not
occur in $\det A[Z_j,P_j]$. There is such a pair for $n\ge3$,
as $Z_j$ and $P_j$ are disjoint, of the same size, and the
variables of the determinant only join the two sets. By
\paperone{thm:newton-vertex}, the lowest-degree part of $F_j$
is a nonzero multiple of that determinant. It remains nonzero
on $a_{ik}=0$. Exchange the two hyperbolic choices using a
coordinate reflection on one position in each pair. In the
reflected chart, $a_{ik}=0$ is the projection degeneracy as
above, while the cyclic section changes only by a sign under
the reflection. It is therefore nonzero at some point of
$H_0$. The normalized function satisfies
$\Div(F_j)=E_j-2H_0$.

It follows that $\Div(\dd A/S_n)=2H_0-\sum_j E_j$.
The sum $A_{\rm TP}$ is a Pl\"ucker section divided by $s$,
so its order on $H_0$ is at least $-2$ and it is regular on the
chart. It is generically a unit at each $E_j$, since there
the positive cell has a lift with all Pl\"ucker coordinates
nonnegative and some positive. The numerator thus leaves exactly
the indicated simple poles.

At $n=2$ write $x=a_{12}=t$ on the one-edge presentation.
The two minors are $2x$ and $1-x^2$, and $A_{\rm TP}=1+x$.
The form is $\dd x/[x(1-x)]$, with simple poles at the two
positive endpoints on the half-spin line and no other poles.
Its pullback is the cube form, with the positive orientation.
At $n=3$ take the three-legged star with the order $(t_1,t_2,t_3)$
and write $u=t_1t_2$, $v=t_2t_3$, $w=t_1t_3$. Then the signed
upper entries are $(u,-w,v)$. The cyclic minors are
$2(w-uv),2(v-uw),2(u-vw)$, as follows by expanding the three
minors of the paired lift. The sum $A_{\rm TP}=1+u+v+w$.
Since $\dd u\wedge\dd(-w)\wedge\dd v=\dd u\wedge\dd v\wedge\dd w$,
the factor $2^3$ gives the form $\Theta$ of the isolated local
calculation multiplied by $1+u+v+w$. Its pullback is the
positively oriented star form by Lemma~\ref{bp:lem:ydelta-descent}.
\end{proof}

\section{Divisorial residues on the complex closures}\label{sec:divisorial-residues}

This section finds the poles of \(\omega_\tau\) on \(X_\tau\): a simple
pole along each positive coatom branch, with the child form as residue up to the orientation and face signs
(Proposition~\ref{bp:physical-residues}), and regularity along the other
compatible coatom branches (Proposition~\ref{bp:other-coatom-orders}).
Theorem~\ref{bp:canonical-form} combines them.

For each matching $\sigma$, choose a clean reduced cactus by
\paperone{reduced-cactus-existence}. Its positive parameter cube
maps onto $C_\sigma^{>0}$ by \paperone{positive-parametrization}.
The cube is Zariski dense in $(\PP^1)^E$, and measurement
is dominant onto $X_\sigma$ by \paperone{thm:deck-identity}.
It follows that $C_\sigma^{>0}$ is Zariski dense in $X_\sigma$.

For a cover $\rho\lessdot\tau$, the positive closure formula
\paperone{positive-closure} gives $C_\rho^{>0}\subset B_\tau$.
The closed branch $X_\tau$ contains $B_\tau$, so density gives
$X_\rho\subset X_\tau$. The component dimensions in
\paperone{component-count} and the cover drop in
\paperone{matching-order} give codimension one. Since
$O_\rho\subset X_\tau\cap\Pi_\rho^\circ$,
\paperone{complex-closure-order} gives compatibility of its label.
Thus $X_\rho$ is the positive coatom prime, the compatible divisor
over $\rho$ containing the positive cell.
Other compatible label closures over the same matching can
also be divisors of $X_\tau$. Regularity along compatible coatoms
\paperone{lem:branch-r1} makes the local ring of each such divisor at
its generic point a discrete valuation ring.
The following calculations distinguish their orders.

\subsection*{Inertia and the coatom labels}

The inertia group at a divisor consists of the group elements
preserving its generic point and acting trivially on its residue
field. A boundary-free side of a bridge is a component of
$G\setminus e$ on one side of that bridge containing no boundary vertex.

\begin{lemma}[Inertia at a physical endpoint]\label{bp:lem:selector-inertia-compute}
For a clean graph, the inertia of $\{t_e=0\}$ consists of cuts
supported on $\{e\}$ with trivial cycle part. It is nontrivial
precisely when $e$ is a bridge with a boundary-free side.
The inertia of $\{t_e=1\}$ consists of cycles supported on
$\{e\}$ with trivial cut part. It is nontrivial precisely when
$e$ is a loop. A nontrivial inertia group in either case has order two.
\end{lemma}
\begin{proof}
An element acting trivially in the function field of the face
acts identically in each generic coordinate other than $e$,
so both its cut and its cycle are supported on $\{e\}$ by
\paperone{lem:deck-structure}. At zero inversion does not
preserve the face, and at one negation does not preserve it.
A singleton supports an even subgraph exactly for a loop.
A singleton cut $\delta(S)=\{e\}$ with $S$ interior separates
the side $S$ from the rest of that component. Conversely a
boundary-free side of a bridge gives that cut. Cleanness makes
the cut indexing faithful, so in each case there is at most
one nonidentity element.
\end{proof}

\begin{lemma}[Trivial inertia in the reduced case]\label{bp:lem:selector-no-loop-no-bridge}
A clean reduced cactus presentation has neither a loop nor
a bridge with a boundary-free side.
\end{lemma}
\begin{proof}
A loop contributes the same factor $1+t_e$ to every $Z_S$,
which cancels from the ratios. For a bridge with a boundary-free
side, a boundary-parity subgraph cannot include the bridge: its
restriction to that side would have an odd set of size one.
The ratios again have no dependence on $t_e$. Either case reduces
the generic measurement rank below $|E|$, contradicting
\paperone{cor:deck-dim}.
\end{proof}

\begin{lemma}[Crossing blocks of a cactus presentation]\label{bp:lem:crossing-graph-components}
The crossing components of a reduced cactus presentation are
the strand sets through connected edge-containing components in
its individual disks, together with its free strands. The two
medial endpoints at a marked point of a disk belong to the
component of that disk incident to the point, or form its free
strand if it is isolated there.
\end{lemma}
\begin{proof}
The two strands at each medial vertex cross. At consecutive
darts within a disk the strand through their corner passes
through both medial vertices and connects those crossing
pairs. Following darts and graph paths joins the strands
of each connected edge-containing component. Different
components have no common crossing. At a gluing point the
disk sectors are separated by boundary endpoints, so crossing
pairs from different disks remain separate. A marked point
without edges in its disk has a single strand between its
two endpoints and no crossings. These are the corner and
boundary rules of the medial-network convention in
Appendix~\ref{sec:app-deck}.
\end{proof}

\begin{lemma}[Primes over a coatom]\label{bp:lem:coatom-two-primes}
Let the reduced physical face at $(e,a)$ present
$\rho\lessdot\tau$. The crossing component $C$ of the two
smoothed chords either stays connected or splits in two.
All other blocks are unchanged. There is one compatible
coatom prime in the first case and two in the second. In
the split case the other prime is the reflection of $X_\rho$
by a coordinate sign change odd on each of the two new blocks
and even on every other block. The split cases are contraction
of a boundary-to-boundary edge and deletion of a bridge.
\end{lemma}
\begin{proof}
Take the realizing face of a clean reduced cactus presentation
$G$ of $\tau$, as in \paperone{thm:face-coatom}. By
Lemma~\ref{bp:lem:selector-no-loop-no-bridge}, the edge is
a nonloop and, if it is a bridge, each side meets the boundary.
By \paperone{lem:medial-dictionary}, smoothing removes the
crossing-graph edge and reattaches every surviving crossing
to the chord carrying its half-strand. There are no further crossing losses at a reduced
face. Every old chord in $C$ distinct from the smoothed pair
is joined by a surviving chain to at least one of the two
resolved chords, so there are at most two resulting pieces.
The order and parity rule in \paperone{complex-closure-order}
give the respective fiber sizes $1,2$. In the second case
the parity of the two child labels is constrained only by
their sum in $C$. The asserted sign change exchanges the
two compatible choices by \paperone{half-spin-parity} and
preserves the whole parent label by \paperone{block-products}.

By Lemma~\ref{bp:lem:crossing-graph-components}, contraction
splits a component exactly when the edge separates the
disk into two disks at the new gluing point, which occurs
for two boundary endpoints. Each child disk contributes
the affected component incident to that gluing point, or a
free strand. Contracting with an internal endpoint keeps
the component and disk intact. Deletion splits exactly when
the edge is a bridge within its disk. The disk tree
\paperone{lem:cactus-tree} precludes a bypass through another
disk, so this is also a bridge of the whole graph. The affected
strands on its two sides give the two new blocks, including
the free strand at an isolated marked point.
\end{proof}

\subsection*{Reflections induced by source operations}

\begin{lemma}[Signed principal pivot]\label{bp:lem:ppt}
Let $u<v$, $a=a_{uv}\ne0$, and $R=[n]\setminus\{u,v\}$.
Put $s_i=-1$ for $u<i<v$ and $s_i=1$ for other $i\in R$.
The reflection $r_{[2u,2v-1]}$ on the paired chart is
\[
 a'_{uv}=a^{-1},\qquad
 a'_{iu}=-s_i a_{iv}/a,\qquad a'_{iv}=-s_i a_{iu}/a,\qquad
 a'_{ij}=s_is_j\left(a_{ij}-\frac{a_{iu}a_{jv}-a_{iv}a_{ju}}a\right)
\]
for $i,j\in R$ in the appropriate entries. Equivalently,
if $x_T=(-1)^{\sum T+|T|/2}\Pf(A_T)$, then
$a'_{ij}=(-1)^{i+j+1}x_{\{i,j\}\triangle\{u,v\}}/x_{\{u,v\}}$
for $i<j$.
\end{lemma}
\begin{proof}
Write a vector in the paired plane as $(y_j+(yA)_j,y_j-(yA)_j)$
over the labels. After reflection take half-sums $z$ and
half-differences $w$. They are
\[
 (z_j,w_j)=(s_jy_j,s_j(yA)_j)\ (j\in R),\qquad
 (z_u,w_u)=((yA)_u,y_u),\qquad
 (z_v,w_v)=(-(yA)_v,-y_v).
\]
Solve the two pivot equations:
\[
 y_u=-\frac{z_v+\sum_{i\in R}s_iz_i a_{iv}}a,\qquad
 y_v=\frac{\sum_{i\in R}s_iz_i a_{iu}-z_u}a .
\]
Substitution into $w$ gives $w=zA'$ with the displayed entries.
For the correlation formula with $i,j\in R$, moving the pivot
indices of the ordered Pfaffian to the end contributes
$s_is_j$. In the order $(i,j,u,v)$ the Pfaffian is
$a_{ij}a-a_{iu}a_{jv}+a_{iv}a_{ju}$. The ratio of the two
Pfaffian twists is $(-1)^{i+j+1}$, giving the last entry.
If one index is a pivot, toggling leaves one two-point
coefficient and the sign obtained from its order relative to
$u,v$ is the indicated $-s_i$ in the $iu,iv$ entries.
If both indices are pivots the remaining coefficient is $1$,
giving $a^{-1}$.
\end{proof}

\begin{lemma}[Source operations]\label{bp:lem:source-symmetries}
Let $G$ be a clean reduced cactus presentation.
Negating the edges incident to a boundary vertex $b$ acts on
measurement by reflection of both positions of all labels at $b$.
Inverting the variables along a simple path between distinct
boundary vertices acts by the reflection $r_{[2k,2j-1]}$,
where $k,j$ are labels of the two vertices and the interval is
cyclic. Both reflections preserve the parent branch.
\end{lemma}
\begin{proof}
By Lemma~\ref{bp:lem:selector-no-loop-no-bridge}, $G$ has no loops.
For a boundary spin flip, the sign of an edge monomial is
$(-1)^{[b\in\partial F]}$. Hence the skew chart is conjugated
by the label signs on both sides. In the paired lift this is
the claimed diagonal reflection, up to the common row basis
change. It preserves the parent branch because it negates
the two medial endpoints at every disk occurrence of $b$,
and each such pair lies in one block by
Lemma~\ref{bp:lem:crossing-graph-components}.

For a path $P$ with endpoints $b,c$, inversion transforms
$Z_T$ to $(t^P)^{-1}Z_{T\triangle\{b,c\}}$, since symmetric
difference by $P$ changes parity at just those vertices.
After division by the transformed denominator the coefficients
are $x_{T\triangle\{b,c\}}/x_{\{b,c\}}$. The denominator is
generically nonzero since the path gives a monomial in
$Z_{\{b,c\}}$. On a disk use \paperone{eq:deck-pfaffian}
and Lemma~\ref{bp:lem:ppt} to identify the reflected plane.
For the reverse ordering the complementary interval gives
the same action, because negating all the coordinates acts
trivially on the plane. For a cactus, choose the
endpoint labels $k,j$. By \paperone{cactus-contraction-face}, $P$
lifts to a simple path between those copies. The full pinch face
carries the cactus measurement, and inversion on the lifted path
preserves that face and induces inversion on $P$. Restricting the
disk identity to the face gives the cactus identity for these
endpoint labels. Finally the
source path inversion is a rational automorphism of the
parameter space. Measurement has dense image for this clean
reduced presentation: its positive cube maps onto $C_\tau^{>0}$
by \paperone{positive-parametrization}, and that cell is Zariski
dense as shown at the start of this section. The reflected
branch is therefore the parent branch.
\end{proof}

\subsection*{Residues and regularity}

\begin{proposition}[Physical residues]\label{bp:physical-residues}
Let $G$ be a clean reduced cactus presentation of $\tau$. For
a cover $\rho\lessdot\tau$, its reduced realizing face
$F=\{t_e=a\}$, $a\in\{0,1\}$, is the face with child matching $\rho$. Use the inherited
child edge order and let $j$ be the position of $e$ in the
$d$-edge parent order. Pullback to $F$ computes the order at
$X_\rho$ without a degree correction, and $\omega_\tau$
has a simple pole with residue
\begin{equation}\label{eq:physical-sign}
 \ResB_{X_\rho}\omega_\tau
     =(-1)^{d-j+a}\eps_G\eps_{G_{e,a}}\,\omega_\rho .
\end{equation}
\end{proposition}
\begin{proof}
By \paperone{thm:face-coatom} there is precisely one such
face of $G$, and its child is clean and reduced.
The nonloop condition in Lemma~\ref{bp:lem:selector-no-loop-no-bridge}
allows the use of \paperone{lem:medial-dictionary} for its matching. The
specialization of $\Zz$ is the child's empty-parity
polynomial by \paperone{lem:face-identity}, so measurement
is a morphism near the generic point of $F$. Its restriction
to $F$ is the child measurement, dominant onto $X_\rho$
by \paperone{thm:deck-identity} for the child. The domain
of definition of the invariant measurement is group stable.
The morphism on that domain descends to its finite quotient,
and yields a local ring map from $X_\tau$ at $X_\rho$ to
$Q_G$ at the image of $F$. These local rings are discrete
valuation rings by \paperone{lem:branch-r1} and
\paperone{prop:quotient-model}. The map is local and identifies
their fraction fields. They coincide as valuation rings:
an element of the fraction field outside the first ring
has inverse in its maximal ideal and is therefore also
outside the second.

The inertia on $F$ is trivial by the two inertia lemmas.
For the finite Galois quotient, the stabilizer of $F$ has order
$ef$, where $e$ is the ramification index and $f$ the residue
field degree. Indeed the normalization of the quotient discrete
valuation ring is finite and free over that ring, and reduction
modulo its uniformizer has dimension $ef$ for each conjugate
prime. The orbit--stabilizer formula gives the assertion.
With trivial inertia the stabilizer injects into the automorphism
group of the residue field extension, of order at most $f$.
Thus $e=1$ and the uniformizer pulls back to a uniformizer times
a unit. The residue field extension is separable in characteristic zero.
Choose a separating transcendence basis for the residue
field of the divisor and lift it near its generic point.
Its differentials together with the uniformizer differential
give a volume generator on both sides after pullback.
This yields equality of orders for rational top forms.
For a logarithmic term the logarithmic derivative of the
unit is regular, so the residue is exactly the pullback of
the target residue by the child, also with the normal last.

For deletion, $\Zz$ and $\Zi$ restrict to their child
polynomials. For contraction, a selected set of child
edges can be lifted in two ways differing by $e$. Their
two endpoint parities are simultaneously toggled. For $\Zz$
exactly one lift has the required parities whenever the
child even set contributes. For $\Zi$ exactly one lift is
allowed when at least one endpoint is internal. When both
are boundary vertices both lifts are allowed. In the
one-lift contraction $v(G_{e,1})=v(G)-1$, and in the
two-lift contraction it is $v(G)$. Thus the residue $-1/2$
of $\mu(t_e)$ at one gives a factor $-1$ after comparison
to the child's $2^{v(G_{e,1})}$. At zero the residue is
$+1$, with the same count of interior vertices. Moving
the normal differential to the last slot gives
$(-1)^{d-j}$, so
\[
 \ResB_F W_G=(-1)^{d-j+a} W_{G_{e,a}} .
\]
The child form is nonzero and its measurement pullback
is injective. Apply Theorem~\ref{bp:thm:ydelta-chain} to the
two sides and cancel that pullback. This proves the residue
and the simple pole. The signed equality is intrinsic for
the fixed cell orientations, so its sign agrees across
presentations.
\end{proof}

\begin{proposition}[Orders at the other coatom primes]\label{bp:other-coatom-orders}
At every compatible coatom prime of $X_\tau$ other than
the positive prime over its matching, $\omega_\tau$ has order
exactly zero; in particular it is regular at the generic point.
\end{proposition}
\begin{proof}
Use Lemma~\ref{bp:lem:coatom-two-primes}. For contraction of
a boundary-to-boundary edge, flip the spin at one endpoint
$b$. In the disk of $e$ the two medial positions at $b$ lie
on opposite sides of the dart of $e$. Contracting the
edge identifies the endpoints and cuts that disk at the
new gluing point. The two positions at the occurrence of
$b$ therefore belong to different child disks and hence
different new blocks. The other occurrences of $b$ each
contribute two positions within a single unchanged block.
It follows that the reflection is odd on both split
blocks and even elsewhere. The source flip sends the
realizing face $t_e=1$ to $t_e=-1$.

For deletion of a bridge, both sides of its disk component
have marked points. Otherwise a side could meet the
boundary of the whole cactus only through another disk
attached to it, which would itself require a marked point.
This would contradict Lemma~\ref{bp:lem:selector-no-loop-no-bridge}.
Choose one marked point on each side, allowing the free
strand when a side is an isolated marked point. A simple
path between them within the disk passes through $e$.
A marked point can carry several labels and occur on several
disks. Let $o_1$ and $o_2$ be the occurrences of the two chosen
marked points on the disk of $e$, and orient the boundary arc of
this disk from $o_1$ to $o_2$ in the cyclic order of positions.
Let $k$ be the label at $o_1$ whose position $2k$ begins this arc
and $j$ the label at $o_2$ whose position $2j-1$ ends it. When
the two marked points carry one label each, these are their
labels. The reflection of
Lemma~\ref{bp:lem:source-symmetries} negates one medial
position at each of these two marked points, and both
positions of any other occurrence on the intervening disk
arc. Subtrees attached to the disk lie in its boundary
gaps by the disk tree and the noncrossing boundary
identifications. Their endpoint blocks in the interval
are taken whole. Thus the interval changes parity only
on the two blocks of the bridge sides. Inversion along
the path carries $t_e=0$ to $t_e=\infty$.

In each case the reflection carries $X_\rho$ to the
other compatible prime. Pull back by the source symmetry
and apply the order comparison of
Proposition~\ref{bp:physical-residues} to the reflected form.
Since both symmetries are automorphisms, the order at
the other prime equals the order at the resulting
alternate face. We compute the order of $W_G$ there; the
factors $\mu(t_f)$ for $f\ne e$ are units at the generic
point of the face, as is $2^{v(G)}$.

At $t_e=-1$, toggling the edge preserves
evenness at interior vertices, since both endpoints are
boundary vertices. Thus $\Zi=(1+t_e)R$, where $R$ sums
$t^F$ over the admissible sets $F$ not containing $e$.
The factor $1+t_e$ cancels the simple pole of $\mu(t_e)$
at $-1$. When all other edge variables vanish, $R$ and
$\Zz$ both specialize to $1$: the only admissible set
without $e$ is then empty, and $e$ is not a loop by
Lemma~\ref{bp:lem:selector-no-loop-no-bridge}, so it lies
in no even subgraph by itself. Hence neither $R$ nor $\Zz$
vanishes identically on $t_e=-1$, and the order is
exactly zero.

At infinity on a bridge, $\Zz$ is independent of $t_e$,
since a bridge lies in no even subgraph, and it is nonzero
with constant term $1$. The polynomial $\Zi$ is multilinear,
so its degree in $t_e$ is at most one. It is exactly one: a
simple path through $e$ between the two chosen marked points
has both odd-degree vertices on the boundary, so its monomial
occurs in $\Zi$ and contains $t_e$. Thus $\Zi$ has a simple
pole in $1/t_e$ whose leading coefficient is a nonzero
polynomial in the other variables. The differential
$\mu(t_e)=1/t_e\cdot\dd(1/t_e)/(1-t_e^{-2})$ has a simple zero
in $1/t_e$, and the two cancel. The order is again exactly
zero.
\end{proof}

\begin{proposition}[An adjacent chart along the open branch]\label{bp:adjacent-open-stratum}
For a nontop positive branch $X_\tau$, choose a liftable gap
and its adjacent parent $\theta=s_i\tau$. Near every point
of $O_\tau$ there is an étale neighborhood in $X_\theta$
identified with an open in $O_\tau\times\Gm$, taking the
child to $\lambda=1$. The residue of a rational top form
with at most a simple pole along this child and regular
along every other divisor meeting the neighborhood is
regular on $O_\tau$ there.
\end{proposition}
\begin{proof}
The index exists by \paperone{lem:liftable-index}.
By \paperone{positive-closure}, $C_\tau^{>0}\subset B_\theta$.
The complex closed branch $X_\theta$ contains $C_\theta^{>0}$
and hence $B_\theta$. By the density of $C_\tau^{>0}$ in
$X_\tau$ shown at the start of this section, it follows that
$X_\tau\subset X_\theta$. Fix a child point and
use its nonzero pivot $B$ from \paperone{thm:forced-pivot}.
Since $A_*=0$ at the point, $(B+A_*)/(B-A_*)$ is a unit
equal to one there. Adjoin its square root $\lambda$ and
take the point with $\lambda=1$. The cover is étale after
shrinking, since $2\lambda$ is a unit. Work on the entire
reduced étale cover near the chosen point. The open pivot
conditions $B\delta\ne0$ hold at the child point, and $A_*$ is
nonzero on the raised open stratum. The preimage of the raised
open is dense since the étale projection is open.
There the measured plane is in the fixed ambient component
and satisfies $A_*B\delta\ne0$, the open required by
\paperone{thm:root-torsor}. The inverse root matrix strips
it to the lower stratum by \paperone{thm:no-escape}.

The stripped plane satisfies all lower nonbasis equations
on this cover by density. At the chosen point
the stripping matrix is the identity. The child's necklace
minors and its block label remain in the same lower open
branch after shrinking, using the disjoint closed loci
of \paperone{block-products}. Conversely, the forward
matrix maps $O_\tau$ times the root parameter domain $uv\ne0$ into
one raised open branch, since its source is irreducible
and the raised labels are disjoint and open. Its closure
contains the chosen child point at $\lambda=1$. The map on
labels in \paperone{complex-closure-order} gives a unique
compatible parent label for $O_\tau$. Since $X_\theta$ contains
$O_\tau$ by the positive closure argument, this is its label.
The forward morphism therefore maps the product to
$X_\theta$. On the pivot patch the identity
$(B+A_*)/(B-A_*)=\lambda^2$ from \paperone{thm:root-torsor}
holds first on the dense root parameter domain $uv\ne0$ and
then everywhere on the patch, where $B-A_*$ is a unit.
Thus the forward map lifts to the square-root cover with
second coordinate $\lambda$. The matrices are mutual inverses.
The preimage of the raised open is dense in every irreducible component: each component contains a dense open subset disjoint from the others, and the projection of the whole cover is open. The stripping map is defined on the whole shrunken cover. On the reduced cover the inverse identities therefore hold on every component. After restricting the forward map to the inverse image of this neighborhood, its source is a nonempty open subset of the irreducible product. Its image contains the entire neighborhood by the inverse identities, so there is only one component through the chosen point. Restricting to the neighborhoods just
described gives the product chart. There the child is
$\lambda=1$ near the chosen point, and the chart is smooth
since $O_\tau$ is smooth by \paperone{open-strata}.

On a smooth patch a rational top form whose only allowed
pole is simple on $\lambda=1$ can be written as a regular
coefficient times a local volume frame divided by
$\lambda-1$. This follows by testing regularity of the
numerator in codimension one on the normal patch.
Taking the normal-last residue gives a regular form on
the child, which descends by the étale comparison.
\end{proof}

\begin{theorem}[Canonical form on a positive branch]\label{bp:canonical-form}
The descended form $\omega_\tau$ is regular on $O_\tau$,
with simple poles precisely at the positive coatom primes
of $X_\tau$ and with the normal-last residues of
Proposition~\ref{bp:physical-residues}. In positive dimension
it is the unique rational top form with those pole bounds
and residues. In dimension zero it is the orientation scalar.
\end{theorem}
\begin{proof}
For every matching, \paperone{reduced-cactus-existence} supplies
the positive branch and a clean reduced presentation to which the
physical residue calculation applies.
Theorem~\ref{bp:top-pole-bound} establishes the claim for
the top branch except for uniqueness. Proceed downward
in rank. At a point of the open child of an adjacent cover,
there is just one parent coatom prime through the point,
by the matching order and label disjointness
\paperone{complex-closure-order}. By induction the parent's
form has no other poles after shrinking away from its
other coatom primes. Proposition~\ref{bp:adjacent-open-stratum}
then gives a regular residue at the point. By the generic
physical residue identity it is the child form with a
constant sign. Thus the child form is regular on its
whole open branch.

The generic point of any prime divisor outside $O_\tau$
lies in a unique matching stratum by \paperone{lem:matching-support}.
By \paperone{complex-closure-order} this stratum is lower,
and its intersection with $X_\tau$ is the union of the
compatible open branches there. The generic point is outside
$O_\tau$, so the matching is strictly smaller. The dimensions
of the branches are their crossing numbers by \paperone{open-strata}.
The closure of the component containing the generic point has
dimension at least $\xing(\tau)-1$. Since the matching is strictly
smaller, the grading in \paperone{matching-order} forces that dimension
to be exactly $\xing(\tau)-1$ and makes its matching a coatom. Proposition~\ref{bp:physical-residues}
and Proposition~\ref{bp:other-coatom-orders} give its order.
The difference of two candidate forms has zero residues
at their allowed simple poles and is regular in codimension
one. Uniqueness follows from the companion residue
uniqueness \paperone{residue-uniqueness}.
\end{proof}

\section{The embedded and reflected positive pairs}\label{sec:pairs}

We now show that the closure of each positive cell, with the form
\(\omega_\tau\), is a positive geometry in the recursive sense of
\cite{ABL17} (Theorem~\ref{bp:positive-pair}), and carry this structure
to every branch of the matching (Theorem~\ref{bp:transported-pairs}).

\begin{theorem}[Recursive positive geometry axioms]\label{bp:positive-geometry-axioms}
For an irreducible complex projective variety defined over $\R$,
the recursive definition uses a full-dimensional closed semialgebraic
region that is the closure of its smooth oriented interior.
The boundary varieties are the codimension-one components of
the Zariski closure of the real boundary. The region on each is
the closure of the relative interior of its real intersection
with that boundary. At a smooth half-space chart, the induced
orientation places the inward normal last. In dimension zero
the canonical form is the orientation scalar. In higher dimension
the boundary pairs must themselves be positive geometries, and the
canonical form is the unique nonzero rational top form with their
forms as normal-last residues at simple poles and with no other
singularities in codimension one
\cite[\S2.1 and Appendices A.1--A.3, arXiv:1703.04541v2]{ABL17}.
\end{theorem}

\begin{theorem}[Euclidean interior and boundary]\label{bp:real-boundary}
The closed region $B_\tau\subset X_\tau(\R)$ is semialgebraic
of dimension $d=\xing(\tau)$. Its interior relative to $X_\tau(\R)$
is $C_\tau^{>0}$ and its relative boundary is
\[
 \partial B_\tau=\bigcup_{\rho\lessdot\tau} B_\rho .
\]
The boundary varieties in the recursive definition are exactly
the $X_\rho$ for these covers, and their regions are $B_\rho$.
\end{theorem}
\begin{proof}
For every matching $\sigma$, the Zariski-dense real set
$C_\sigma^{>0}\subset X_\sigma$ from
Section~\ref{sec:divisorial-residues} is fixed by conjugation.
The homogeneous ideal of $X_\sigma$ is its vanishing ideal
and is stable under conjugation. The real and imaginary parts
of each of its polynomials belong to the ideal, so the ideal is
generated over $\C$ by polynomials over $\R$. Thus every
$X_\sigma$ is defined over $\R$.

The positive closure formula \paperone{positive-closure} writes
$B_\tau$ as a finite union of cells, each semialgebraic by its
Pl\"ucker zero and sign conditions. At a positive point of the top stratum of this closure the necklace
minors are nonzero. On $\Pi_\tau$ a nonzero necklace minor means the
corresponding cyclically first basis is realized, by the cyclic
Schubert description
\cite[Lemma~5.3 and Theorem~5.10, arXiv:1111.3660v1]{KLS}.
Requiring this at every cyclic start gives $\Pi_\tau^\circ$.
The intersection with $X_\tau$ is $O_\tau$ by
\paperone{complex-closure-order} and the closed block labels in
\paperone{block-products}. In that neighborhood the
nonbasis equations hold, and positivity of every basis
Pl\"ucker coordinate relative to one positive trivialization
is open. Thus $C_\tau^{>0}$ is open in $X_\tau(\R)$ and is smooth
by \paperone{open-strata}. Choose a clean reduced presentation
with $d$ crossings by \paperone{reduced-cactus-existence}. Its
positive parameter cube gives a $d$-dimensional cell by
\paperone{positive-parametrization}.
The real points of the
complex $d$-fold have dimension at most $d$, so the region is
full-dimensional. When $d=0$ the branch is an oriented point,
with empty boundary.

Suppose $d>0$ and fix a coatom $\rho$. The inclusion of $X_\rho$
as a divisor of $X_\tau$ was established in
Section~\ref{sec:divisorial-residues}. Localize the ambient
half-spin variety at the generic point $\xi$ of $X_\rho$.
The point $\xi$ lies in the paired chart: the nonempty
cell $C_\rho^{>0}$ is in it by the correlation measurement in
\paperone{positive-parametrization}, applied using
\paperone{reduced-cactus-existence}. The literal nonbasis ideal
of $\rho$ on this chart is radical over $\Q$ by the contraction
clause of \paperone{integral-branch-ideals}, hence radical over
$\C$ since $\Q$ is perfect. Its zero set is the union of the
complex labelled closures by \paperone{lem:matching-support}
and \paperone{complex-closure-order}, as in
Appendix~\ref{par:nonbasis-zero-set}. The other labels are disjoint by
\paperone{block-products}, so the ideal localized at $\xi$ is the
ideal of $X_\rho$ there.
Its images in $\mathcal O_{X_\tau,\xi}$ generate the
maximal ideal. This ring is a discrete valuation ring by
\paperone{lem:branch-r1}. Choose a Pl\"ucker coordinate
$L$ nonzero on $C_\rho^{>0}$ as local denominator. Since
the maximal ideal is generated by the nonbasis ratios,
at least one ratio $q=\Delta_I/L$ has order one.

On a dense open of $X_\rho$ the parent and child are
smooth, $L$ is nonzero, and $q$ defines the child with
nonzero normal differential, by its order one at the
generic point. The complement of this open has complex
dimension less than $d-1$ and therefore real dimension
less than $d-1$. Its intersection with the smooth
real $(d-1)$-dimensional cell has empty interior, so
the open is Euclidean dense there. At any such positive
point $q$ takes both signs arbitrarily near the point in
$X_\tau(\R)$. On $B_\tau$ near this point the ratios with
denominator $L$ are nonnegative, since $L$ is nonzero
and serves to fix the common projective sign. The coatom
points in this open therefore lie in the relative
boundary. Closedness of that boundary gives all of
$B_\rho$. Every lower cell lies in one of these
coatom closures by the grading in \paperone{matching-order}
and \paperone{positive-closure}. Since $C_\tau^{>0}$ is
open, this gives the exact boundary and interior.

The positive coatom cell is Zariski dense in $X_\rho$ by
Section~\ref{sec:divisorial-residues}.
The different coatoms thus give the distinct irreducible
components of the algebraic boundary. The intersection
$X_\rho(\R)\cap B_\tau$ is exactly $B_\rho$: containment
of the lower region is the closure relation, and a
nonnegative point of the intersection has matching at
most $\rho$ by \paperone{complex-closure-order}, so lies
in that region. Apply the interior statement with
$\rho$ in place of $\tau$ to get the closure of the
relative interior required by the definition.
\end{proof}

A positive geometry is normal when its complex variety is normal.

\begin{theorem}[The embedded pair]\label{bp:positive-pair}
With the chosen orientation of $C_\tau^{>0}$, the pair
$(X_\tau,B_\tau)$ is a normal positive geometry with canonical
form $\omega_\tau$. The child boundary orientations are those
of the residue comparisons in Proposition~\ref{bp:physical-residues}.
\end{theorem}
\begin{proof}
First identify the orientation along a coatom.
Use the reduced realizing face of
Proposition~\ref{bp:physical-residues} with the inherited
child edge order. At general positive points of that face
the tangential differential of the child measurement has
full rank by \paperone{cor:deck-dim} and the Zariski density
of the positive real face. The defining ratio $q$ of
Theorem~\ref{bp:real-boundary} pulls back with order
one on this face by the valuation comparison in
Proposition~\ref{bp:physical-residues}. Consequently its
normal derivative is nonzero on a dense open of the
positive face. Restrict also to smooth points of
both varieties. At such points the full real
differential is invertible, and the real inverse
function theorem gives a local half-space chart.
The inside side maps into the positive cell. The
other side takes $q<0$, since the derivative is
nonzero and the inside side has $q>0$ locally.

On this chart the inward normal coordinate is $t_e$
at zero and $1-t_e$ at one. Moving its differential
to the end gives $(-1)^{d-j}$, and the inward
direction adds $(-1)^a$. With the parent and child
comparison signs this gives precisely the coefficient in
\eqref{eq:physical-sign}. On the dense open of the coatom
with these half-space charts, this sign is the ratio of
the global rational residue to the fixed child form,
computed algebraically in Proposition~\ref{bp:physical-residues}.
It therefore prescribes one orientation on the
entire child cell, which is connected by \paperone{reduced-cactus-existence}.
In dimension one the same
calculation gives its oriented endpoint scalar.
It agrees with the inward-normal-last convention in
Theorem~\ref{bp:positive-geometry-axioms}.

The real boundary and its recursive regions are
those of Theorem~\ref{bp:real-boundary}. Inducting
on dimension starts with the oriented point and
supplies the required boundary geometries. The
canonical form exists with the indicated residues
by Theorem~\ref{bp:canonical-form}, and uniqueness
holds there. Regularity at the other compatible
coatom primes, from Proposition~\ref{bp:other-coatom-orders},
is essential to the recursion: those primes are outside
the algebraic boundary and a pole there would violate
the axiom. Normality is \paperone{normal-branches}.
\end{proof}

A coordinate reflection sending $X_\tau$ to a specified branch
is called a transporter to that branch.

\begin{theorem}[Reflected pairs]\label{bp:transported-pairs}
Let $X_{\tau,\boldsymbol\delta}$ be any compatible branch in
either ambient family, and choose a coordinate sign reflection
$r_J$ sending $X_\tau$ to it. Such a choice exists, with $|J|$
even in the positive family's component and odd in the other
one. Then the pair
\[
 \bigl(X_{\tau,\boldsymbol\delta},r_J(B_\tau)\bigr)
\]
with the transported orientation is a normal positive geometry.
Its boundary regions are $r_J(B_\rho)$ on $r_J(X_\rho)$,
for $\rho\lessdot\tau$. Its form is $(r_J^{-1})^*\omega_\tau$,
with pullback $\eps_G W_G$ on $r_J\circ\Phi_G$.
\end{theorem}
\begin{proof}
By \paperone{reduced-cactus-existence}, $X_\tau$ lies in the
positive family.
Select one endpoint in each block whose label is to change.
The reflection on that block exchanges its two components
by \paperone{half-spin-parity}. By the block-parity sum in
\paperone{block-products}, the determinant of the full reflection
is determined by the total spin change. This gives a transporter.
For every transporter, its determinant $(-1)^{|J|}$ preserves
or exchanges the ambient component according to
\paperone{half-spin-parity}, so $|J|$ is even within the same ambient
component and odd between the two components.
For any chosen transporter, the real projective linear
isomorphism preserves closedness, semialgebraicity,
relative interiors, dimensions, and boundaries. The half-space
orientation charts are carried to the corresponding
charts and the normal direction remains inward.

At each prime the isomorphism transports a local defining
equation to one at the image prime. Hence the simple poles
of Theorem~\ref{bp:canonical-form} are exactly the transported
positive coatom divisors, and the normal-last
residue of the transported form is the transported child
form with exactly the induced sign. The same isomorphism
preserves normality, and pulling back a candidate form
gives uniqueness from the original pair. Composition of
measurement with $r_J$ gives
$(r_J\circ\Phi_G)^*(r_J^{-1})^*\omega_\tau=\Phi_G^*\omega_\tau
=\eps_G W_G$ by Theorem~\ref{bp:thm:ydelta-chain}.
\end{proof}

For example, at $n=2$ negating the two positions of
the first paired label takes the skew coordinate $x$ to
$-x$. The same ambient branch then contains two different
transported intervals, depending on the choice of reflection.

The same transport applies to an isomorphism that is not a coordinate
reflection. El Maazouz and Mandelshtam identify the positive
orthogonal Grassmannians in odd and even ambient dimension through
a linear isomorphism \cite[Lemma~4.1, Theorem~4.5 and (18),
arXiv:2412.14091v2]{EMM24}. For \(k\ge1\) give \(\C^{2k+1}\) the form
\(\operatorname{diag}(1,-1,\ldots,-1,1)\), the restriction of \(\eta\)
on \(\C^{2k+2}\) to the hyperplane \(H=\{x_{2k+2}=0\}\). Write
\(\OG(k,2k+1)\) for its variety of isotropic \(k\)-planes and
\(\OG_{\ge0}(k,2k+1)\) for the locus admitting simultaneously
nonnegative real Pl\"ucker coordinates.

\begin{corollary}[Odd ambient dimension]\label{bp:odd-ambient}
Let \(k\ge1\), let \(n=k+1\), and let \(\tau\) be the top matching of
\([2n]\), so that \(B_\tau=\OG_{\ge0}(n,2n)\). The map
\(\psi(L)=L\cap H\), given on Pl\"ucker coordinates by
\(p_I=\Delta_{I\cup\{2n\}}\) for \(k\)-subsets \(I\subseteq[2n-1]\), is an
isomorphism from \(X_\tau\) onto \(\OG(k,2k+1)\), defined over \(\Q\),
with \(\psi(B_\tau)=\OG_{\ge0}(k,2k+1)\). With the transported
orientation, \((\OG(k,2k+1),\OG_{\ge0}(k,2k+1))\) is a normal positive
geometry with canonical form \((\psi^{-1})^*\omega_\tau\). Its boundary
regions are \(\psi(B_\rho)\) on \(\psi(X_\rho)\), for \(\rho\lessdot\tau\).
\end{corollary}
\begin{proof}
The hyperplane \(H\) is the \(\eta\)-orthogonal complement of the
anisotropic vector \(e_{2n}\), so the form on \(H\) is nondegenerate
and its isotropic subspaces have dimension at most \(k\). Hence no
\(L\in\OG(n,2n)\) lies in \(H\), and \(L\cap H\) is an isotropic
\(k\)-plane. Choose a basis of \(L\) whose first \(k\) vectors lie in
\(H\) and whose last vector has last coordinate one. Expanding the
minor on the columns \(I\cup\{2n\}\) along the last column shows that
\(\Delta_{I\cup\{2n\}}(L)\) is the Pl\"ucker coordinate \(p_I\) of
\(L\cap H\). So \(\psi\) is the restriction of a linear projection with
rational coefficients, and it is defined on all of \(X_\tau\).

For the inverse, the orthogonal complement of \(L\) has the Pl\"ucker
coordinates \(\Delta_{[2n]\setminus J}(L)\) up to a common sign
\cite[Lemma~4.1, arXiv:2412.14091v2]{EMM24}, and equals \(L\). So
\(\Delta_{[2n]\setminus J}=\lambda\Delta_J\) for all \(J\), where
\(\lambda=\pm1\) is constant on each half-spin component, since the
loci \(\lambda=1\) and \(\lambda=-1\) are closed and disjoint. At the
row span of the matrix with columns \((e_1,e_1,\ldots,e_n,e_n)\), the
nonzero minors are those choosing one column from each pair, and the
complement of such a choice is again one, so \(\lambda=1\) on the
positive family, which is \(X_\tau\). Every Pl\"ucker coordinate of
\(L\in X_\tau\) is therefore a coordinate of \(\psi(L)\):
\(\Delta_J=p_{J\setminus\{2n\}}\) when \(2n\in J\), and
\(\Delta_J=p_{([2n]\setminus J)\setminus\{2n\}}\) otherwise. Conversely,
an isotropic \(k\)-plane \(W\subset H\) has orthogonal complement in
\(\C^{2n}\) of dimension \(k+2\), the quotient by \(W\) is a
nondegenerate plane with exactly two isotropic lines, and so \(W\)
lies in exactly two isotropic \(n\)-planes. They meet in the
codimension-one subspace \(W\), so they lie in different half-spin
components \paperone{half-spin-parity}, and \(W=\psi(L)\) for exactly
one \(L\in X_\tau\). The linear map \(p\mapsto\Delta\) given by the two
formulas has integer coefficients and does not vanish on
\(\OG(k,2k+1)\), so it is a morphism inverse to \(\psi\), and \(\psi\)
is an isomorphism defined over \(\Q\).

The same two formulas show that the Pl\"ucker coordinates of \(L\) and
of \(\psi(L)\) take the same set of values, so one family is real and
simultaneously nonnegative exactly when the other is. As
\(\OG_{\ge0}(n,2n)=B_\tau\subseteq X_\tau\), this gives
\(\psi(B_\tau)=\OG_{\ge0}(k,2k+1)\). The proof of
Theorem~\ref{bp:transported-pairs} uses only that the transporter is
an isomorphism of varieties defined over \(\R\), with an inverse of
the same kind. It applies to \(\psi\), and to its restriction to each
\(X_\rho\), and transports Theorem~\ref{bp:positive-pair} for \(\tau\).
\end{proof}

For \(k=1\), the paired chart point with coordinate \(t\) of
Section~\ref{sec:intro-examples} has lift with rows \((1,1,t,-t)\) and
\((-t,t,1,1)\), and \(\psi\) sends it to \((1-t^2:1+t^2:2t)\) on the
conic \(x_1^2-x_2^2+x_3^2=0\). So \(\OG_{\ge0}(1,3)\) is the arc
\(0\le t\le1\), with \(t=x_3/(x_1+x_2)\), and its canonical form is
\(\dd t/[t(1-t)]\).

\section{An explicit logarithmic deck model}\label{sec:deck-model}

This section builds a smooth projective model with simple normal
crossings of the quotient of \((\PP^1)^E\) by the cut--cycle group, on
which the descended trace has explicit orders and residues
(Theorem~\ref{bp:deck-snc-model}). For a clean reduced presentation of
\(\tau\) the quotient is birational to \(X_\tau\)
\paperone{prop:quotient-model}.

Let $G$ be a clean cactus presentation with edge set $E$. Let
$P=(\PP^1)^E$ and let $D_P$ be the reduced union of its coordinate
divisors with endpoints $0,\infty,\pm1,\pm\sqrt{-1}$.
The actions $t_e\mapsto\pm t_e^{\pm1}$ permute the six endpoints,
so $T=P\setminus D_P$ is stable. Write $Q_G=P/\Gamma_G$
and $U=T/\Gamma_G$.
The physical endpoints are $t_e=0,1$, and a ray is physical
when its smallest original carrier has a representative using
only those endpoints. By the descended graph trace
$\overline W_G$ mean the rational form on $Q_G$ with pullback
$W_G$ of Theorem~\ref{bp:cube-trace}.

\begin{proposition}[The smooth quotient open]\label{bp:prop:deck-smooth}
The map $T\to U$ is finite étale, $U$ is smooth, and
$H^*(U,\Q)$ is mixed Tate.
\end{proposition}
\begin{proof}
In one coordinate the nonidentity maps $t\mapsto-t$,
$t\mapsto t^{-1}$ and $t\mapsto-t^{-1}$ fix respectively
$0,\infty$, the two signs of $1$, and the two signs of
$\sqrt{-1}$. None has a fixed point in a free coordinate
of $T$. The action from \paperone{lem:deck-structure}
is faithful, so it is free there. The finite quotient of
\paperone{prop:quotient-model} is thus étale over $U$ and
$U$ is smooth. A punctured projective line has $H^0$ of
type $(0,0)$ and $H^1$ of type $(1,1)$ by the localization
sequence. K\"unneth gives a pure Tate structure of type $(k,k)$
in degree $k$ of $T$. Pullback and the finite étale trace
identify $H^*(U,\Q)$ with its invariant substructure.
\end{proof}

\begin{theorem}[Toroidal modifications]\label{bp:toroidal-subdivision}
Work over an algebraically closed field. For a toroidal
embedding without self-intersection, strata
give a cone complex with its integral lattices. Subdivisions
give proper toroidal modifications, with unchanged open part.
An integral support function convex on each original cone
and linear exactly on the subdivision cones gives a
projective modification. Convexity is meant in the usual
sense, as for a maximum of linear forms; the cited book uses
the opposite sign, and its convex functions are the
negatives of these. Regular cones give smooth charts
with simple normal-crossings boundary
\cite[\S1.5, especially Definitions 1.5.1(2) and 1.5.2 and the remarks after Definition 1.5.4, arXiv:math/9904135v4]{AKMW}
\cite[Chapter II, \S1, Definitions 1, 3, 5 and 6 and pp.~57 and 71; \S2, Theorems $4^*$, $6^*$--$10^*$ and p.~89; \S3, pp.~107--108; 1973 edition]{KKMSD}.
\end{theorem}

\begin{theorem}[Canonical map for genus-zero pairs]\label{bp:relative-canonical-map}
For a compact pair of complex dimension $d$ with smooth open
complement and genus zero, its canonical map takes a class in
$H_d$ of the pair to a logarithmic top form on the open.
It is compatible with modifications, enlarging the boundary
and pushforward of compact pairs; over a finite cover the
form pushforward is the trace. The product of relative
classes of dimensions $a,b$ gives $(-1)^{ab}$ times their
canonical forms wedged in that order. Let $(X,Y)$ be such a pair with
$Y$ of codimension one and irreducible components $Y_1,\ldots,Y_m$, put
$Z_i=Y_i\cap\bigcup_{l\ne i}Y_l$ and $Z=\bigcup_iZ_i$, and assume
that $X\setminus Z$ and every $Y_i\setminus Z_i$ are smooth. If
every $(Y_l,Z_l)$ has genus zero, the normal-last residue along $Y_i$ is
the form of the partial boundary class in $H_{d-1}(Y_i,Z_i)$.
The form of an oriented path from $a$ to $b$ on the projective line is
$\dd\log((t-b)/(t-a))$. The genus and canonical map here use
\cite[Definitions 2.1, 2.4 and 2.6, \S\S2.3.1--2.3.4, Proposition 2.12,
Propositions 2.14--2.15 and \S5.2, arXiv:2501.03202v2]{BD25}.
\end{theorem}

\begin{theorem}[A projective logarithmic model]\label{bp:deck-snc-model}
There is a projective modification $Y\to Q_G$ over $\R$ that
is the identity on $U$, with $Y$ smooth and $Y\setminus U$ a
geometric simple normal-crossings divisor. Its geometric
boundary components and strata are indexed by the rays and
cones of the lattice subdivision described below. A ray
divisor meets the real closure of the positive cube exactly
when its original carrier has a representative supported at
physical endpoints. The trace form descends, with orders given
by \eqref{eq:ray-order} and normalized residues on rays and
ordered flags given by \eqref{eq:deck-flag-residue}.
The pair $(Y,Y\setminus U)$ has genus zero, and the canonical
form of the relative class of the oriented cube is
$(-1)^{d(d+1)/2}$ times the descended graph trace, for $d=|E|$.
\end{theorem}
\begin{proof}
\emph{Endpoint strata.}
A stratum of $(P,D_P)$ has an endpoint assignment
$(I,a)$ for $I\subseteq E$ and all other coordinates in
the punctured line. The quotient strata are the orbits
of these assignments. At a geometric point of such a
stratum, its stabilizer is
\[
 H_{I,a}=\{\gamma:\gamma_e(a_e)=a_e\text{ for }e\in I,\ 
              \gamma_f=1\text{ for }f\notin I\}.
\]
This follows from the list of fixed points in
Proposition~\ref{bp:prop:deck-smooth}. In an endpoint coordinate
choose $z_e$ taking that endpoint to zero and the other
fixed point of its nonidentity involution to infinity
when there is an involution. The involution is then
$z_e\mapsto-z_e$. The normal monomials invariant under
$H_{I,a}$ have exponents in
\[
 M_{I,a}
  =\{\alpha\in\Z^I:\langle\alpha,\chi(h)\rangle=0\bmod2
                   \text{ for all }h\in H_{I,a}\},
\]
where $\chi(h)$ records its signs by entries in $\{0,1\}$.
Dually the cone and its lattice are
\begin{equation}\label{eq:endpoint-lattice}
 \sigma_{I,a}=\R_{\ge0}^I,\qquad
 N_{I,a}=\Z^I+\sum_{h\in H_{I,a}}\Z\,\chi(h)/2 .
\end{equation}
The dual of the displayed sum of lattices is exactly the
parity character lattice, proving the formula.

The quotient by the point stabilizer gives an étale chart
on the full quotient near the point. To see this, take
a product neighborhood of the lift in these normal coordinates
and the free tangential ones. Its stabilizer acts trivially
on the latter. The completed local ring of the full quotient
is obtained by taking invariants of the product of completed
local rings over the orbit. This equals the invariant ring
of the completion at the chosen lift under its stabilizer.
The map from the local stabilizer quotient induces this
isomorphism, and is étale there. Its pair is the toric
pair with invariant monomials in
$M_{I,a}\cap\Z_{\ge0}^I$, times the smooth tangential part.

If $J\subseteq I$, forgetting the other endpoints gives
the face with lattice
$N_{J,a|_J}=N_{I,a}\cap\R^J$. Modulo $\Z^I$, an element on
that face is represented by a sign vector zero on $I\setminus J$.
Indeed the sign vectors form a subgroup, so a sum of half
sign vectors has again such a representative. Exactly these
stabilizer elements survive when the forgotten coordinates
become free. A geometric boundary component of $Q_G$
comes from one coordinate and one orbit of its endpoints.
The union of the corresponding coordinate divisors upstairs
is closed, stable under $\Gamma_G$, and disjoint, since they
belong to the same coordinate. On an invariant affine open
with ring $A$, write $J$ for the ideal of this union. Averaging
over $\Gamma_G$ makes restriction onto $(A/J)^{\Gamma_G}$
surjective with kernel $J\cap A^{\Gamma_G}$. This identifies
the reduced image with the quotient of the disjoint union.
The group is transitive on its copies, so restriction to one
copy identifies this quotient with the quotient of that
copy by its setwise stabilizer. The coordinate divisor is
normal, and its finite-group invariant rings are integrally
closed: an invariant fraction integral over the invariant
ring is integral over the original normal ring and lies
in it, hence in its invariant subring. Therefore the
geometric boundary component is normal.
The quotient acts coordinatewise and no cone identifies
two of its directions. The charts and face lattices therefore
give the cone complex of a toroidal embedding without
self-intersection.

\emph{Regular subdivision.}
In a simplicial cone let the multiplicity be the lattice
index of its primitive rays in the saturated lattice of
its span. If a cone of maximum multiplicity is singular,
choose an inclusion-minimal singular face $F$ of such a cone.
The half-open parallelepiped of the primitive generators
$u_i$ of $F$ contains a nonzero lattice point. All its
coefficients are strictly between zero and one: a zero
coefficient would give a nonzero point of the parallelepiped
of a regular proper face. Let $v=\sum_{i\in F}b_i u_i$ be
the primitive vector on its ray. These coefficients still
lie in $(0,1)$.

Star-subdivide at $v$ in every cone containing $F$. In an
affected cone each new cone of the same dimension replaces
one generator $u_i$ for $i\in F$ by $v$, so its multiplicity
is $b_i$ times the old one by the determinant formula.
This strictly decreases the multiplicities of the replaced
maximal cones. The largest multiplicity, followed by the
number of maximal cones having it, decreases
lexicographically. Since a face of a regular cone is
regular, iterating ends with all cones regular. For
coherence, give $v$ height $-1$ and the old rays height
zero. In a cone containing $F$ the function is
$-\min_{i\in F}(x_i/b_i)$ in primitive-ray coordinates.
It is convex there with exactly the new cones as linearity
domains. On faces not containing $F$ it is zero. The
functions agree across the face maps and can be made
integral by clearing denominators. After each step the
subdivided toric charts have the new cones and the same
face identifications along the subdivided faces. In each
original chart the subdivision embeds as a fan in that
cone, so no two distinct faces of a new cone are identified.
The ray divisors are locally the normal toric divisors
with those ray labels. Thus each intermediate embedding
is toroidal without self-intersection. Theorem~\ref{bp:toroidal-subdivision}
applies at every step to give a projective morphism, and
their finite composition is projective.
In a toric chart the normalized blowup is that of the
monomial ideal whose generators have exponents given by
integral multiples of the linear forms $x_i/b_i$ with
the same common multiplier. Its minimum monomial order
is the negative of the scaled height. On a face omitting
one of the selected rays the ideal becomes the unit ideal.
On faces containing $F$ those exponents restrict to the
same forms, so the toroidal ideal is determined by the
height across charts.

The rule can be run equivariantly under conjugation. An
original cone fixed by conjugation has its coordinate
directions fixed and its lattice action trivial, also
on all subcones. Otherwise the original carriers of a
center and its conjugate have identical supports but
distinct endpoint assignments up to the group action.
No original cone contains both carriers as faces, since
a face of given support in an original cone is unique.
In that case perform the two conjugate stars together
with the sum of their height functions. The same
multiplicity argument applies. The coherent toroidal
modifications are normalized blowups of the toroidal
ideals specified by the heights. Conjugation-invariant
heights prescribe invariant ideals, so these
modifications descend to $\R$. The resulting model is
smooth with a geometric simple normal-crossings boundary.
The old rays give strict transforms of endpoint divisors.
The new rays give exceptional prime divisors. Cones
describe the incidences, with lattice primitive vectors
giving their divisorial valuations.

\emph{Real incidence.}
The quotient is injective on $(0,1)^E$ since every
nonidentity operation in a coordinate carries that
interval outside itself. Let $K$ be the closure in
$Y(\R)$ of its image. A ray has a smallest original
carrier $(I,a)$, with strictly positive entries on
its support $I$. Its divisor maps into the closure
of the corresponding endpoint stratum. If it meets
$K$, its image in $Q_G$ also comes from the closed
cube by compactness. Lifting to the product, two
lifts of that image belong to one group orbit.
Thus the carrier's endpoint assignment has a
representative with $a_e\in\{0,1\}$ throughout $I$.

Conversely choose such a representative and fix all
other coordinates strictly between zero and one.
At the physical endpoints take real inward-pointing
normal coordinates with positive sign inside the cube.
At a stabilized endpoint these can be $t_e$ at zero
and $(1-t_e)/(1+t_e)$ at one. Use a positive monomial
arc in the coordinates $z_e$, with exponent vector
an integral positive multiple of the given ray vector.
Every character has the prescribed valuation and a
nonzero leading coefficient. In the subdivided toric
chart this arc meets the open orbit of the ray divisor:
the valuation vector lies in the ray's relative interior,
and the zero-valuation characters have nonzero limits.
The arc and its limit give a point of $K$ on that divisor.

\emph{Order and residue.}
The trace $W_G$ of Theorem~\ref{bp:cube-trace} is
logarithmic on $(P,D_P)$. It is invariant, with rational
 descent $\overline W_G$ by the invariant field of
\paperone{prop:quotient-model}. Its denominators give
at most simple poles at $0,\pm1$. At infinity $\mu$
has order one and the product $\Zz\Zi$ has degree at
most two in that variable, giving at most a simple
pole. At $\pm\sqrt{-1}$ the form is regular.
Write the trace in the endpoint chart as a coefficient
times an ordered normal log frame $\bigwedge_{e\in I}\dd z_e/z_e$
and a tangential volume frame. Both frames are fixed
by the point stabilizer, so the regular coefficient is invariant.
A basis of the invariant character lattice has a log
frame whose pullback differs from the chosen normal
frame by a nonzero constant determinant. Express the
descended coefficient $f$ in this invariant frame and write
$f=\sum_\alpha f_\alpha(u)z^\alpha$ with
$\alpha\in M_{I,a}\cap\Z_{\ge0}^I$; $u$ denotes tangential
coordinates. At the ray $v$ with this original carrier,
\begin{equation}\label{eq:ray-order}
 \operatorname{ord}_{D_v}(\overline W_G)
   =\min_{\alpha:f_\alpha\ne0}\langle\alpha,v\rangle-1 .
\end{equation}
In fact the order of an invariant monomial is its pairing
with the primitive vector $v$, and the log frame has
order $-1$. Distinct monomials of equal $v$-weight restrict
after division by a common coordinate power to distinct
characters of the torus of the ray orbit. They are linearly
independent over the tangential function field. There is
no cancellation of the minimum. All normal weights for
this carrier are strictly positive, so only finitely many
terms have any one weight. The pole case is minimum
weight zero. Write $r=|I|$ and let $\beta_1,\ldots,\beta_r$ be the ordered
invariant character basis used for $f$. In a regular cone,
complete its ordered primitive ray vectors $v_1,\ldots,v_k$ to
a basis $v_1,\ldots,v_r$ of $N_{I,a}$. Its dual basis
$m_1,\ldots,m_r$ gives $x_j=z^{m_j}$, with $x_1,\ldots,x_k$
defining the ray divisors and the remaining $x_j$ units. In these
coordinates the original invariant frame transforms by the signed
factor
\[
 c=\det(\langle\beta_i,v_j\rangle)_{i,j=1}^r,
 \qquad
 \bigwedge_{i=1}^r\dd\log z^{\beta_i}
    =c\bigwedge_{j=1}^r\dd\log x_j .
\]
This follows by expanding each $\beta_i$ in the $m_j$ basis.
If the coefficient was first computed in the ordered upstairs
$\dd\log z_e$ frame, it must first be divided by
$\det((\beta_i)_e)_{i,e}$ to obtain $f$.

Let $\nu$ be the chosen tangential frame of degree $d-r$, placed
after the $r$ normal differentials. For a flag taking residues in
order $j_1,\ldots,j_\ell$, with each $j_a\le k$, let $J$ be the set
of these indices and $p_a$ the position of $j_a$ among the
remaining normal differentials just before step $a$.
In the chart, on the intersection of the selected divisors,
the normal-last residue is
\begin{equation}\label{eq:deck-flag-residue}
 c\left(\prod_{a=1}^{\ell}(-1)^{d-a+1-p_a}\right)
 \left(\sum_{\substack{\alpha:\
       \langle\alpha,v_j\rangle=0\ (j\in J)}}
 f_\alpha(u)\prod_{j\notin J}x_j^{\langle\alpha,v_j\rangle}\right)
 \bigwedge_{j\notin J}\dd\log x_j\wedge\nu .
\end{equation}
Both remaining products use the original order. Each monomial
has nonnegative integer orders on the ray coordinates. At each
step restriction discards positive weights in the chosen coordinate,
and moving its logarithmic differential across the remaining
normal and tangential differentials gives the displayed sign. On a physical carrier the
constant normal coefficient is nonzero at positive
tangential points: the partition sums are positive
there and the endpoint residues of $\mu$ are $1$
and $-1/2$. Thus every physical ray is a simple pole.

\emph{The relative class.}
The pairs $(Q_G,Q_G\setminus U)$ and $(Y,Y\setminus U)$
are compact with smooth open $U$. Relative Poincaré
duality identifies their degree-$d$ homology with
$H^d(U,\Q)(d)$. By Proposition~\ref{bp:prop:deck-smooth}
it is mixed Tate after the twist. Thus $h^{-p,0}=0$ for $p>0$,
which gives genus zero for both pairs in the sense of
Theorem~\ref{bp:relative-canonical-map}.
The cube with its ordered product orientation defines
a class on $(P,D_P)$. First use only its physical
boundary in $P$. In dimension one the form for the path
from $0$ to $1$ is
$\dd\log((t-1)/t)=-\dd t/[t(1-t)]$.
Multiplication by the next interval contributes
$(-1)^k$ from the product of dimensions $k$ and $1$,
as well as the interval sign $-1$. The total sign in
dimension $d$ against the ordered cube wedge is therefore
\[
 (-1)^d\prod_{k=1}^{d-1}(-1)^k=(-1)^{d(d+1)/2}.
\]
Enlarging the boundary to $D_P$ by the identity preserves
that rational form. Under the finite quotient of pairs,
the form of the pushed cube class is the field trace.
Its pullback to $P$ is the sum over deck transformations
and equals $(-1)^{d(d+1)/2}W_G$ by the cube trace.
The modification preserves relative homology and the
canonical map, via the identity on the smooth open.
Thus the corresponding class on $Y$ has the form
with the stated sign and the same chart orders and residues.
\end{proof}

\begin{remark}[Embedded comparison]\label{bp:embedded-snc-comparison}
For $G$ clean and reduced of matching $\tau$, the embedded coatom
boundary in $X_\tau$ is the reduced union of all compatible coatom
divisors of Appendix~\ref{par:coatom-divisors}. Is there a projective smooth
refinement of this model on which the rational measurement extends
to a morphism to $X_\tau$ and on which one can describe the
components of the reduced inverse image of that boundary, their
incidences, their divisorial valuations, and their images in $X_\tau$?
\end{remark}

\subsection*{Supplementary local calculations}

For a positively oriented edge the normal-last endpoint
residues of $\dd t/[t(1-t)]$ are $+1$ at zero and $-1$
at one. In the edge order of a cube the last-normal
sign for deleting the $j$th differential is $(-1)^{d-j}$.
These calculations use the inward normal $t$ or $1-t$,
respectively.

For the triangle on three boundary vertices, the only
nontrivial deck operation inverts all three parameters.
Its isolated fixed points have coordinates in
$\{-1,1\}^3$. Their lattice from \eqref{eq:endpoint-lattice}
is $\Z^3+\Z(1,1,1)/2$. The star at $(1,1,1)/2$ replaces
one standard ray at a time. Each of the three determinants
in $\Z^3$ has absolute value $1/2$, the covolume of the new
lattice, so each new cone is regular. The partition product
is $(1+xyz)(1+x)(1+y)(1+z)$. At $(1,1,1)$ its value is $16$,
and in the source log frame the coefficient is
$16(-1/2)^3=-2$. The exceptional divisor there is physical
and polar. At the other seven fixed points the constant
normal coefficient is zero because some endpoint is $-1$.
The order rule makes the form regular at the corresponding
exceptional divisors.

\section*{A note on process}
\addcontentsline{toc}{section}{A note on process}
Learned Response Labs is a research collaboration between the author and
AI systems. The proofs, text and software of this program were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code)
operating adversarially: results were reviewed in multi-model audits, each
system checking work produced by the other. The author designed and
directed the research program: the choice of problems, the
adversarial-audit architecture and the cross-domain references that shaped
it.

Combinatorial and algebraic ingredients of Section~\ref{sec:top} are
formalized in Lean~4 (Lean~4.36.0 with Mathlib): Lemma~\ref{bp:lem:zgen-consecutive};
Lemma~\ref{bp:lem:zgen-exchange} in its combinatorial content, the change
of the crossing number by one when the partners at a gap are exchanged;
Lemma~\ref{bp:lem:trajectory-lands} in its combinatorial content, that
each trajectory set is a transversal; the matching part of
Theorem~\ref{bp:thm:zgen-staircase}; Proposition~\ref{bp:prop:V-staircase}
in its form for matchings; Proposition~\ref{bp:prop:scalar-cN} in its
combinatorial content, the incidence counts \(|\mathcal E_j|-v(G)=c_j\)
and, on the staircase, the count of spikes and the sum of the
\(|\mathcal E_j|\); Proposition~\ref{bp:prop:cj-staircase};
Lemma~\ref{bp:lem:Z-monomials}; Lemma~\ref{bp:lem:leading-monomial} for
\(K=N^2+1\); and Proposition~\ref{bp:prop:leading-matrix}. The case
\(K=N^2+1\) gives every \(K>N^2\): the partition monomials are squarefree,
their position sums lie in \([0,N^2]\), so every such \(K\) orders them
first by degree and then by position sum, and the minimum-weight monomial
is the same. No geometric statement about the
orthogonal Grassmannian is formalized. The formalization, together with
that of several results of I restated in Appendix~\ref{sec:companion}, is
released as the folder \texttt{og/} of the library
\texttt{positive-geometry-lean}, version 0.6.2 (Zenodo,
\url{https://doi.org/10.5281/zenodo.25213123}).

The decision to circulate this document, and the judgment that the
process behind it makes the results worth a referee's time, are the
author's; the mathematics itself awaits external verification, which is
what this document requests. Accordingly the results are offered as
\emph{proof candidates pending external review}, and no claim in this
document should be treated as established until that review has occurred.
Correspondence may be addressed to learnedresponselabs@gmail.com.
\appendix
\section{Results used from the first paper}\label{sec:companion}

This appendix restates, without proof, the results of I used in this
paper, each followed by its number in I. They are grouped by use, as
described in Section~\ref{sec:guide}; a result used in several places
appears once, in the group of its main use.

\subsection{The deck field and generic rank}\label{sec:app-deck}

These results are used in Section~\ref{sec:cube}.

In the electrical terminology, a critical cactus network has a
lensless medial diagram
\cite[Sections~2.5 and 4.1, arXiv:1402.6261v4]{Lam18}.

\begin{companion}[Reduced cactus existence]\label{iface:reduced-cactus-existence}
For every matching \(\tau\), the existence of a critical cactus network
with medial matching \(\tau\)
\cite[Proposition~4.2(3) and its proof, arXiv:1402.6261v4]{Lam18}
yields a clean reduced cactus presentation with that matching.
Every reduced cactus presentation with medial matching \(\tau\) has
exactly \(d_\tau=\xing(\tau)\) crossings in its medial diagram.
The positive cell \(C_\tau^{>0}\) is nonempty and Euclidean connected.
It lies in a unique labelled branch of
\(\Pi_\tau\cap\OG(n,2n)\) over \(\C\), namely the reduced closure
of the connected component of the open orthogonal stratum that
contains it.
That branch is contained in the positive half-spin family.
\paperone{reduced-cactus-existence}.
\end{companion}

Use the medial-network convention of
\cite[Definitions~5.9 and 6.2 and the paragraph before Proposition~5.11,
arXiv:1807.03282v4]{GP20}. The plabic boundary measurement
uses the matching-weight sums of the associated weighted plabic graph
\cite[equation~(4.2) and Definition~5.12, arXiv:1807.03282v4]{GP20}.
A generalized planar Ising network has positive finite couplings
and may also have edges of infinite coupling. Spins agree across
those edges, giving a cactus presentation after contraction
\cite[Definitions~6.1--6.2 and the paragraph following Definition~6.2,
arXiv:1807.03282v4]{GP20}.

\begin{companion}[Positive parametrization]\label{iface:positive-parametrization}
For a reduced medial network of matching \(\tau\) with crossings indexed
by \(E\), the plabic boundary measurement is a homeomorphism
\[
 (0,1)^E \longrightarrow C_\tau^{>0}
      =\Pi_\tau^{>0}\cap\OG_{\ge0}(n,2n)
\]
in the coordinates \(t_e=\tanh J_e\), where \(\Pi_\tau^{>0}\) is the
positive positroid cell of \(M_\tau\)
\cite[Theorem~5.17(i)--(ii), arXiv:1807.03282v4]{GP20}.
For a generalized planar Ising network with reduced medial network,
\(E\) indexes the finite edges and this measurement equals the
normalized correlation lift
\cite[Definitions~6.1--6.2 and Theorem~6.5, arXiv:1807.03282v4]{GP20}.
In particular, if \(G\) is a clean reduced cactus presentation of
\(\tau\), its original edges give the coordinates \(E\), and the
homeomorphism is \(\Phi_G\) on \((0,1)^E\).
\paperone{positive-parametrization}.
\end{companion}

For the cut--cycle action let $C\in Z_1(G;\F_2)$ be an even subgraph
and let $\delta S$ be the edge cut of $S\subseteq V_{\rm int}$.
Write $\Gamma_G$ for the group of transformations
\[
 t_e\longmapsto (-1)^{[e\in\delta S]}t_e^{1-2[e\in C]}.
\]

\begin{companion}[Cut--cycle group]\label{iface:lem:deck-structure}
The group $\Gamma_G$ is isomorphic to
$Z_1(G;\F_2)\times\operatorname{im}\delta$ and acts faithfully on
$(\PP^1)^E$. For a clean cactus presentation it has order
$2^{\dim Z_1(G;\F_2)+v(G)}$.
\paperone{lem:deck-structure}.
\end{companion}

The measurement field is the pullback of the function field of
the measurement image closure to the parameter field.
The deck fixed field is $\C(t_e:e\in E)^{\Gamma_G}$.

\begin{companion}[Deck field]\label{iface:thm:deck-identity}
For a clean reduced cactus of matching \(\tau\), the measurement \(\Phi_G\) is dominant onto \(X_\tau\)
and identifies
\[
 \Phi_G^*\C(X_\tau)=\C(t_e:e\in E)^{\Gamma_G},\qquad
 \deg\Phi_G=2^{\dim Z_1(G;\F_2)+v(G)}.
\]
A general geometric fiber is one \(\Gamma_G\)-orbit.
\paperone{thm:deck-identity}.
\end{companion}

\begin{companion}[Dimension and differential]\label{iface:cor:deck-dim}
For a clean reduced cactus of matching $\tau$, the dimension of
$X_\tau$ and the generic rank of the measurement differential
are both $|E|$.
\paperone{cor:deck-dim}.
\end{companion}

\begin{companion}[Projective quotient]\label{iface:prop:quotient-model}
The finite quotient $q_G:(\PP^1)^E\to Q_G=(\PP^1)^E/\Gamma_G$
exists, with $Q_G$ projective, irreducible and normal and function
field the deck fixed field. For a clean reduced cactus of matching
$\tau$, it is birational to $X_\tau$.
\paperone{prop:quotient-model}.
\end{companion}

\subsection{Pfaffians, cyclic minors and the trace splitting}\label{sec:app-top}

These results are used in Section~\ref{sec:top}; the integral branch
ideals are also used in Section~\ref{sec:pairs}.

\begin{companion}[Boundary operations]\label{iface:boundary-matrices}
For the normalized lift with \(c_{2j-1}+c_{2j}=2e_j\), the correlation
of labels \(i,j\) is a ratio of sums of Pl\"ucker coordinates. The
numerator sums over \(n\)-sets with even intersection size at pairs
\(i,j\) and odd size at the other pairs. The denominator sums over
\(n\)-sets with odd intersection size at every pair.
Let \(Y\) be the measured plane of a reduced disk presentation after
adjoining the edge \(e\), and use the local cyclic order of its medial
endpoints. For a boundary spike at \(k\) with internal far endpoint,
put \(h=2k-1\) and let \(I\) consist of the earlier endpoint of each
chord in the cyclic order starting at \(h+1\). Then
\[
 s_e=\frac{1-t_e^2}{1+t_e^2}
     =\frac{\Delta_I(Y)}{\Delta_{(I\setminus\{h+1\})\cup\{h\}}(Y)} .
\]
For an added boundary edge from \(k\) to \(k+1\), put \(h=2k\)
and let \(I\) consist of the later endpoints in the order starting
at \(h+1\). Then
\[
 c_e=\frac{2t_e}{1+t_e^2}
     =\frac{\Delta_I(Y)}{\Delta_{(I\setminus\{h\})\cup\{h+1\}}(Y)} .
\]
Here the swapped labels are interpreted cyclically. For these disk
operations the blocks below act on the right on the row-span matrix
before adjoining \(e\). Adding a spike at \(k\) uses the adjacent-column block \(c_e^{-1}
\left(\begin{smallmatrix}1&s_e\\s_e&1\end{smallmatrix}\right)\)
at \(2k-1,2k\). Adding a boundary edge from \(k\) to \(k+1\)
acts by \(s_e^{-1}\left(\begin{smallmatrix}1&c_e\\c_e&1\end{smallmatrix}\right)\)
at \(2k,2k+1\), with the off-diagonal entries multiplied by
\((-1)^{n-1}\) at the cyclic wrap.
\cite[Remark~2.2, Lemma~3.2, Definition~3.19, Theorem~3.20, the paragraph
before Theorem~3.22 and Theorem~3.22, arXiv:1807.03282v4]{GP20}
\paperone{boundary-matrices}.
\end{companion}

\begin{companion}[Boundary Pfaffians]\label{iface:ising-pfaffians}
Take distinct vertices on the outer face of a planar Ising model
as boundary spins. The correlation on any even subset of them is
the Pfaffian of the skew matrix whose upper-triangular entries are
their two-spin correlations in cyclic order.
\paperone{ising-pfaffians}.
\end{companion}

\begin{companion}[Deck Pfaffian]\label{iface:eq:deck-pfaffian}
For an even set of labels $T=\{i_1<\dots<i_{2r}\}$, let $S(T)$
be the set of vertices represented by an odd number of labels in $T$.
The spin correlation is $x_T=Z_{S(T)}/\Zz$. Then
\[
 x_T=(-1)^{i_1+\cdots+i_{2r}+r}\Pf(A_T).
\]
\paperone{eq:deck-pfaffian}.
\end{companion}

\begin{companion}[Cut pairs]\label{iface:lem:cut-pairs}
One has $2p_j+|T_j|=n$ and $|Z_j|=p_j$. If $j$ is even, the start
of $I_j$ cuts pair $j/2$ and keeps its even column. If $j+n$ is even,
the other end cuts pair $(j+n)/2$ and keeps its odd column.
Each pair is cut exactly once for $1\le j\le n$.
\paperone{lem:cut-pairs}.
\end{companion}

\begin{companion}[Pair content]\label{iface:lem:pair-content}
For every $j$, $\widehat G_j=(-2)^{-p_j}F_j$ has integer
coefficients. Moreover $\sum_jp_j=N$ and
$\prod_j\widehat G_j=(-2)^{-N}S_n$.
\paperone{lem:pair-content}.
\end{companion}

Over $A_0=\Z[1/2]$, the sign charts are the paired chart and its images
under diagonal sign matrices \paperone{sign-chart-cover}, with
coordinates transported from the paired chart. On a sign chart let
$J_\tau$ be the literal ideal of nonbasis Pl\"ucker sections for
$M_\tau$ in the chart trivialization. The generic radical is the
radical of the extension of $J_\tau$ to the generic fiber over $\Q$.
Let $P_{\tau,\boldsymbol\delta}$
be the schematic closure ideal of the reduced characteristic-zero
branch over $\Q$.

Use $\rho_j$ for the matching obtained from the antipodal matching
by replacing the two antipodal chords at positions $j-1,j$ with
$\{j,j+n-1\}$ and $\{j+n,j-1\}$, with cyclic indices.

\begin{companion}[Top facets]\label{iface:lem:facet-coatom}
Work over an algebraically closed field of characteristic different
from two. For $n\ge2$ the top matching has $n$ coatoms $\rho_j$.
The only cyclic nonbases of $\rho_j$ of size $n$ are $I_j,I_{j+n}$.
On a sign chart the zero set of $F_j$ is the intersection
with $\Pi_{\rho_j}$ as a reduced set.
\paperone{lem:facet-coatom}.
\end{companion}

For each $j$, let $A[Z_j,P_j]$ use rows $Z_j$ and columns $P_j$.
The monomial of the edge class with sum $j$ modulo $n$ is
\[
 \mathcal M_j=\prod_{\substack{1\le i<k\le n\\ i+k\equiv j\bmod n}} a_{ik}.
\]

A multifactor product in $S_n$ means a choice of one monomial
with its coefficient from each factor $F_j$.

\begin{companion}[Distinguished monomial]\label{iface:thm:newton-vertex}
The degree-$p_j$ part of $F_j$ is its lowest-degree part and is
$\pm2^{p_j}\det A[Z_j,P_j]$. Under the weight $W(d)=d^2-nd$ for an
edge difference $d$ represented in $[1,n-1]$ modulo $n$, this part
has a unique maximal monomial $\mathcal M_j$. The squarefree monomial
$M=\prod_{i<k}a_{ik}$ arises in only one multifactor product in $S_n$,
has coefficient $\pm2^N$, and is a Newton vertex. The coefficient
of $M^e$ in $S_n^e$ is $(\pm2^N)^e$ for every $e\ge1$.
\paperone{thm:newton-vertex}.
\end{companion}

For a ring $R$ of characteristic $p$, let $F_*R$ be the
$R$-module whose scalars act along Frobenius, so
$a\cdot F_*b=F_*(a^p b)$. The ring is $F$-finite when this module
is finite. A Frobenius splitting is an
$R$-linear map $\varphi:F_*R\to R$ with $\varphi(F_*1)=1$.
Frobenius compatibility of an ideal $I$ with $\varphi$ means
$\varphi(F_*I)\subseteq I$. Write $I^{[p]}$ for the ideal generated
by the $p$th powers of elements of $I$, and $\Tr$ for the polynomial
Frobenius trace specified in the monomial formula below.

\begin{companion}[Compatible trace]\label{iface:lem:compatible-splitting}
Let $R$ be a Noetherian $F$-finite ring of characteristic $p>0$.
An ideal compatible with a splitting is radical, each of its
minimal primes is compatible, and the quotient inherits the splitting.
Sums and intersections of compatible ideals are compatible.
In $R=k[x_1,\ldots,x_N]$ over a perfect field of characteristic $p$,
the Frobenius trace sends $F_*(c x^\alpha)$ to
$c^{1/p}x^{(\alpha-(p-1)\mathbf1)/p}$ if
$\alpha\equiv-\mathbf1\bmod p$ and to zero otherwise.
The map $\varphi_u=\Tr(F_*(u\,\cdot))$ splits exactly when
$\Tr(F_*u)=1$, and preserves $I$ exactly when $uI\subseteq I^{[p]}$.
In particular, $\varphi_{S^{p-1}}$ preserves $(F)$ if $F\mid S$.
\paperone{lem:compatible-splitting}.
\end{companion}

\begin{companion}[Affine splitting]\label{iface:thm:chart-splitting-unconditional}
In every odd prime characteristic the paired chart has the
Frobenius splitting
\[
 \varphi(F_* f)=\Tr(F_*(S_n^{p-1}f)).
\]
\paperone{thm:chart-splitting-unconditional}.
\end{companion}

On the chart over $\overline{\F}_p$, a geometric branch ideal is
the ideal of the reduced closure of a labelled open stratum
restricted to that chart.

\begin{companion}[Simultaneous compatibility on odd fibers]\label{iface:compatible-fiber-ideals}
On each sign chart over $\F_p$ for $p>2$, the splitting
with multiplier $S_n^{p-1}$ preserves all literal ideals $J_\tau$.
Over $\overline{\F}_p$ its base change also preserves every
geometric branch ideal. Finite sums and intersections of these
ideals are compatible with the same map, and each $J_\tau$ is radical.
\paperone{compatible-fiber-ideals}.
\end{companion}

\begin{companion}[Integral branch ideals]\label{iface:integral-branch-ideals}
On each sign chart over $A_0$, the ideal $J_\tau$ is the
contraction of its generic radical, and is the intersection of the
schematic closure ideals $P_{\tau,\boldsymbol\delta}$. These ideals
are pairwise comaximal for distinct labels. Their coordinate rings
are flat over $A_0$ and their product is the coordinate ring defined
by $J_\tau$. This product decomposition commutes with arbitrary
base change over $A_0$, with factors defined by extending the
ideals. The factors on each odd fiber are geometrically reduced.
Over $\overline{\F}_p$ for $p>2$ they are the reduced labelled
branch schemes on the chart, including empty factors. The chart
splitting preserves the reductions of the prescribed integral
branch ideals.
\paperone{integral-branch-ideals}.
\end{companion}

\subsection{Strata, branch labels and the closure order}\label{sec:app-strata}

These results are used in Sections~\ref{sec:top}--\ref{sec:pairs}.

\begin{companion}[Matching order]\label{iface:matching-order}
The uncrossing poset on matchings is graded by crossing number.
\paperone{matching-order}.
\end{companion}

\begin{companion}[Interval ranks]\label{iface:lem:cyclic-rank}
For a cyclic interval $W=[j,k]$, its rank in $M_\tau$ is
$|I_j(\tau)\cap W|$, the number of chords of $\tau$ meeting $W$.
This is $|W|$ minus the number of chords wholly in $W$.
An $n$-set $J$ is a basis exactly when $|J\cap W|\le r_{M_\tau}(W)$
for every cyclic interval $W$.
\paperone{lem:cyclic-rank}.
\end{companion}

\begin{companion}[Matching support]\label{iface:lem:matching-support}
Over a field of characteristic different from two, every field-valued
point of $\OG(n,2n)$ lies in $\Pi_\tau^\circ$ for exactly one matching
$\tau$.
\paperone{lem:matching-support}.
\end{companion}

\begin{companion}[Half-spin parity]\label{iface:half-spin-parity}
In a split quadratic $2m$-space in characteristic different from
two, the maximal isotropic Grassmannian has two smooth connected
components. The component of $L$ is determined by
$m-\dim(L\cap L_0)$ modulo two for a fixed maximal isotropic $L_0$.
An isometry preserving the component label has determinant $1$,
and one exchanging the labels has determinant $-1$.
\paperone{half-spin-parity}.
\end{companion}

For the block and component results let $k$ be algebraically closed
of characteristic different from two, write $\Sigma_n^\epsilon$ for
a half-spin component, and set
$\mathcal S_{\tau,k}^\epsilon=(\Pi_\tau^\circ\cap\Sigma_n^\epsilon)_{\rm red}$.
Write $\mathcal C(\tau)$ for the crossing components. For
$C\in\mathcal C(\tau)$ let $E_C$ be its endpoint set, $n_C=|E_C|/2$,
and $V_C=k^{E_C}$ with the restricted form.

\begin{companion}[Block products]\label{iface:block-products}
The endpoint blocks alternate in parity in their induced cyclic
orders, and their forms are split over $\Z[1/2]$. The matroid
$M_\tau$ is the direct sum of the matching matroids for $\tau|_{E_C}$.
Every $L\in\Pi_\tau$ decomposes as the direct sum of its projections
to the $V_C$, each of dimension $n_C$. On $\mathcal S_{\tau,k}^\epsilon$
orthogonal sum identifies each compatible block-spin locus with the
reduced product of the local open orthogonal strata in the specified
half-spin components. Relative to block reference planes and their
sum, the half-spin parities add. The ambient component imposes one
parity condition. For each compatible label, the locus of all sums
of planes in the specified block components is closed in the ambient
component. These loci are pairwise disjoint, so the distinct labelled
pieces of the open stratum have disjoint closures there.
\paperone{block-products}.
\end{companion}

\begin{companion}[Open branches]\label{iface:open-strata}
For every matching $\tau$, the reduced stratum
$\mathcal S_{\tau,k}^\epsilon$ is nonempty in each of the two ambient
half-spin components. It is smooth and equidimensional of dimension
$\xing(\tau)$. Its connected components are irreducible and the even
coordinate sign group acts transitively on them.
\paperone{open-strata}.
\end{companion}

\begin{companion}[Component count]\label{iface:component-count}
In a fixed ambient half-spin component the open matching stratum has
exactly $2^{|\mathcal C(\tau)|-1}$ irreducible components, one for each
compatible block-spin label $\boldsymbol\delta$.
The component $O_{\tau,\boldsymbol\delta}$ is the smooth block product
of dimension $\xing(\tau)$, with reduced closure
$X_{\tau,\boldsymbol\delta}$.
\paperone{component-count}.
\end{companion}

\begin{companion}[Complex closure order]\label{iface:complex-closure-order}
If $\rho\le\tau$, the endpoint blocks of $\rho$ refine those of $\tau$.
The map $p_{\rho,\tau}$ takes the orthogonal sum on labels in each
coarser block. The maps compose along chains, preserve ambient spin,
and have formula $(p_{\rho,\tau}\delta)_C=\sum_{D\subset C}\delta_D\bmod2$
in compatible parity coordinates. Each fiber has size
$2^{|\mathcal C(\rho)|-|\mathcal C(\tau)|}$.
Over $\C$, in either ambient half-spin component,
$(X_{\tau,\boldsymbol\epsilon}\cap\Pi_\rho^\circ)_{\rm red}$ is the
disjoint union of the open branches $O_{\rho,\boldsymbol\delta}$
with $p_{\rho,\tau}\boldsymbol\delta=\boldsymbol\epsilon$ for
$\rho\le\tau$ and is empty otherwise.
\paperone{complex-closure-order}.
\end{companion}

\begin{companion}[Positive closure]\label{iface:positive-closure}
The Euclidean closure $B_\tau$ of $C_\tau^{>0}$ is
$\bigsqcup_{\rho\le\tau}C_\rho^{>0}$. For a cover the limiting
construction uncrosses one medial vertex by sending $t_e$ to $0$ or
$1$, equivalently $J_e$ to $0$ or $+\infty$.
\paperone{positive-closure}.
\end{companion}

\phantomsection\label{par:nonbasis-zero-set}
Over $\C$, the nonbasis Pl\"ucker coordinates cut out $\Pi_\tau$
in the Grassmannian \cite[Theorem~5.15, arXiv:1111.3660v1]{KLS}.
The matching stratum $\Pi_\sigma^\circ$ meets $\Pi_\tau$ only for
$\sigma\le\tau$: this is ordinary positroid incidence and the
restriction of the affine Bruhat order to matchings
\cite[Theorems~3.9(1) and 4.16, arXiv:1402.6261v4]{Lam18}.
By \paperone{lem:matching-support}, each isotropic point of $\Pi_\tau$
has a matching support $\sigma$ of this kind. Its open branch label
pushes along $p_{\sigma,\tau}$ to a label of $\tau$, so
\paperone{complex-closure-order} puts it in the closure for that
label. Hence in each complex half-spin component the nonbasis
zero set is the union of the closures $X_{\tau,\boldsymbol\delta}$
for that component.

\phantomsection\label{par:coatom-divisors}
For a complex branch $X_{\tau,\boldsymbol\epsilon}$,
a compatible coatom divisor (or coatom prime) is any
branch closure $X_{\rho,\boldsymbol\delta}$ with $\rho\lessdot\tau$
and $p_{\rho,\tau}\boldsymbol\delta=\boldsymbol\epsilon$.
The incidence rule in \paperone{complex-closure-order} gives
the inclusion in the parent branch. The grading in
\paperone{matching-order} gives $\xing(\rho)=\xing(\tau)-1$,
so the dimensions in \paperone{component-count} give codimension one.

\noindent
For transitivity under even coordinate signs, see
\paperone{open-strata}. For disjointness of different labelled closures
of one matching, see \paperone{block-products}.

\subsection{Adjacent root charts}\label{sec:app-root}

These results are used in Section~\ref{sec:divisorial-residues}.

Write $p=i,q=i+1$ cyclically, and let $s_i$ act on a matching
by exchanging these endpoints. State $\mathsf C$ means they are paired,
state $\mathsf A$ means their chords are distinct and noninterlacing,
and state $\mathsf B$ means they interlace. An index in state
$\mathsf A$ is liftable, and its adjacent positions are a
liftable gap. The root charts use fields of characteristic
different from two.

\begin{companion}[Liftable index]\label{iface:lem:liftable-index}
Every matching other than the antipodal matching has a liftable index.
\paperone{lem:liftable-index}.
\end{companion}

\begin{companion}[Adjacent trichotomy]\label{iface:lem:r4-trichotomy}
In state $\mathsf C$, $s_i\tau=\tau$. In state $\mathsf A$, writing
$a=\tau(p)$ and $b=\tau(q)$, the cyclic order from $p$ is $p,q,b,a$,
$\tau\lessdot s_i\tau$, and the crossing number increases by one.
In state $\mathsf B$ the order is $p,q,a,b$,
$s_i\tau\lessdot\tau$, and the crossing number decreases by one.
The exchange interchanges states $\mathsf A$ and $\mathsf B$.
\paperone{lem:r4-trichotomy}.
\end{companion}

\begin{companion}[Resolution count]\label{iface:lem:r4-resolution}
Resolving \(\{x,z\},\{y,w\}\), with \(x,y,z,w\) cyclically ordered, into
\(\{x,y\},\{z,w\}\) decreases the crossing number by
\[
 1+2\,\#\{\text{chords joining }(y,z)\text{ to }(w,x)\},
\]
where \((y,z)\) and \((w,x)\) are the open arcs of the circle between
these endpoints. Comparable matchings of equal crossing number coincide.
\paperone{lem:r4-resolution}.
\end{companion}

\phantomsection\label{par:pivot-data}
At a liftable $i$ for $\rho$ define
\[
 P_i=I_p(\rho)-q+b,\qquad Q_i=P_i-p+q,\qquad
 B=\Delta_{P_i},\quad A_*=\Delta_{Q_i},\quad \delta=B^2-A_*^2
 \quad (b=\rho(q)).
\]
Here addition and subtraction of a position mean insertion and
removal. The raised matroid means $M_{s_i\rho}$.
The root matrix $H_i(\lambda)$ is the identity outside the
$p,q$ columns and has the block
\[
 \begin{pmatrix}u&\eps_i v\\\eps_i v&u\end{pmatrix},
 \qquad u=(\lambda+\lambda^{-1})/2,\quad
 v=(\lambda-\lambda^{-1})/2,
\]
where $\eps_i=1$ except for $i=2n$, when it is $(-1)^{n-1}$.
Let $D_i$ negate both positions and let
$T=\{\lambda\in\Gm:uv\ne0\}$.

\begin{companion}[Forced pivot]\label{iface:thm:forced-pivot}
For $i$ liftable for $\rho$, every matroid with envelope $M_\rho$
has basis $P_i$. The set $Q_i$ is a nonbasis of $M_\rho$ and is
$I_q(s_i\rho)$. The raised matroid $M_{s_i\rho}$ also has basis $P_i$.
Thus in local Pl\"ucker trivializations $B$ is a unit on
$\Pi_\rho^\circ$, $A_*=0$ on $\Pi_\rho$, and $A_*$ is a unit on
$\Pi_{s_i\rho}^\circ$.
\paperone{thm:forced-pivot}.
\end{companion}

\begin{companion}[Persistence]\label{iface:lem:nonbasis-persistence}
If $\sigma\lessdot\tau$ and $i$ is liftable for both, then
$Q_i(\sigma)$ is still a nonbasis of $M_\tau$.
\paperone{lem:nonbasis-persistence}.
\end{companion}

\begin{companion}[Root stripping]\label{iface:thm:no-escape}
Let $i$ be liftable for $\rho$ and
$Y\in\Pi_{s_i\rho}^\circ\cap\Sigma_n^\epsilon$ over a field of
characteristic different from two. If $B(Y)\delta(Y)\ne0$ and
$\lambda^2=(B+A_*)/(B-A_*)$ at $Y$, then over the field adjoining
$\lambda$ the point $YH_i(\lambda)^{-1}$ lies in
$\Pi_\rho^\circ\cap\Sigma_n^\epsilon$.
\paperone{thm:no-escape}.
\end{companion}

\begin{companion}[Root torsor]\label{iface:thm:root-torsor}
Work over a field \(k\) of characteristic different from two and
let \(i\) be liftable for \(\rho\). Put
\[
 S=(\Pi_\rho^\circ\cap\Sigma_n^\epsilon)_{\mathrm{red}},\qquad
 U_i=D(A_*B\delta)\subseteq
       (\Pi_{s_i\rho}^\circ\cap\Sigma_n^\epsilon)_{\mathrm{red}} .
\] The multiplication map
\(S\times T\to U_i\), \((X,\lambda)\mapsto XH_i(\lambda)\), is a finite
étale double cover with involution \((X,\lambda)\mapsto(XD_i,-\lambda)\).
Compute the Plücker coordinates at \(X\) from a row basis and those
at \(XH_i(\lambda)\) from its image. With \(L=B(X)\), the image
pivot coordinates satisfy
\[
 A_*=vL,\qquad B=uL,\qquad \delta=L^2,\qquad
 \frac{B+A_*}{B-A_*}=\lambda^2.
\]
\paperone{thm:root-torsor}.
\end{companion}

\subsection{Physical faces}\label{sec:app-faces}

These results are used in Sections~\ref{sec:divisorial-residues}
and~\ref{sec:pairs}.

\begin{companion}[Tree of disks]\label{iface:lem:cactus-tree}
Join each disk to each nonsingleton part of the cactus boundary
partition on its boundary. The incidence graph is a tree.
A part of size $m$ has degree $m$, with the incidences on distinct disks.
\paperone{lem:cactus-tree}.
\end{companion}

At a medial crossing the two vertex sectors are the opposite
sectors facing the endpoints of the original edge. The other
two sectors face the incident face sides and are the face sectors.

\begin{companion}[Medial smoothing]\label{iface:lem:medial-dictionary}
For a nonloop edge $e$, deletion and contraction are the two planar
smoothings of its medial vertex. Deletion separates the two vertex
sectors and contraction separates the two face sectors. The other
crossings and boundary endpoints remain fixed. For a reduced
presentation the two endpoint pairings are the resolutions of
the crossing pair at $e$.
\paperone{lem:medial-dictionary}.
\end{companion}

\begin{companion}[Face measurement]\label{iface:lem:face-identity}
At $t_e=0$, $Z_S$ restricts to $Z_S(G\setminus e)$. At $t_e=1$
for a nonloop edge, it restricts to $Z_{q_*S}(G/e)$, where $q_*S$
contains a vertex exactly when its contracted fiber meets $S$ oddly.
For a loop at $t_e=1$ it restricts to $2Z_S(G\setminus e)$.
The corresponding restrictions of measurement are the deletion
and contraction measurements, with the original boundary labels
retained.
\paperone{lem:face-identity}.
\end{companion}

\begin{companion}[Cactus as a contraction face]\label{iface:cactus-contraction-face}
Every cactus presentation $G$ is obtained from a circular planar
presentation $\widetilde G$ with the same ordered boundary labels.
In $\widetilde G$, a boundary vertex of $G$ with several labels
has one distinct boundary copy per label. The added edges joining
these copies form a path, called a pinch path. On the face
$F=\{t_f=1\text{ for every pinch edge }f\}$ contraction identifies
these copies, and the normalized correlation measurement restricts
to that of $G$.

Let $P$ be a simple path in $G$ between distinct boundary vertices.
Choose one label at each endpoint. Inserting segments of the pinch
paths lifts $P$ to a simple path $\widetilde P$ between the chosen
copies. Inversion $t_f\mapsto t_f^{-1}$ of a pinch variable preserves
its contraction face and acts there as the identity. Inversion of
all variables on $\widetilde P$ preserves $F$ and induces inversion
along $P$ on the parameter space of $G$ identified with $F$.
\paperone{cactus-contraction-face}.
\end{companion}

A smoothed endpoint pairing is the matching of the strands after
the corresponding deletion or contraction, as in
\paperone{lem:medial-dictionary}.

\begin{companion}[Physical coatoms]\label{iface:thm:face-coatom}
For a clean reduced cactus $G$ of matching $\tau$, the child of each
physical face is a clean cactus with one fewer edge. The face is
reduced exactly when its smoothed endpoint pairing is a coatom of $\tau$. Reduced physical
faces correspond bijectively to the coatoms. For $c(\tau)$ the number
of coatoms, there are $c(\tau)$ reduced and $2\xing(\tau)-c(\tau)$
nonreduced physical faces.
\paperone{thm:face-coatom}.
\end{companion}

\subsection{Regularity, normality and uniqueness}\label{sec:app-normal}

These results are used in Sections~\ref{sec:divisorial-residues}
and~\ref{sec:pairs}.

\begin{companion}[Regularity along coatoms]\label{iface:lem:branch-r1}
Over $\C$, in either ambient half-spin component, each principal branch
is regular at the generic point of every compatible coatom closure.
\paperone{lem:branch-r1}.
\end{companion}

\begin{companion}[Normality]\label{iface:normal-branches}
Over $\C$, for every matching $\tau$ and compatible block-spin label
$\boldsymbol\epsilon$ in either ambient half-spin component, the
principal branch $X_{\tau,\boldsymbol\epsilon}$ is normal.
\paperone{normal-branches}.
\end{companion}

\begin{companion}[Residue uniqueness]\label{iface:residue-uniqueness}
On a positive-dimensional complex principal branch, a rational top
form is determined by its residues at any specified collection of
compatible coatom divisors, provided it has at most simple poles
along those divisors and is regular at every other height-one point.
In dimension zero the prescribed oriented value determines the form.
\paperone{residue-uniqueness}.
\end{companion}

\bibliographystyle{plain}
\bibliography{references}
\end{document}